\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\vI}{\mathfrak v}
\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\title[Integral Tate classes on K3 products]{Integral Tate classes on powers of K3 surfaces: Picard jumps, volume cycles and tests over all finite extensions}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\subjclass[2020]{Primary 14C25, 14J28. Secondary 14F20, 14G15}
\keywords{K3 surfaces, integral Tate conjecture, Frobenius correspondences, volume classes, specialization, tensor generation}

\newcommand{\F}{\mathbb F}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\spc}{\operatorname{sp}}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral Tate classes on powers of K3 surfaces: Picard jumps, volume cycles and tests over all finite extensions}}
\begin{document}
\begin{abstract}
We study integral Tate classes on arbitrary powers and mixed products of K3 surfaces over finite fields. For an explicit double cover after a Picard jump in characteristic $61$, we prove surjectivity in every codimension over every finite extension at all odd coefficient primes different from $61$. Three differences of conjugate curves and a calculation at the double residual roots at $113$ suffice. We construct integral volume cycles in characteristics $61$ and $47$. At six further pairs of primes a single intersection tests surjectivity. We obtain primitive volumes in five cases using genus-one fibrations. In the remaining case $(29,17)$ we obtain a geometric generation criterion and a descent exponent under a stated transport hypothesis on normalized classes. We do not determine this exponent or the horizontal volume ideal.
For semisimple Frobenius with integral spectral splitting we reduce arbitrary mixed products over all extensions to pair tests and one intersection ideal per relation generator over a finite chain of fields. For five surfaces of Long in characteristic three the optimal lengths over the prime field are $60$ for products and $31$ with contractions, or $11$ with auxiliary K3 surfaces, over rational coefficients and integrally away from an explicit set. These lengths measure generation of invariants. The unit conditions on cycles are additional. A separate application to mixed products uses explicitly stated Kuga--Satake and complex multiplication inputs.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
A fixed tensor can be generated by short invariant tensors without being the class of a cycle. Conversely an individual class can descend through a tower even when a preferred representative does not. We keep three tasks separate throughout: generating the fixed lattice, producing primitive classes on the chosen blocks, and descending them to the specified field. An explicit surface illustrates the distinction at primes where spectral projectors fail. We then give a test on arbitrary mixed products when the projectors are integral.

\subsection{Main results on one surface}
Let $S$ be the smooth K3 model of
\begin{equation}\label{model}
 w^2=f(x,y)=x(x-3)(y-1)(y-3)(x^2+y^2-xy-3).
\end{equation}
We write $S_p$ for its reduction at $p\ge7$ and use the geometric
description in Section~\ref{curves}. The covering involution is
$\iota$. Its negative eigenspace in twisted middle cohomology
has rank seven. Here twisted middle cohomology means $H^2_{\et}(-,\Z_\ell(1))$ on the geometric fibre, $\ell\ne p$, or its Betti counterpart in characteristic zero. At $61$ three of those dimensions become algebraic,
making the normalised Frobenius noncyclic even in characteristic zero
on the coefficient side. Removing three explicit divisor classes
leaves two reciprocal pairs. The divisors and the two pairs play
different roles in the integral calculation.

\begin{introtheorem}[All powers at the Picard jump]\label{ta}
Let $k$ be any finite extension of $\F_{61}$, let
$X=S_{61}\otimes k$ and let $\bar k$ be an algebraic closure.
For every odd prime $\ell\ne61$, $m\ge1$ and $0\le r\le2m$,
the cycle map
\[
 \CH^r(X^m)\otimes\Z_\ell\longrightarrow
 H^{2r}_{\et}(X_{\bar k}^m,\Z_\ell(r))^{\operatorname{Gal}(\bar k/k)}
\]
is surjective. Over a field containing $\F_{61^2}$ one may use
exterior products and permutations of the fundamental class,
a point, the fifteen pullbacks and three differences of Section~\ref{curves} and graphs of
powers of the $61$-power Frobenius, including the diagonal.
Otherwise one may also use transfers from the quadratic extension.
\end{introtheorem}
\pproof{integral}

For context, rational Tate generation for powers in the ordinary
case is due to Zarhin \cite{Zarhin}. The spectrum and Picard jump
at $61$ were computed in \cite{orient}. Its criterion using a
cyclic operator on the entire negative eigenspace gave the integral
assertion at $7,47,79$. In particular the row at $61$ in \cite[Table~2]{orient} records a geometric Picard number of eighteen but does not give the all-powers integral conclusion via its cyclicity test. We separate the three extra divisor directions before applying a residual two-block argument. For the distinction between integral determinant tensors, contractions and algebraic cycle classes at a Picard jump see also \cite{detPM}. A general criterion for integral generation by pair
tensors, including a converse for clusters of size two, is proved
in Section~\ref{pairs}. Nothing in the argument requires the
tensor degree to be less than the residue characteristic.
Section~\ref{general} gives the exact cyclicity test for elementary
generation and a mixed example. Proposition~\ref{allvolume} gives
the general volume formula. Section~\ref{p2geom} treats the two
residual pairs $(53,5)$ and $(67,3)$ by lifting.
Theorem~\ref{sixsign} in Section~\ref{signcase} treats six other
pairs by isolating a single sign on a small odd lattice.

Put $T=H^2(S_{\C},\Z(1))^-$, where the superscript denotes the
negative eigenspace for $\iota$. For an ordered basis of $T$ let
$\Omega\in T^{\otimes7}$ be the alternating sum of its permutations,
without a factorial denominator. Write $\Omega_p$ for its transport
to geometric cohomology by comparison and smooth proper base change
at any auxiliary $\ell\ne p$. A change of orientation changes the sign.

\begin{introtheorem}[Two explicit special-fibre volumes]\label{tb}
For $p=61,47$ there are explicit cycles
$V_p\in\CH^7((S_p\otimes\F_{p^2})^7)$ with integral coefficients
such that
\[
  [V_{61}]=\pm 2^8\cdot61\,\Omega_{61},\qquad
  [V_{47}]=\pm 2^5\cdot47^2\,\Omega_{47}.
\]
In particular each gives a generator of the corresponding
volume line at every odd $\ell\ne p$. The classes at $2$ have
the indicated exact divisibilities.
\end{introtheorem}
\pproof{volumes}

The existence assertion away from $2,47$ at $47$ already follows
from \cite{orient}. The explicit coefficients here refer to
particular cycles. They do not compute a minimal index at $2$. In particular \cite[\S\S1,4]{spec} already treats the horizontal ideal by two intersections in characteristic eleven and by graph functionals in characteristic forty-seven. We use the latter as an antecedent, retaining the same surface and the same orientation field.
In Section~\ref{horizontal} we extract a linear intersection test
from the three new divisors. We compare it with the two graph
tests at $47$ in \cite{spec}. Their joint image as an ideal
requires no division by any odd prime.

\begin{introtheorem}[Five further pairs]\label{intro:five}
For each pair
\[
(p,\ell)\in\{(31,17),(41,7),(43,7),(67,7),(67,11)\}
\]
and every finite extension $k/\F_p$, the cycle map of
Theorem~\ref{ta} with $X=S_p\otimes k$ is surjective for
\[
                    m\ge1,\qquad 0\le r\le 2m .
\]
\end{introtheorem}
\pproof{sec:jacobians22}

For each of these five pairs the canonical lift of the ordinary reduction has a rationally isotropic rank-four transcendental form. A sixth pair $(29,17)$ has a dyadic obstruction to this approach. Proposition~\ref{prop:29geo23} treats it using generalized Kummer fourfolds under hypothesis \textup{(T)} of Section~\ref{sec:trace23}. The exact question over the prime field is whether the descent exponent in that proposition is zero. None of these special-fibre assertions settles the existence of a primitive volume on the original surface in characteristic zero.

\subsection{Main results on mixed products}
Let $X_1,\dots,X_t$ be smooth projective K3 surfaces over
$k=\F_q$ and put $k_h=\F_{q^h}$ for $h\ge1$. Products allow
repetitions and omissions. Integral Tate over $k_h$ means
surjectivity of the maps
\[
 \CH^c(Y_{k_h})\otimes\Z_\ell\longrightarrow
 H^{2c}(Y_{\bar k},\Z_\ell(c))^{F^h=1}
\]
in every codimension $c$ on the specified products $Y$, where
$\ell\nmid q$ and $F$ denotes geometric Frobenius. Assume the
twisted middle modules $V_i=H^2(X_{i,\bar k},\Z_\ell(1))$
have semisimple rational Frobenius with rational characteristic
polynomials independent of $\ell$, one per surface. We use the
usual integral K3 cohomology facts of freeness, vanishing in odd
degree and perfect middle pairing, see \cite[Ch.~17]{Huy}. A
zero-cycle of degree one exists over $k$ by Lang--Weil \cite{LW23}, since
all sufficiently large extension degrees have points. Hence the
outer degrees split algebraically and are already generated.

Let $L$ split all the polynomials over $\Q$. Embed $L$ at a
place above $\ell$ and let $R$ be the ring of integers of the
completion. Our splitting hypothesis is that on each $V_i$
the distinct eigenvalues have unit pairwise differences in $R$.
We also allow a fixed orthogonal splitting by algebraic
projectors over $k$ into perfect $F$-stable summands, imposing
the hypothesis separately on each summand. An algebraic projector here is a cohomological idempotent represented by a cycle with the indicated coefficients, with no idempotence requirement in the Chow group. Orthogonal splittings are taken over $\Z_\ell$ or after the indicated scalar extension. Interpolation in $F$ now gives integral
algebraic projectors to the separate eigenmodules. On the middle
part use the correspondence inducing pullback by the $q$-power
map, normalized by $q^{-1}$. Inverse eigenmodules inside a
summand pair perfectly by orthogonality, including self-dual ones.

Let $\Gamma\subset L^\times$ be generated by all eigenvalues
and let $u$ be the exponent of its torsion subgroup. Take one
symbol $j$ for each inverse pair within each labelled summand,
including one symbol for each self-inverse value. Write
$\lambda_j$ for a choice of orientation and $J$ for the
resulting set of symbols. Define
\[
 K_e=\{a\in\Z^J:(\prod_{j\in J}\lambda_j^{a_j})^e=1\}.
\]
Here $e$ is a positive integer and the empty word represents the ground field with coefficient module $R$. A word specifies an ordered list of single eigenmodules. Its module is their tensor product over $R$. It is fixed over $k_e$ when the product of its eigenvalues has $e$th power one. Choose a $\Z$-basis of $K_e$. For a basis vector $a$,
let $w(a)$ consist of $|a_j|$ copies of the indicated
eigenmodule for each $j$, inverting its eigenvalue if $a_j<0$.
Let $\bar w$ denote the word with inverse modules in the same
positions and $P_w$ the product projector on the corresponding
product $Y_w$. For a word of length $m$ put
\[
 I_e(w)=
 \left(\deg\big((P_w A)\cdot(P_{\bar w} C)\big):
 A,C\in\CH^m((Y_w)_{k_e})\right)\subseteq R .
\]
The degree is the intersection number of projected cycles.
These ideals need not be effectively computable from equations.

\begin{introtheorem}[Unit tests along a chain of fields]\label{th:fields}
Under the semisimplicity, rationality and splitting hypotheses above, integral Tate for all mixed
products over all finite extensions is equivalent to both of
the following tests for each field of degree
\[
                    e=u/\ell^j,\qquad 0\le j\le v_\ell(u).
\]
First, test integral Tate on products of length at most two.
Second, require $I_e(w(a))=R$ for every member of the chosen
basis of $K_e$. Any finite generating set works in place of a
basis. One can replace $u$ throughout by a positive multiple.
\end{introtheorem}
\pproof{sec:towers}

Ercan \cite[Theorem C and Corollary 7.1]{Er} supplies the field-chain method and the general uniformity result. We use the opposite pairings of \cite[\S3]{SP} with the relation viewpoint of \cite{Li}. The issue addressed here is how a single unit pairing detects an entire block of arbitrary multiplicity after the pair tests. Corollary~\ref{th:uniform} is included to explain the resulting uniformity, without a claim to priority for that implication.

A product bound $b$ means that every fixed tensor is a linear combination of permutations of tensor products of fixed tensors of length at most $b$. Allowing contractions also permits the elimination of two positions on the same surface by the middle intersection pairing. Auxiliary labels may occur internally but the target has only the prescribed labels. Length counts middle cohomology positions, one per labelled surface. Use the five surfaces $X_2,X_3,X_5,D,T$ of Long \cite[Tables (11), (13) and Theorem~10]{Long} with precisely the Frobenius data recorded in Section~\ref{sec:long22}. Here $T$ is the fifth surface, distinct from the negative lattice of the opening example.

The surfaces are the smooth projective elliptic models of
\[
 y^2=x^3+C(t)x^2+A(t)x+B(t)
\]
over $\F_3$. To specify the labels explicitly, write a polynomial of degree at most twelve by its coefficient string in ascending powers of $t$, with trailing zeros suppressed. The equations of \cite[(1), (3) and \S7]{Long} then read
\[
\begin{array}{c|ccc}
 & C & A & B\\\hline
 X_2 & 1 & 0 & 0210100011011\\
 X_3 & 1 & 0 & 1121101000012\\
 X_5 & 1 & 0 & 2100102002012\\
 D   & 0201 & 200000002 & 1201010100221\\
 T   & 1 & 000001212 & 2221010020022
\end{array}
\]
For example the first string in the last column denotes
$2t+t^2+t^4+t^8+t^9+t^{11}+t^{12}$.
Put
\[
\begin{split}
 \mathcal B=\{&2,3,5,11,13,17,67,103,269,313,1693,\\
 &275531,1643819,34902440303,391579346881\}.
\end{split}
\]
This is an exclusion for the integral proof and need not be minimal.

\begin{introtheorem}[Sharp lengths with auxiliary surfaces]\label{intro:long}
Take coefficients $\Q_\ell$ for $\ell\ne3$ or $\Z_\ell$ for $\ell\notin\mathcal B$. On the five surfaces over $\F_3$ the optimal bounds are
\[
                 b_{\rm product}=60,\qquad b_{\rm contraction}=31.
\]
For every $h\ge1$, allowing arbitrary auxiliary K3 surfaces defined over $\F_{3^h}$ gives the optimum
\[
             b_{\rm contraction,aux}=11 .
\]
One twist of the Kummer surface of the square of $y^2=x^3+x^2+2$ realizes this last bound over every such field.
\end{introtheorem}
\noindent\textit{Proof locations.} See Propositions~\ref{prop:long22}, \ref{prop:twist23} and \ref{prop:optimal23}.

Propositions~\ref{prop:longunit22} and~\ref{norm13} turn the algebraicity question into five intersection tests, compressible to four cycles. Proposition~\ref{prop:exterior23} gives an alternative abelian formulation with an additional restriction at seven. We have not produced the required primitive witnesses. Theorem~\ref{mixednew} instead uses explicit external hypotheses to deduce a bound exponential in the number of factors. It does not give a prescribed local unit.

\section{Proof strategy and dependencies}
Blue dashed boxes indicate external results. Red dashed boxes mark additional hypotheses, and bold boxes indicate conclusions. The left and right columns track parallel arguments. We state cross-dependencies in the text.
\begin{center}
\begin{tikzpicture}[node distance=4mm and 7mm,
 every node/.style={draw,rounded corners=1.3pt,text width=65mm,align=center,
 font=\small,minimum height=10mm,inner sep=3pt},
 major/.style={thick,fill=gray!10},ext/.style={dashed,draw=citeblue},
 cond/.style={dashed,draw=linkred,fill=linkred!3},
 arr/.style={-{Stealth[length=1.7mm]}}]
\node[ext] (d0) {Spectra and Picard ranks \cite{orient}};
\node[right=of d0,ext] (d1) {Divisor and lift comparison \cite{Tael}};
\node[below=of d0] (d2) {Curves and spectra\\Lemmas~\ref{gram}, \ref{spec}};
\draw[arr](d0)--(d2);
\node[below=of d1] (d3) {Sign block and one-class test\\Lemma~\ref{unpin}, Theorem~\ref{sixsign}, Proposition~\ref{p:givenfield}};
\draw[arr](d1)--(d3);
\node[below=of d2] (d4) {Matching and Pfaffian\\Proposition~\ref{clusters}, Lemma~\ref{pf}};
\draw[arr](d2)--(d4);
\node[below=of d3] (d5) {Jacobian, quotient and abelian cycle\\Lemmas~\ref{lem:jacchain22}, \ref{lem:kummerdesc22}, \ref{lem:pentagon22}};
\draw[arr](d3)--(d5);
\node[below=of d4,major] (d6) {Theorems~\ref{ta} and~\ref{tb}\\Integral classes and volumes};
\draw[arr](d4)--(d6);
\node[below=of d5,major] (d7) {Theorems~\ref{thm:rank18vol22}, \ref{thm:fivevol22} and~\ref{intro:five}\\Five primitive volumes};
\draw[arr](d5)--(d7);
\end{tikzpicture}
\end{center}
The Pfaffian and the curves also yield Proposition~\ref{linear}. The sign test uses the cyclic result of \cite[Proposition~9.3]{orient}. Theorems~\ref{thm:weighted21}, \ref{thm:three21} and~\ref{thm:relations22} concern generation, while Propositions~\ref{prop:inter21} and~\ref{prop:common21} concern cycles. The rank-eighteen construction applies the sign test only at specialization. The separate route at $(29,17)$ first uses the obstruction in Proposition~\ref{prop:ob29} to distinguish the two constructions.
\begin{center}
\begin{tikzpicture}[node distance=4mm and 7mm,
 every node/.style={draw,rounded corners=1.3pt,text width=65mm,align=center,
 font=\small,minimum height=10mm,inner sep=3pt},
 major/.style={thick,fill=gray!10},ext/.style={dashed,draw=citeblue},
 cond/.style={dashed,draw=linkred,fill=linkred!3},
 arr/.style={-{Stealth[length=1.7mm]}}]
\node[ext] (d0) {Modular sheaf, incidence and fixed K3\\\cite{Mark23,OGr23,Floc23}};
\node[right=of d0,ext] (d1) {Long: spectra and Galois groups\\\cite[\S7]{Long}};
\node[below=of d0] (d2) {Sevenfold trace and K3 transfer\\Propositions~\ref{prop:cliff23}, \ref{prop:transfer23}, Lemma~\ref{hunit}};
\draw[arr](d0)--(d2);
\node[below=of d1] (d3) {Character lists and a Kummer twist\\Propositions~\ref{prop:long22}, \ref{prop:kum23}, \ref{prop:twist23}};
\draw[arr](d1)--(d3);
\node[below=of d2,major] (d4) {Descent threshold and orbit test\\Propositions~\ref{prop:29geo23}, \ref{prop:orbit23}};
\draw[arr](d2)--(d4);
\node[below=of d3,major] (d5) {Optimality: Lemma~\ref{lem:orbit23},\\Proposition~\ref{prop:optimal23}, Theorem~\ref{intro:long}};
\draw[arr](d3)--(d5);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}[node distance=4mm and 7mm,
 every node/.style={draw,rounded corners=1.3pt,text width=65mm,align=center,
 font=\small,minimum height=10mm,inner sep=3pt},
 major/.style={thick,fill=gray!10},ext/.style={dashed,draw=citeblue},
 cond/.style={dashed,draw=linkred,fill=linkred!3},
 arr/.style={-{Stealth[length=1.7mm]}}]
\node[ext] (d0) {Field chain and pairings \cite{Er,SP,Li}};
\node[right=of d0,cond] (d1) {CM and quadratic locus inputs\\\cite{CM,VS,KS}};
\node[below=of d0,major] (d2) {Matrix units, cancellation, transfer\\Theorem~\ref{th:fields} and Corollary~\ref{th:uniform}};
\draw[arr](d0)--(d2);
\node[below=of d1] (d3) {Quadratic targets and CM lifts\\Theorem~\ref{witt}, \cite{Floc23,IIK}};
\draw[arr](d1)--(d3);
\node[below=of d2] (d4) {Five tests, norm and transfer\\Propositions~\ref{prop:longunit22}, \ref{norm13}, \ref{prop:comp23}, \ref{prop:exterior23}};
\draw[arr](d2)--(d4);
\node[below=of d3,major] (d5) {Mixed exponential bound\\Theorem~\ref{mixednew}, via \cite{Er}};
\draw[arr](d3)--(d5);
\end{tikzpicture}
\end{center}
The orbit lower bound uses the local irreducibility result of \cite{IIK2}. The five tests also use Long's relations, and their transfer to abelian varieties uses his pencils. The exponential bound does not use the trace construction or any unit test.

\subsection*{Notation and conventions}
The following conventions specify the scope of symbols used in more than one setting. A primitive vector over a discrete valuation ring is one outside the maximal ideal times its ambient lattice. We use $\CH^r$ for cycles of codimension $r$ modulo rational equivalence, and $\cl$ or square brackets for their classes. A volume of a rank-$n$ free module is the alternating sum of an ordered basis in its $n$th tensor power with no factorial denominator. It is defined up to a unit. A contraction joins specified positions by the relevant perfect form, with the stated Tate twists.
\begin{center}\small
\begin{tabular}{@{}lp{106mm}@{}}
\toprule
Symbol & Convention and scope\\\midrule
$p,q,\ell$ & Residue characteristic, field size, coefficient prime away from $p$.\\
$g,F$ & On a surface, geometric Frobenius on twisted middle cohomology, equivalent to normalized pullback by the field-power map.\\
$R$ & Local coefficient ring specified in each section. The unit tests may require a finite splitting extension.\\
$T$, $T(X)$ & In the opening example $T$ denotes the anti-invariant lattice. $T(X)$ denotes a transcendental lattice. In the five-surface application, $T$ is a surface label.\\
$D$ & In the sevenfold trace section the localization $\Z_{(\ell)}$. In the mixed-product example a surface label. In Theorem~\ref{mixednew} an integer multiplier.\\
$K_e,I_e$ & Relation lattice and projected intersection ideal for the field of degree $e$ in Theorem~\ref{th:fields}.\\
\bottomrule
\end{tabular}
\end{center}
\section{Three pairs of curves}\label{curves}

Compactify the branch on $\mathbb P^1\times\mathbb P^1$ in
bidegree $(4,4)$. The four rulings cross in four points where the
last factor of \eqref{model} has values $-2,6,4,6$. Its restrictions
to $x=0,3$ and $y=1,3$ have discriminants $12,-15,9,-15$.
This gives eight further transverse intersections. The affine
quadratic is smooth on its zero set. Its only point at infinity
has local equation $u^2+v^2-uv-3u^2v^2=0$ in reciprocal coordinates,
with tangent discriminant $-3$. Thus all thirteen nodes persist
over $\Z[1/30]$ as a finite \'etale scheme. Blow them up to get $Y$.
The strict branch is smooth of class $-2K_Y$. Taking the double
cover $\pi:S\to Y$ using $\mathcal O_Y(-K_Y)$ resolves the original
cover. Each geometric exceptional line lifts to a double cover
branched at two points, a smooth rational curve of square $-2$.
The canonical bundle formula gives $K_S=0$ and
$\pi_*\mathcal O_S=\mathcal O_Y\oplus\mathcal O_Y(K_Y)$ gives
$h^1(\mathcal O_S)=0$ by rationality and duality.
This constructs a smooth proper K3 model.

Put $H_\ell=H^2_{\et}(S_{p,\overline{\F}_p},\Z_\ell(1))$.
We use the usual K3 cohomology, torsion-free of ranks $1,22,1$
in degrees $0,2,4$ and zero otherwise, by comparison with the
complex surface \cite{Huy}. Write $T_\ell=H_\ell^-$.
Pull back the two rulings and the thirteen exceptional divisors.
They have Gram matrix twice a unimodular matrix, by the degree
formula. The identities $\pi_*\pi^*=2$ and
$\pi^*\pi_*=1+\iota^*$ show that they span the positive
eigenspace rationally and integrally at odd $\ell$.
They are defined over $\F_p$ for $p=61,47$ by the displayed
discriminants. At odd $\ell$ the negative eigenspace is perfect
for the cup pairing and is the orthogonal complement.

\subsection{The curves at 61}
The graphs below are defined over $\F_{61}$. Choose $\alpha\in\F_{61^2}\setminus\F_{61}$ with $\alpha^2=2$.
As $61\equiv5\bmod8$, $2$ is a nonsquare in $\F_{61}$ and $\alpha^{61}=-\alpha$.
Use the graphs $y=P_i(x)/Q_i(x)$, $1\le i\le3$, with
\[
\begin{array}{c|ll}
i&P_i&Q_i\\\hline
1&10-3x&x+10\\
2&18x^2+41x+31&x^2+14x+31\\
3&5x^2+49x+48&x+6 .
\end{array}
\]
The numerators and denominators in each row are coprime.
Define
\begin{align*}
 R_1&=16x^4+24x^3-25x^2-24x,\\
 R_2&=6x^6+27x^5-10x^4-6x^3+5x^2+19x,\\
 R_3&=7x^5+16x^4+x^3+12x^2-7x .
\end{align*}
Multiplication in $\F_{61}[x]$ gives
\begin{equation}\label{factor}
 x(x-3)(P_i-Q_i)(P_i-3Q_i)
 ((x^2-3)Q_i^2+P_i^2-xP_iQ_i)=2R_i^2 .
\end{equation}
Let $G_i$ be the strict graph in $Y$. The two sections over
$G_i$ have generically $w=\pm\alpha R_i/Q_i^2$. Each extends
over the smooth complete curve $G_i$ by properness and gives
a smooth rational curve $C_i^\pm$, since a section of a separated
map is a closed immersion. The pullback divisor is their sum,
with both multiplicities one by the generic equation. Define
$D_i=C_i^+-C_i^-$. Both Frobenius and $\iota$ exchange the signs.

\begin{lemma}\label{gram}
The Gram matrix of $D_1,D_2,D_3$ is
\[
 M=\begin{pmatrix}-6&-2&-2\\-2&-10&2\\-2&2&-6\end{pmatrix},
 \qquad \det M=-256 .
\]
\end{lemma}
\begin{proof}
The nodes on the graphs, by substitution, are
\[
\begin{array}{c|l}
1&(0,1),(3,47),(17,3)\\
2&(0,1),(2,1),(3,47)\\
3&(0,8),(3,47),(17,3),(47,3),(\infty,\infty).
\end{array}
\]
For the respective degrees $n_i=1,2,2$ and node counts $b_i=3,3,5$,
we have $G_i^2=2n_i-b_i$. By adjunction $(C_i^\pm)^2=-2$.
Using $(C_i^++C_i^-)^2=2G_i^2$ yields $D_i^2=-8-2G_i^2$.
For two distinct graphs the intersection on $Y$ is
$n_i+n_j$ minus the number of common nodes, giving $1,1,3$.
The following list exhausts these intersection numbers with
distinct points off the branch. The sign is the ratio of the two
values $R_i/Q_i^2$ and $R_j/Q_j^2$ in $\F_{61}^\times$.
\[
\begin{array}{c|l}
ij&(x,y,\text{sign})\\\hline
12&(14,19,-)\\
13&(45,31,-)\\
23&(20,32,+),(35,57,-),(56,50,+)
\end{array}
\]
Thus all intersections are simple and each contributes twice
its sign to $D_iD_j$, from the two sheets. This proves the matrix.
\end{proof}

\subsection{The curve at 47}
We recall the graph from \cite{spec}. In $\F_{47}$ the line
$y=12(x+1)$ gives $y-1=12(x-3)$, $y-3=12(x-11)$ and
$x^2+y^2-xy-3=-8x(x-11)$. Hence $w^2=23x^2(x-3)^2(x-11)^2$.
The four nodes at $x=0,3,11,\infty$ account for the entire
branch intersection of degree eight. The strict graph lifts
to two disjoint rational curves exchanged by Frobenius since
$23$ is a nonsquare. Their difference $D$ has square $-4$.

\section{The complementary spectra}\label{spectra}
Let $F$ denote geometric Frobenius on $H_\ell$. Thus
the $p$-power morphism acts by pullback as $pF$ on middle
cohomology after identifying the twists. Write $W$ for the
perpendicular in $T_\ell$ to the $s$ divisor differences above,
where $(p,s)=(61,3)$ or $(47,1)$. It is a perfect summand at
odd $\ell$. For rational computations the decomposition works
at $2$ as well.

\begin{lemma}\label{spec}
The characteristic polynomial of $F$ on $W$ is $P_p(X)/p$ with
\begin{align*}
 P_{61}&=61X^4-112X^3+166X^2-112X+61,\\
 P_{47}&=47X^6+6X^5+49X^4+52X^3+49X^2+6X+47 .
\end{align*}
One member of each reciprocal pair gives a multiplicatively
independent family even modulo roots of unity. In particular
the geometric Picard ranks are $18$ and $16$, respectively.
\end{lemma}
\begin{proof}
For $q=p^j$ let $\eta_q$ be the quadratic character extended
by zero. The trace formula for the difference of point counts
on the cover and the blown-up base gives
\[
 s_j=\Tr((pF)^j\mid T_\ell)=-2+\sum_{x,y\in\F_q}\eta_q(f(x,y)).
\]
Indeed each affine fibre contributes its character value before
resolution. Each boundary line off their common node contributes
$-1$, the sum for a monic quadratic with distinct roots.
This sum follows by counting solutions to a difference of two
squares equal to a nonzero constant. At each rational node both
exceptional curves have $q+1$ points. All other cohomology
cancels by transfer. The finite sums reproduced in the supplement
agree with \cite{orient} and give
\[
\begin{array}{r|rrr}
p&s_1&s_2&s_3\\\hline
61&-71&3455&-1428095\\
47&-53&-2361&-407189
\end{array}
\]
Put $t_j=s_j-s(-p)^j$. For the monic polynomial of the
normalised operator the first coefficients after the leading
one are $-t_1/p$, $(t_1^2-t_2)/(2p^2)$ and
$(-t_1^3+3t_1t_2-2t_3)/(6p^3)$ by Newton's identities.
The middle coefficient is nonzero in each case. An orthogonal
operator in even dimension with determinant $-1$ would give an
anti-reciprocal polynomial with zero middle coefficient. Thus
reciprocity completes both polynomials.

Reduction modulo $3$ for $P_{61}$ and modulo $23$ for $P_{47}$
gives irreducible polynomials, as checked by the finite test below.
Each has exactly one root of $p$-adic valuation $-1$, its inverse
of valuation $1$ and all other roots of valuation zero, by the
Newton polygon since the penultimate coefficient is a unit.
In a multiplicative relation modulo torsion, apply an automorphism
of the splitting field taking a chosen root to the unique root
of valuation $-1$. Its inverse is absent among the other chosen
roots, so the valuation gives the vanishing of its exponent.
Transitivity follows from irreducibility. This proves independence.
Every divisor over the algebraic closure is defined over a finite
extension, so only the displayed divisor spaces can contribute
by injectivity of the rational N\'eron--Severi cycle map.
\end{proof}

\section{Pair tensors at double roots}\label{pairs}

Let $L$ be a finite free $\Z_\ell$-module with a perfect
symmetric form, and let $g$ be an isometry with simple spectrum
consisting of reciprocal pairs. Assume representatives from
these pairs are multiplicatively independent modulo torsion.
Let $\gamma$ be the inverse form in $L\otimes L$ and put
$\gamma_j=(g^j\otimes1)\gamma$ for $j\ge0$.
For $b\ge0$ let $B_b$ be spanned by products of the $\gamma_j$
on disjoint pairs partitioning $b$ labelled slots, with $B_0=\Z_\ell$.
Let $I_b$ be the integral tensors fixed by $g^h$ for some $h>0$.
Over a splitting field the fixed words are exactly those in which
each eigenvalue occurs as often as its inverse. Thus $I_b$ is
already the kernel of $g^{\otimes b}-1$ and is saturated.
Both spaces vanish in odd degrees.

\begin{prop}\label{clusters}
Suppose the reduced characteristic polynomial has no root
$1$ or $-1$ and each of its roots over the algebraic closure of
the residue field has multiplicity at most two. The following
conditions are equivalent.
\begin{enumerate}
\item $B_b=I_b$ for every $b$.
\item $B_2=I_2$.
\item The reduction of $g$ has one Jordan block at each root.
\end{enumerate}
\end{prop}
\begin{proof}
We may extend scalars to the integers of a finite unramified
extension splitting the residual polynomial. This is faithfully
flat and commutes with the kernel defining $I_b$.
Hensel factorisation and the Chinese remainder theorem split $L$
into summands for each residual root, with projectors polynomial
in $g$. They have rank one or two. Only reciprocal summands
pair, as is seen rationally, and they pair perfectly. Write
$E,E^\vee$ for such a pair. Projecting $\gamma_j$ to any
ordered pair of summands stays in $B_2$, since transposing a
polynomial in $g$ replaces $g$ by $g^{-1}$, itself polynomial
in $g$ by the unit constant term. Hence the slotwise decomposition
preserves $B_b$ as well as $I_b$.

In $E\otimes E^\vee$, rational invariants have rank $\rk E$.
If $\rk E=2$ and the reduction is scalar, all reduced pair tensors
there are proportional to the identity. They cannot span the
reduction of a saturated rank-two module. This proves the
necessity of the third condition already at degree two.

Conversely, fix the summand in each slot. There must be equally
many $E$ and $E^\vee$ slots for each pair, and the rational ranks
multiply over the pairs by independence. Rank-one pairs require
only the identity. For a rank-two pair with $n$ slots on each
side the rank contributed is
\[
 \sum_{j=0}^n\binom nj^2=\binom{2n}{n},
\]
by choosing the occurrences of the first eigenline and of its dual.
It suffices to produce that many independent reductions of products
in these slots.

Over the residue field choose $a,b$ in the rank-two block such
that $N=\bar g-\lambda$ satisfies $Nb=a,Na=0$, with $\lambda$
the residual root. The identity and $N$ are reductions of
polynomials in $g$ restricted to this block. Identify the first
side with a common two-dimensional space by $a\mapsto e,b\mapsto f$
and the second by $a^\vee\mapsto f,b^\vee\mapsto-e$.
The two reduced tensors then give
$e\otimes f-f\otimes e$ and $-e\otimes e$ across the sides.

Write $[ij]=e_i f_j-f_i e_j$ in labelled tensor slots.
All products of brackets on disjoint pairs with $e$ in the
remaining slots lie in the span of the available products.
Indeed, use
\[
 [ij][kl]=[ik][jl]-[il][jk]
\]
to eliminate a pair of internal brackets on opposite sides.
If internal brackets remain on one side, the other side has
surplus singletons. Apply $[ij]e_k=[ik]e_j-[jk]e_i$ to one of
them, decreasing the number of internal brackets. Once all
brackets cross, the singleton slots pair across the sides.

Order the $2n$ positions and consider words in $e,f$ with at
least as many $e$'s as $f$'s in every prefix. Pair each $f$
with the latest unused earlier $e$, keep unmatched $e$'s and
put a bracket on each pair, earlier index first. Its leading
word for lexicographic order $e>f$ is the prescribed word with
coefficient one. For $j\le n$ the number of such words with
$j$ letters $f$ is $\binom{2n}j-\binom{2n}{j-1}$, by reflecting
the first prefix with an excess $f$ in each excluded word.
Summing gives the required central binomial coefficient.
These independent reductions give full rank in the ambient
reduction, also after tensoring across the distinct pairs.
Since $I_b$ is saturated, Nakayama's lemma yields $B_b=I_b$.
\end{proof}

\section{The integral cycle map at 61}\label{integral}

\begin{proof}[Proof of Theorem~\ref{ta}]
Apply Proposition~\ref{clusters} to $W$ with $g=F$. By
Lemma~\ref{spec} the characteristic polynomial is $P_{61}/61$.
We have
\[
 P_{61}(1)=64,\quad P_{61}(-1)=512,\quad
 \disc(P_{61})=2^{23}\cdot113^2.
\]
At every odd $\ell\ne61,113$ the reduction is simple.
At $113$ we have
\[
 P_{61}\equiv61(X-19)^2(X-6)^2\pmod {113},\qquad
 19\cdot6\equiv1\pmod{113}.
\]
The two monic quadratic Hensel factors have unit resultant. In the discriminant of their product this resultant occurs squared, and the leading factor $61$ is a unit at $113$.
Each discriminant is divisible by $113$ and their valuations
sum to two, hence both equal one. A scalar reduction on a rank-two
block would make its discriminant divisible by $113^2$, by the
formula $(a-d)^2+4bc$ for the discriminant of a two by two
matrix with rows $(a,b),(c,d)$. This proves the Jordan condition.

Let $k$ contain $\F_{61^2}$. The classes of the eighteen divisors
have Gram determinant a signed power of two by Lemma~\ref{gram}
and the pullback calculation. They form a basis of a perfect
summand $A$ complementary to $W$ over $\Z_\ell$. A rational
point is available on a ramification ruling, which is isomorphic
to a projective line. Let $o$ denote that point. In bidegree
$(2,2)$ of the K\"unneth decomposition, pair tensors for $W$
are represented by graph classes. More precisely, from the graph
of the $61^j$-power morphism, viewed as a correspondence acting
by pullback, subtract $[S_{61}]\boxtimes o$ and
$61^{2j}o\boxtimes[S_{61}]$ to remove the outer degrees.
Indeed integrating the graph against the point in either projection gives degrees $1$ and $61^{2j}$, respectively. Multiply by $61^{-j}$ in $\Z_\ell$ and subtract the tensor on
$A$ given by $F^j$ applied to the first leg of its inverse form.
This is a linear combination of exterior products of the given
divisors because the inverse Gram matrix is integral at $\ell$.
The resulting class is $\gamma_j$ on $W$.

Integral K\"unneth has no torsion terms. Allocate twists $0,1,2$
to the slots of degrees $0,2,4$. All factors except $W$ are now
trivial Galois modules over $k$, and the $W$ slots have precisely
the invariant tensors of Proposition~\ref{clusters}. This proves
surjectivity. If $k$ does not contain $\F_{61^2}$, realise a
fixed class after the quadratic extension and push forward.
The resulting class is twice the prescribed class and $2$ is a unit.
\end{proof}

\subsection{Ten other reductions}
The method allows one to use a spectral separation test when
explicit divisor representatives are unavailable.

\begin{prop}\label{other}
Let $X$ be a K3 surface with a rational point over a finite field
of characteristic $p\ge5$. Suppose the characteristic polynomial
of geometric Frobenius on twisted middle cohomology is $HP$,
with monic rational factors, all roots of $H$ of order dividing
$d$, and $P$ irreducible and reciprocal of even degree. Suppose
exactly one root of $P$ has strictly negative $p$-adic valuation.
For odd $\ell\ne p$ assume
\[
 \ell\nmid d,\qquad
 v_\ell\operatorname{Res}_z(P(z),z^{2d}-1)=0,\qquad
 v_\ell\disc(P)\le2.
\]
Here $z$ is an indeterminate. If $d$ is
even one may replace $2d$ by $d$. Then the integral Tate maps of
Theorem~\ref{ta} are surjective on every power over every finite
extension.
\end{prop}
\begin{proof}
The roots of $P$ give independent reciprocal pairs modulo torsion
by the valuation argument of Lemma~\ref{spec}. By the Tate theorem
for divisors \cite{Charles}, over the extension of degree $d$ the
rational fixed space is the geometric N\'eron--Severi space.
Indeed divisor eigenvalues are roots of unity and Frobenius acts
on the divisor space through a finite group. Its form is
nondegenerate by the index theorem. Its perpendicular has no
fixed vector for the $d$th power, hence no generalised eigenspace
for a root of $H$. The divisor space thus accounts for the full
factor $H$.

Both monic factors are integral at $\ell$ since the roots are
integral there. The resultant gives an integral primary splitting
by the Chinese remainder theorem, orthogonal because inverse
roots stay in their respective factors. The integral divisor
lattice is saturated by the Kummer sequence, since the quotient
is the torsion-free Tate module of the geometric Brauer group.
Thus the first summand is generated by divisors, whose classes descend
to the degree $d$ extension since $\operatorname{Pic}^0=0$
and finite fields have trivial Brauer group.

No residual root of $P$ equals its inverse. A root of multiplicity
$m$ and its inverse force discriminant valuation at least
$2(m-1)$. Indeed the Sylvester matrix for $P,P'$ has residual
nullity at least that large by the degree of their common divisor.
Thus at most a single pair of double roots occurs. In this case
both quadratic Hensel factors over an unramified extension have
discriminant valuation exactly one, giving the Jordan condition
as at $113$. Apply Proposition~\ref{clusters}, the graph argument
and transfer along an extension of degree dividing $d$. The
integral K3 cohomology used here follows also by lifting a K3
surface to characteristic zero and applying smooth proper base
change \cite{Huy}.
\end{proof}

For the eleven reductions of \eqref{model} of geometric Picard
number $18$ or $20$ below $80$, we use the spectra of \cite{orient}.
The table gives $d$, the coefficients of $pP$ from the leading
term to the middle, and all odd $\ell\ne p$ left undecided by Proposition~\ref{other} alone.
\[
\begin{array}{rcrl}
p & d & \text{coefficients}&\text{outside test}\\\hline
17&2&(17,6,26)&3\\
19&2&(19,-10)&3,7\\
23&2&(23,24,50)&3\\
29&4&(29,64,86)&7,17\\
31&2&(31,-60,90)&17\\
41&4&(41,-10,-46)&7\\
43&2&(43,4,34)&7\\
53&2&(53,-54,74)&3,5\\
61&2&(61,-112,166)&\varnothing\\
67&2&(67,60,98)&3,7,11\\
73&2&(73,-74)&3,5,11
\end{array}
\]
Indeed the rulings and node classes have eigenvalues of order
at most two. In the negative part, removing the sign and the
cyclotomic factors of the sextics in \cite{orient} gives the
displayed irreducible factors. Their penultimate coefficients
are units at $p$. The accompanying code performs the divisions,
irreducibility tests and resultant and discriminant calculations.
Exclusion from this criterion is not a failure of the cycle map.

\section{A criterion without a multiplicity bound}\label{general}
Let $X/\F_q$ be a K3 surface of characteristic $p\ge5$ with
a zero-cycle of degree one. Write $R=\Z_\ell$, $\ell\ne p$ odd,
and let $g$ act by geometric Frobenius on $H=H^2_{\et}(X_{\bar{\F}_q},R(1))$.
Let $N$ be the geometric divisor lattice over $R$, and $d$ the
order of $g$ on $N$. Assume $\ell\nmid d$, that $N$ is unimodular
and that $W=N^\perp$ has positive even rank $2r$ with distinct
reciprocal pairs, independent modulo roots of unity as in
Lemma~\ref{spec}. Over the degree $d$ extension define elementary
classes as exterior products in disjoint slots of point and
fundamental classes, divisors and graphs of nonnegative powers
of Frobenius, allowing permutation and $R$-linear combinations.
Pairs can equivalently be projected to the middle degree by
subtracting the outer terms. The divisor projector is available
by the inverse Gram matrix. Frobenius graphs in these coordinates
give the operators $g^j$ after division by the unit $q^j$, up to
transposition.

\begin{prop}\label{cyc}
The following conditions are equivalent.
\begin{enumerate}
\item The reduction of $g$ on $W$ is cyclic, i.e.\ its minimal
polynomial has degree $2r$.
\item Elementary classes generate all integral Tate classes on
all powers over the degree $d$ field and its finite extensions.
\item They generate the Tate lattice in the $W\otimes W$
projection of the square over the degree $d$ field.
\end{enumerate}
If they hold, transfers suffice over every finite extension of
$\F_q$. Failure of cyclicity tests this particular system of
generators only.
\end{prop}
\begin{proof}
Identify $W\otimes W$ with $\End_R(W)$ by its perfect form.
The centralizer of $g^d$ is saturated of rank $2r$, since the
eigenvalues of $g^d$ are distinct. The projected elementary
classes span $R[g]$, also allowing the inverse by Cayley--Hamilton.
Its image modulo $\ell$ has dimension the degree of the residual
minimal polynomial. Thus (3) implies (1).

Assume (1). Neither sign can occur in the residual spectrum.
Indeed each sign has even multiplicity by reciprocity pair by
pair. Its primary summand is nondegenerate by orthogonality
to the other primary spaces. There the Cayley transform
$(g-\varepsilon)(g+\varepsilon)^{-1}$ for sign $\varepsilon$
is skew-adjoint in the residue field. Its kernel would have
dimension one by cyclicity. This contradicts even rank of an
alternating matrix on an even-dimensional space.

Adjoin a perpendicular line of norm one with identity action.
On $R\oplus W$ the operator $1\oplus g$ has determinant one,
is cyclic modulo $\ell$ by disjoint spectra, and its sum with
the identity is invertible. Apply the even-degree assertion
of \cite[Proposition 9.3]{orient}. It gives integral generation
of the tensors fixed by an even positive power by pairs from
operator powers and singletons from the identity line, for every
even tensor degree. Project each slot back to $W$. All singleton
terms disappear. Every fixed tensor on $W$ was already a fixed
tensor on the larger lattice. Odd tensor degrees on $W$ contribute
zero by independence of the pairs. The same independence makes
the fixed lattice independent of the positive power used,
by computing over a splitting field and intersecting with the
lattice. Putting back the divisor and outer K\"unneth slots proves
(2), which implies (3). Transfer from the compositum has degree
dividing $d$ and proves the final assertion.
\end{proof}

A convenient sufficient test uses the monic polynomial $P$ on
$W$. Pass to an unramified extension splitting the reduction.
If for every repeated root $\lambda$ one lift $a$ satisfies
$v_\ell(P(a))=1$, the operator is cyclic. In fact
$\det(a-g)$ has valuation one, so reduction of $a-g$ has nullity
one by elementary divisors. This means one Jordan block for each
such root. Simple roots need no test. The valuation-one condition
is independent of the lift by Taylor expansion. In particular
the mechanism at $61$ is insensitive to the tensor degree and
the number of colliding roots, provided cyclicity survives.
The proof of Theorem~\ref{ta} above is independent of the
odd-rank result used here.

\subsection{A collision with a divisor character}
We now allow nonunimodular divisor lattices. The point of the
next argument is that a primary space can contain both algebraic
and transcendental lines.
\begin{lemma}\label{mix}
Let $R'$ be the integers of an unramified extension of $\Q_\ell$.
Let $U$ be free of rank two over $R'$ with a rational splitting
into a fixed line and a line of weight one for a one-dimensional
torus. Give $U^\vee$ the dual action. In
$U^{\otimes a}\otimes (U^\vee)^{\otimes b}$ the intersection with
the rational weight-zero space is generated by fixed primitive
vectors in the single slots and identity tensors between opposite
types of slots.
\end{lemma}
\begin{proof}
Take a primitive fixed vector $e$ in $U$, extend it to a basis
$e,f$, and take a primitive fixed vector $\alpha$ in $U^\vee$.
If $\alpha(e)$ is a unit the splitting is integral and the two
weight lines are separated by subtracting the fixed projector
from the identity. Every balanced word factors as claimed.

Otherwise $\alpha$ reduces to a nonzero multiple of $f^\vee$.
Identify the residual dual with the original two-space by the
alternating form in this basis. The residual singletons become
multiples of $e$ and each identity becomes up to sign the bracket
$e\otimes f-f\otimes e$ across opposite types. Write $m=a+b$.
For each $j\le\min(a,b)$ the span of these diagrams using $j$
brackets contains the diagrams with unrestricted bracket ends.
Indeed a same-type bracket and an opposite-type singleton can be
rewritten using
\[
 [12]e_3=[13]e_2-[23]e_1 ,
\]
where subscripts indicate slots. Opposite monochromatic brackets
are replaced by mixed brackets using the Pl\"ucker relation
$[12][34]=[13][24]-[14][23]$. After the latter replacements,
if any same-type bracket remains, the other type has enough
singletons since it has at least $j$ slots. This proves the span
assertion.

For each word with $j$ letters $f$ and at least as many $e$'s
as $f$'s in each prefix, match every $f$ to an unmatched preceding
$e$. The bracket diagram with remaining singleton $e$'s has
this leading word for $e>f$. By prefix reflection this gives
$\binom mj-\binom m{j-1}$ independent vectors, taking the second
binomial to be zero at $j=0$. Different $j$ have disjoint supports.
Their ranks sum to $\binom m{\min(a,b)}$. This equals the rational
invariant dimension $\sum_j\binom aj\binom bj$ by Vandermonde.
A full unit minor proves saturation and the claim.
\end{proof}

\begin{prop}\label{p29}
The pair $(p,\ell)=(29,7)$ in the table satisfies the integral
Tate assertion on all powers over every finite extension.
\end{prop}
\begin{proof}
The negative-space polynomial at $29$ is
\[
 (x-1)(x^2+1)P(x),\qquad
 29P(x)=29x^4+64x^3+86x^2+64x+29.
\]
The reduction of $29P$ is $(x-2)(x+3)(x^2+1)$ modulo seven.
After an unramified quadratic extension take the primary
summands by residual eigenvalue. Their projectors are integral
polynomials in Frobenius by Hensel lifting and the Chinese
remainder theorem. Primary summands pair perfectly with the
inverse summands, by adjunction and unimodularity. Each of
the two roots of $x^2+1$ gives a rank two summand containing
one divisor line and one other line. They are dual to each
other. The other nondivisor roots $2,4$ give mutually dual
rank one summands. The remaining summands are algebraic, by
the divisor theorem and saturation as in Proposition~\ref{other}.

Over a field containing $\F_{29^4}$ the invariant condition on
the rational tensor powers is balancing in each of the two
nondivisor pairs separately, by irreducibility and the unique
negative valuation. Apply Lemma~\ref{mix} to the first pair
and ordinary pairing to the second. The primitive fixed
singletons are divisor classes by saturation. The identity
tensors on the primary pairs are obtained from the middle
diagonal by the polynomial projectors, hence from graphs.
This proves generation integrally after scalar extension
(the bases on disjoint groups give a unit minor by tensor
product). Faithful flatness descends it. Transfer divides by
a divisor of four, a unit at seven.
\end{proof}

\section{Integral cycles on the volume line}\label{volumes}

We record the determinant normalisation used in \cite{spec}.
The cup pairing on $T$ has determinant $h=-2^7$. Indeed the
invariant lattice on the complex surface is algebraic by the
integral $(1,1)$ theorem and the invariant rational calculation.
An invariant line bundle admits an involution linearisation by
rescaling the isomorphism with its pullback so its square is one.
Here $\operatorname{Pic}^0=0$. Twisting by ramification curves
makes all stabiliser actions on fibres trivial since the five
components are disjoint and a local transverse parameter changes
sign. The resulting bundle descends to the quotient, by averaging
a local generator along the branch and by free descent elsewhere.
Thus the five ramification classes together with pullbacks
generate the invariant lattice. Their doubles are pullbacks
of the strict branch components. Modulo two, the exceptional
coordinates of these components at crossings record the incidence
matrix of a connected graph with five vertices. Its only relation
is their total sum, which is even in $\operatorname{Pic}(Y)$
because the branch is $-2K_Y$. The index over the pullback
lattice is therefore $2^4$, giving absolute determinant
$2^{15-8}=2^7$. Its primitive perpendicular in the unimodular
K3 lattice has the same absolute determinant. The signature
$(2,5)$ gives the sign.

\subsection{An integral alternating sum}
For $p=61$ or $47$ let $\Gamma_j$ denote the graph of the
$p^j$-power morphism, and use a rational point $o$ as above.
Define integral correspondences
\[
 B_j=\Gamma_j-[S_p]\boxtimes o-p^{2j}o\boxtimes[S_p],
 \qquad C=B_1-{}^t B_1 .
\]
On middle cohomology $C$ is the pair tensor of $p(F-F^{-1})$,
because transposition is adjunction. Its other components vanish.
It vanishes on the pullback and divisor spaces since $F^2=1$
there, so it belongs rationally to $W\otimes W$.

Order the $s$ divisors from Section~\ref{curves} as $D_1,\dots,D_s$,
using $D_1=D$ at $47$. Put $u=(7-s)/2$. For every injection of
the ordered divisors into seven labelled positions, pair the
$2u$ remaining positions in all possible ways. Order each pair
increasingly and the pairs by their first entries.
Put $D_i$ in its assigned slot and $C$ in each pair. Multiply
this exterior product by the sign of the list of divisor positions
followed by the ordered pairs. Sum over the injections and
matchings to define $V_p$. This gives $630$ terms at $61$ and
$105$ at $47$. This is an integral cycle over $\F_{p^2}$.

\begin{lemma}\label{pf}
Let $d$ be the determinant of the divisor Gram matrix, and
write $A=p(F-F^{-1})|_W$. Then $[V_p]=c_p\Omega_p$ and
\[
             c_p^2=\frac{d}{h}\det A
                  =\frac{d}{h}p^{2u-2}P_p(1)P_p(-1).
\]
\end{lemma}
\begin{proof}
Work over a splitting field in characteristic zero. In a basis
consisting of the $D_i$ followed by a basis of $W$, the matching
sum is alternating since $C$ changes sign on interchanging its
legs and blocks of length two commute. Its coefficient at the
ordered basis word is the Pfaffian of the skew matrix $AG^{-1}$,
where $G$ is the Gram matrix of the $W$ basis. Indeed the first
$s$ slots must take the $D_i$ in order and the remaining sum
is exactly the signed matching formula for the Pfaffian.
The square of the change-of-basis determinant from this ordered
basis to the reference coordinates is $d\det(G)/h$. Multiplying
by $\det(AG^{-1})$ gives the first equality. On an inverse pair
$\lambda,\lambda^{-1}$ the contribution to
$\det(F-F^{-1})$ is $-(\lambda-\lambda^{-1})^2$, also the
product of the values at $1,-1$ of its monic quadratic.
Multiplication gives the second equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tb}]
At $61$ insert $d=-256$, $u=2$, and the values $64,512$.
At $47$ insert $d=-4$, $u=3$, and the values $256,128$.
The resulting absolute coefficients are those asserted.
Rational identities with these integral right sides hold in
torsion-free integral cohomology. The negative eigenspace is a
primitive sublattice even at two, being the kernel of $1+\iota^*$.
An ordered basis extends to a basis of middle cohomology, in
which $\Omega_p$ has a coefficient one. This proves the exact
divisibilities for these cycles.
\end{proof}

\begin{prop}\label{allvolume}
Let $X/\F_q$ be a K3 surface with a zero-cycle of degree one.
In twisted integral middle cohomology at $\ell\ne p$ take a
primitive nondegenerate Frobenius-stable sublattice $T'$ of
rank $s+2u$, with determinant $h'$ in a chosen basis. Suppose
the square of normalised Frobenius $g$ acts trivially on the
rational orthogonal complement of $T'$. Inside $T'$ take $s$
divisor classes over $\F_{q^2}$ of nonzero Gram determinant $d'$.
Let $P$ be the monic characteristic polynomial on their
perpendicular inside $T'$, and suppose $P(1)P(-1)\ne0$.
There is a cycle with class $c\Omega_{T'}$ over $\F_{q^2}$, where
$\Omega_{T'}$ is the alternating sum of the chosen basis and
\[
 c^2=(d'/h')q^{2u}P(1)P(-1).
\]
In particular when the right side is a unit the specialised
volume is generated integrally at $\ell$.
\end{prop}
\begin{proof}
Repeat the signed injection and matching construction with
$s+2u$ slots, replacing $p$ by $q$ and the point by the chosen
zero-cycle. The skew graph vanishes on both discarded spaces
because $g=g^{-1}$ there. The preceding Pfaffian computation
therefore applies with the displayed Gram determinants and the
monic polynomial. The sign argument also works when $s$ is even.
Primitivity extends the chosen basis to an integral basis, so
an integral class in the rational volume line has integral
coefficient. No factorial has been inverted.
\end{proof}

\section{A linear test for horizontal cycles}\label{horizontal}

Let $E=\Q(\sqrt{-6})$ and $R=\Z[1/2]$. Both primes under
consideration are inert in $E$ by the quadratic residue test.
We use $E$ because it is the orientation field of the surface
\cite{orient,spec}. Let $P$ be the external seventh power of the
correspondence $(1-\iota^*)/2$. Define
\[
 \mathcal C=\{Z\in P_*\CH^7(S_E^7)_R :
             \cl_{\rm B}(Z)=a(Z)\Omega\text{ for some }a(Z)\in R\},
 \qquad \vI=a(\mathcal C).
\]
Here the subscript $R$ means extension of coefficients, and
$\cl_{\rm B}$ is the Betti cycle class using a fixed embedding
in $\C$. This definition of the odd volume ideal does not
require a description of all Hodge classes. By the calculation
of the Hodge group in \cite{spec} the volume condition is in
fact automatic on the projected cycles. In particular these
are the horizontal inputs to the tests of that paper.

Fix places and take Chow specialisation
$Z_p=\spc_p Z$ by closure and restriction on the smooth model
\cite[\S20.3]{Ful}. Use a dot for the degree of a zero-dimensional
intersection and define
\begin{align*}
 L_{61}(Z)&=Z_{61}\cdot
 (D_1\boxtimes D_2\boxtimes D_3\boxtimes B_1\boxtimes B_1),\\
 L_{47,j}(Z)&=Z_{47}\cdot
 (D\boxtimes B_1\boxtimes B_1\boxtimes B_j),\qquad j=1,3.
\end{align*}
The $B_j$ in each formula are taken at the indicated prime.
The second test uses the same middle components as \cite{spec}
after projection on the negative space.

\begin{prop}\label{linear}
For fixed signs independent of $Z$ one has
\[
 U(Z)=\frac{L_{61}(Z)}{2^{16}}=\pm61\,a(Z),\qquad
 V(Z)=\frac{686L_{47,1}(Z)-L_{47,3}(Z)}{2^{13}}
       =\pm47^2 a(Z).
\]
Consequently $(U(Z),V(Z))=a(Z)R$ as ideals in $R$, and
$U(\mathcal C)+V(\mathcal C)=\vI$. In particular the single
intersection at $61$ detects the exact valuation at every
odd prime other than $61$, including $3$ and $47$.
\end{prop}
\begin{proof}
The specialisation of the class equals $a(Z)\Omega_p$ at
every auxiliary prime by smooth proper base change and
compatibility of cycle classes with specialisation. One may
make the comparison for both fibres at a single auxiliary
prime, for example $5$. Degrees of intersections belong to
$R$, so the resulting equalities hold in $\Q$.

Since $\langle\Omega_p,\Omega_p\rangle=7!h$, pairing $V_p$
with $\Omega_p$ gives $7!h c_p$. The number of signed placements
in the definition of $V_p$ is $7!/(2^u u!)$. Each gives the
same pairing after its sign is included. Each $C$ may be replaced
by $2B_1$ inside this pairing because transposing its two slots
changes the sign of the alternating tensor. Hence
\[
 \langle\Omega_p,D_1\otimes\cdots\otimes D_s
            \otimes [B_1]^{\otimes u}\rangle=u!\,h c_p,
\]
where $D_i$ also denotes its class. At $61$ this gives the
first formula. At $47$ it gives $L_{47,1}=6h c_{47}a(Z)$.

For the last graph at $47$, choose dual eigenvectors for each
reciprocal pair $\lambda_i,\lambda_i^{-1}$ on $W$ and put
$y_i=\lambda_i+\lambda_i^{-1}$. In the pairing with the
volume, different graphs must take different pairs. For a
fixed pair on the last graph there are two assignments of the
first graphs with equal sign. The difference between the two
orders within the last pair replaces the factor
$47(\lambda_i-\lambda_i^{-1})$ by
$47^3(\lambda_i^3-\lambda_i^{-3})$.
The ratio is $47^2(y_i^2-1)$. All assignments with three first
powers had equal contribution since interchanging two blocks
has positive sign. Hence
\[
 L_{47,3}=2\cdot47^2\sum_i(y_i^2-1)h c_{47}a(Z)
         =4114 h c_{47}a(Z).
\]
Indeed the $y_i$ are the roots of $47Y^3+6Y^2-92Y+40$ by
Lemma~\ref{spec}. Now $686\cdot6-4114=2$ gives the second test.
Finally $507\cdot61-14\cdot47^2=1$. The two signs may differ
without affecting the ideal identity.
\end{proof}

\subsection{The unresolved lifting problem}
By Theorem~\ref{tb} each fibre admits a cycle with primitive
volume class at all odd primes away from its characteristic.
The extra divisors do not lift individually in the negative
eigenspace since the geometric Picard number in characteristic
zero is fifteen \cite{spec}. Even an equality of special-fibre
classes with a transported Betti class does not furnish a lift
by algebraic cycles. The identity in Proposition~\ref{linear}
applies to the two specialisations of the \emph{same} horizontal
input. In particular the B\'ezout relation cannot be applied to
$V_{61}$ and $V_{47}$ as if they were cycles on a common fibre.
The open question is whether a finite family of horizontal
inputs has intersection values jointly generating $R$.
Equivalently, does $\vI=R$? Theorem~\ref{ta} addresses only the
finite-field integral Tate problem.

\section{Two residual pairs and a single descent test}\label{p2geom}
We consider the quartic rows $(p,\ell)=(53,5),(67,3)$.
A geometric Tate class means a class over the algebraic closure
fixed over some finite extension. Algebraicity of all such
classes over one finite extension is weaker than surjectivity
over every prescribed field.

\begin{lemma}\label{hunit}
Let $S,S'$ be complex projective K3 surfaces and $\ell$ odd.
A rational Hodge isometry $H^2(S,\Q)\to H^2(S',\Q)$ carrying
the $\Z_{(\ell)}$ lattice onto the corresponding lattice is induced in middle degree by an
algebraic correspondence with coefficients in $\Z_{(\ell)}$.
\end{lemma}
\begin{proof}
Use integral markings of both surfaces by the same K3 lattice, so that the rational isometry becomes a rational orthogonal operator. The two periods can differ. First decompose the operator into reflections in primitive
integral vectors of square $2n$ with $\ell\nmid n$.
Over the local ring $\Z_{(\ell)}$ the K3 lattice is unimodular
and two is invertible. In any nonzero unimodular summand choose
a unit-norm vector $x$, possible by polarisation modulo $\ell$.
For its image $y$ at least one of $x-y,x+y$ has unit norm,
as their squared norms sum to $4(x,x)$. In the first case
reflection in $x-y$ sends $y$ to $x$. In the second use
$x+y$ and then $x$. Continue on the unimodular perpendicular.
Clearing denominators and making each vector primitive only
rescales it by a local unit.

Carry the period forward along this chain in the marked K3
lattice. Each intermediate period is realised by a complex
K3 surface by period surjectivity \cite{Huy}, and it is projective
since the rational image of a positive algebraic class remains
positive of type $(1,1)$ and can be made integral. Use the given surfaces $S$ and $S'$ at the two ends, since the composed map matches their period lines. Thus each step is a reflective rational
Hodge isometry between projective K3 surfaces.

We recall the denominator point of the construction of
\cite[\S\S1.2--1.3]{Bus}. Put $m=|n|$. The twist is given by
the reflection vector divided by $n$, hence its order divides
$m$. In formula (1.3) and the explicit isometry following it the
point vector maps to a vector of rank $-n$. The optional middle
sign does not affect this rank. With compatible cocycles the
derived tensor power $V=\mathcal E^{\otimes m}$ of the twisted
kernel is untwisted. Its virtual rank is $r^m$, $|r|=m$ for
the rank $r$ of the kernel. The ordinary mixed class, up to
sign, is the middle K\"unneth component of the $m$th root
of $\operatorname{ch}(V)$ times the square root of the Todd class.
This uses the positive tensor exponent $m$ also for a negative
square, changing the numerator of the rational twist accordingly.
At constant term $r^m$ the first two coefficients of the root
expansion are $1/(mr^{m-1})$ and
$(1-m)/(2m^2r^{2m-1})$. These and the denominator two in
$\operatorname{ch}_2$ are local units in the denominators.
The Todd terms in degree four are pulled back from the factors
and give no mixed contribution. Integral Chern classes of $V$
and the algebraic middle projectors therefore give the desired
local correspondence. Compose along the chain.
\end{proof}

Use $g$ for normalised Frobenius, $R=\Z_\ell$ and $W$ for
the orthogonal complement of geometric divisors over $R$.
Write the polynomial of $g$ on $W$ as
$(px^4+ax^3+bx^2+ax+p)/p$ and set
\[
 y=g+g^{-1},\quad
 D=a^2-4p(b-2p),\qquad
 Z=(2py+a)/\ell .
\]
Extend $Z$ by zero off $W$ in middle cohomology. Here $Z$ is
initially a rational operator.
\begin{prop}\label{twogeom}
For each of the two pairs all geometric integral Tate classes
on every power are algebraic over one finite extension independent
of the power. On the original field and on each of its finite
extensions the following more precise assertions hold.
\begin{enumerate}
\item If $Z$ is not integral, the integral Tate maps are
surjective in every degree on all powers.
\item If $Z$ is integral, the maps are surjective on all powers
if and only if the single class $Z$ on the square is algebraic
over the given field with $R$ coefficients. The cokernel on the
$W\otimes W$ component is either zero or $(R/\ell R)^2$.
\item In both cases the cokernel on the $n$th power is killed
by $\ell^{\lfloor n/2\rfloor}$.
\end{enumerate}
\end{prop}
\begin{proof}
The characteristic polynomials in the table give
\[
\begin{array}{c|c|r|r|r|l}
p&\ell&a&b&D/\ell^2&\text{monic reduction}\\\hline
53&5&-54&74&388&(x^2+x+1)^2\\
67&3&60&98&1472&(x^2+1)^2
\end{array}
\]
The reduced quadratics are irreducible and different from
the divisor factors, whose roots are signs. Thus the integral
orthogonal splitting and divisor generation over the quadratic
extension follow as in Proposition~\ref{other}. The projector
to $W$ is available over the original field by transfer and
division by two. The planes have independent reciprocal pairs
in characteristic zero by the table's valuation test. The
untwisted Frobenius has just one unit eigenvalue, so the
surfaces are ordinary by the crystalline Frobenius polynomial.
Over an unramified splitting extension of $R$ there are two
dual primary summands of rank two. The actions on them are
inverse transposes. Either both reductions are cyclic on these
summands or both are scalar. Since $Z^2=D/\ell^2$ on $W$ and
$2py+a$ reduces to zero on both eigenvalues, the scalar case
implies integrality of $Z$. Conversely the derivative of
$x+x^{-1}$ does not vanish at either eigenvalue, so a nontrivial
Jordan block prevents integrality. In that case
Proposition~\ref{cyc} applies.

Now suppose $Z$ integral. The algebra $R[g,Z]$ on $W$ splits
over an unramified extension into four integral lines. Indeed
$Z$ splits first by its two roots distinct modulo $\ell$.
On each of the two resulting planes $g$ has a quadratic
polynomial with two distinct residual roots, by $y=(\ell Z-a)/(2p)$.
The resulting four projectors are integral polynomials in the
two operators. Thus $R[g,Z]$ is the full integral centralizer
of $g$ by faithful flatness. Its basis is $1,Z,g,gZ$ by the
two quadratic relations and rank four. By the same argument
$1,y,g,gy$ is a basis for $R[g]$ (use $g^{-1}\in R[g]$).
The quotient of these orders is $(R/\ell R)^2$, generated
by $Z$ and $gZ$ modulo $R[g]$. The residual quadratic of $g$
acts irreducibly on this quotient. Consequently any subgroup
of algebraic correspondences between the two orders, stable
under composition by $g$, is one of the two orders.

The $W$ pair classes are the centralizer under perfect duality,
also for any positive power of Frobenius. Over the unramified
splitting ring each balanced word is a product of projected
pair classes because opposite lines pair perfectly. Descent of this spanning assertion is by faithful flatness. Each pair
becomes algebraic on multiplication by $\ell$, since
$\ell Z\in R[g]$. Putting back the divisor slots over the
quadratic extension and transferring proves assertions (2)
and (3), including necessity by the square. Transfer in the
sufficient direction uses $Z$ over the field in question.

It remains to produce the class geometrically. Use the canonical
lift over Witt vectors, embedded on its generic fibre into
$\C$. By \cite[Theorem~3.1 and Proposition~3.5]{Tael}, Frobenius on the
lift is rational and Hodge, agreeing with the given operator
after normalisation and comparison, and the divisor lattice
specialises isomorphically. The orthogonal projector and $Z$
therefore come from rational Hodge endomorphisms. On $W$
put $K=(g-g^{-1})(Z+c)$, for a rational integer $c$, and put
$K=0$ on the divisors. This is skew-adjoint. Choose $c$ so
$1-K$ is invertible at $\ell$. In fact on one residual
$g$-line let $\delta$ be the difference of its eigenvalue
and its inverse. The two forbidden signs of
$\delta(\pm\sqrt{D/\ell^2}+c)=\pm1$ can be avoided as follows.

Take $c=1$. The inverse of $\delta$ has trace zero from
$\F_{\ell^2}$ to $\F_\ell$. If the square root belongs to
$\F_\ell$, the left factor $1\pm\sqrt{D/\ell^2}$ is in
$\F_\ell$ and cannot equal $\pm1/\delta$. Otherwise that
factor has trace two. The same reasoning applies on the
opposite primary space.

The Cayley transform $u=(1+K)(1-K)^{-1}$ is a rational
Hodge isometry integral at $\ell$, hence realised by
Lemma~\ref{hunit}. Its specialisation is an algebraic
correspondence over a finite extension. More explicitly a
complex algebraic cycle class on the lift can first be realised
over the algebraic closure of its field of definition by
spreading its finitely many components over a connected base
and taking a closed point. The cycle class is constant in the
fixed cohomology by compatibility with specialisation. The
resulting finite data descend to a finite extension of the
fraction field, and specialising the smooth proper model gives
the assertion \cite[\S20.3]{Ful}. On $W$, $u+1$ and $g-g^{-1}$
are invertible over $R$. Their inverses are integral polynomials
in the restricted operators by Cayley--Hamilton. We first
compose on both sides with the algebraic projector onto $W$,
so the identity in this calculation is that projector.
Thus the formula
\[
        Z=(g-g^{-1})^{-1}(u-1)(u+1)^{-1}-1
\]
recovers $Z$ after that extension. Adjoin the divisor field
as well and apply the pair argument. This is one field for
every power. Its degree need not be prime to $\ell$, so the
geometric conclusion alone does not imply descent.
\end{proof}

\section{A single residual sign of valuation one}\label{signcase}
We now give a bound independent of the number of factors in
six of the remaining cases. For a primitive orthogonal direct
summand $L$ of the twisted middle lattice we write $\Omega_L$
for the alternating sum of an integral basis in its tensor power
of degree $\rk L$. We use coefficients $R=\Z_\ell$ throughout.
The volume of this smaller lattice is a different class from
the volume in seven slots considered earlier.

\begin{lemma}\label{unpin}
Let $H_0$ be a unimodular quadratic lattice over $R$ for odd
$\ell$, with a semisimple isometry $g$ in characteristic zero.
Suppose its characteristic polynomial is
$(x-\varepsilon)^s f(x)$, where $\varepsilon=\pm1$,
$f$ is monic reciprocal of degree $2r>0$,
$\bar f=(x-\varepsilon)^{2r}$ and $v_\ell(f(\varepsilon))=1$.
Put $N=\ker(g-\varepsilon)$ in $H_0$. Then $s\ge1$ and
$N=N_0\perp Rv$ with $N_0$ unimodular and $v_\ell((v,v))=1$.
On $L=H_0\cap N_0^\perp$ the residual isometry is cyclic,
and $\rk L=2r+1$.
\end{lemma}
\begin{proof}
Over the fraction field the $\varepsilon$-eigenspace is
nondegenerate by orthogonality of noninverse eigenvalues.
Let $W=N^\perp$ in $H_0$. The characteristic polynomial on
$W$ is $f$. As $W$ is primitive and $H_0$ unimodular the
orthogonal projection of $H_0$ to the rational span of $W$
is $W^\vee$. Indeed each linear form on $W$ extends by a
module complement. Similarly the other projection is $N^\vee$.
The common quotient $H_0/(N\oplus W)$ identifies by projection
with both discriminant modules, since the kernels after
projection modulo $W$ or $N$ are exactly $N\oplus W$.

The map $g-\varepsilon$ kills $N$ and takes $H_0$ into $W$.
Consequently $(g-\varepsilon)W^\vee\subseteq W$. The cokernel
on $W$ has length one by the determinant, so the discriminant
module has length at most one by injectivity on the rational
moving part. Length zero is impossible. Otherwise $W$ would
be unimodular and the reduction of $(g-\varepsilon)$ on $W$
would have nullity one. Its Cayley transform obtained by
right multiplication by $(g+\varepsilon)^{-1}$ is skew-adjoint.
The corresponding alternating matrix in even dimension cannot
have odd nullity. Thus the length is exactly one. Orthogonal
elimination over $R$ now splits off unit vectors from $N$
until a line of valuation one remains. At each step a unit
Gram entry gives a vector of unit norm by polarisation,
and two remaining nonunit elementary divisors would contradict
length one.

The restriction to $L$ has characteristic polynomial
$(x-\varepsilon)f(x)$. On this summand
\[
             f(g)x=\frac{f(\varepsilon)}{(v,v)}(x,v)v .
\]
The scalar is a unit and $v$ is primitive in the unimodular
lattice $L$, so this matrix is nonzero modulo $\ell$.
The nilpotency index of $\bar g-\varepsilon$ is therefore
$2r+1$, proving cyclicity.
\end{proof}

\begin{theorem}[A single sign collision]\label{sixsign}
For the following pairs in the table of Section~\ref{integral}
the integral Tate cokernel is killed by $\ell$ on every power,
in every degree, over every finite extension of the ground field:
\[
\begin{array}{c|c|r|r|r|r}
p&\ell&\varepsilon&pP(\varepsilon)&d&\rk L\\ \hline
29&17&1&272&4&3\\
31&17&-1&272&2&3\\
41&7&-1&56&4&3\\
43&7&-1&112&2&5\\
67&7&-1&112&2&3\\
67&11&1&352&2&3
\end{array}
\]
Here $P$ is the monic polynomial of the moving part in
Section~\ref{integral}. Over the degree-$d$ extension the
following are equivalent:
\begin{enumerate}
\item integral surjectivity in all degrees on all powers,
\item algebraicity of $\Omega_L$ on the power specified by the
last column, with coefficients in $R$.
\end{enumerate}
The equivalence holds over each further extension. If the
volume test holds over the degree-$d$ extension, surjectivity
holds already over every finite extension of the ground field.
\end{theorem}
\begin{proof}
In every row the only repeated root on the moving part is
the indicated sign. Its multiplicity is two except in
characteristic $43$, where it is four. This follows by division
of $pP$ modulo $\ell$ by the indicated sign factors. In order,
the remaining monic factors are
\[
 x^2-4x+1,\quad x^2+x+1,\quad (x-2)(x+3),
 \quad 1,\quad(x-3)(x+2),\quad(x+3)(x+4).
\]
They are separable and prime to $x^d-1$ in their respective
residue fields. The table also gives valuation one at the sign.

Take $H_0$ to be the integral primary summand for that residual
sign on the full twisted middle cohomology. Its projector is
algebraic by Hensel factorisation and the Chinese remainder
theorem applied to $g$, represented by normalised Frobenius
graphs and the middle diagonal. The summand is unimodular since
its residual roots are stable by inversion. The divisor part
there has exact eigenvalue $\varepsilon$, since its order
divides $d$ prime to $\ell$. The moving factor $f$ in
Lemma~\ref{unpin} is the Hensel factor of $P$ at the sign.
In particular it is reciprocal and has the required valuation.
Semisimplicity follows from the divisor and moving decomposition
in characteristic zero and the simple characteristic-zero roots
on the latter. Independence of reciprocal pairs follows from
the spectrum calculation of Section~\ref{integral}.

Over the degree-$d$ extension the vectors of $N$ are divisor
classes by saturation and descent. Hence the projection to $N_0$
is algebraic by its inverse Gram matrix and the same holds for
the projection to $L$ by subtraction. Apply
\cite[Proposition 9.3]{orient} to $L$. Its determinant character
on $g$ is $\varepsilon$, $g+\varepsilon$ is a unit, and
$\ell\ge r$. That proposition shows that the elementary products
of $v$ and the pair tensors from $g^j$ contain $\ell$ times
the full invariant lattice in each tensor degree, and generate
it in even degree. In odd degree it suffices to adjoin terms
involving one volume, acted on by powers of $g$ and contracted
against pairs. All these operations are induced by correspondences.
The index on the volume line for the elementary products is
exactly $\ell$, which does not determine the index for all cycles.

On the remaining moving part the separable residual factors
give integral line projectors after unramified scalar extension,
and all balanced words are generated by the pair classes.
The remaining divisor slots are algebraic. Independence modulo
roots of unity gives separate balance on each part. Intersecting
with the tensor lattice preserves this decomposition since
each invariant sublattice is saturated over a discrete valuation
ring and hence a module direct summand. Outer degrees use
a point class of degree one, available over a finite field
by a zero-cycle of degree one. This proves the bound and
sufficiency over the degree-$d$ extension and further extensions.
Necessity follows because $\Omega_L$ itself is invariant there.
For an arbitrary finite extension take its compositum with
the degree-$d$ field and transfer back. The relative degree
divides $d$ and is a unit in $R$.
\end{proof}

\begin{prop}[A single test over the given field]\label{p:givenfield}
In the six rows of Theorem~\ref{sixsign} let $h\ge1$. For
$\varepsilon^h=-1$ choose $w$ in $N_0$ with $(w,w)\in R^\times$.
Set
\[
 U_h=\begin{cases}
 \Omega_L,&\varepsilon^h=1,\\
 \Omega_L\otimes w,&\varepsilon^h=-1 .
 \end{cases}
\]
Over $\mathbb F_{p^h}$ algebraicity of $U_h$ is equivalent to
integral Tate surjectivity on all powers in all degrees. It is
also equivalent to this same surjectivity over that field and
all its finite extensions. In particular the six tests over
the prime fields use respectively $3,4,4,6,4,3$ positions.
\end{prop}
\begin{proof}
In table order the multiplicities $s$ of the indicated sign
on the divisors are $13,3,4,4,4,14$. Indeed the positive
multiplicity is the rational Picard number of
\cite[Table 2]{orient}. For the negative one subtract that
number from the geometric Picard number and remove the two
order-four roots when present. Hence $N_0$ has positive rank,
and diagonalisation over $R$ gives the required vector.
The class $U_h$ is fixed by $g^h$, proving necessity.
If it is algebraic, extend to the compositum of the degree-$h$
and degree-$d$ fields. In the second case contract the last slot
with the divisor class $w/(w,w)$, available there. This gives
$\Omega_L$ with no denominator at $\ell$. The proof of
Theorem~\ref{sixsign} now gives surjectivity over the compositum
and all further extensions. Over any extension of the degree-$h$
field, transfer back from its compositum with the degree-$d$
field multiplies a fixed class by a divisor of $d$, a unit.
\end{proof}

In particular a bound independent of the number of factors
does not decide whether the primitive volume is algebraic.
Section~\ref{sec:three21} treats the simultaneous sign
collisions at three in characteristics $17,23,53$.

\section{Sharp generation by disjoint blocks}\label{sec:blocks21}

A block of size $n$ is an invariant tensor on $n$ specified
positions. The product of blocks means the tensor product on
disjoint sets of positions, followed by a permutation. In this
section no contraction between different blocks is allowed.
The block bound is the least $b$ such that on every number of
positions the integral fixed lattice is spanned by products of
blocks of size at most $b$. This is a property of the fixed
lattices before any assertion about cycles.

We give a general rule allowing several odd orthogonal summands.
Over the integers of an unramified extension of $\Q_\ell$,
$\ell$ odd, suppose an isometry $g$ acts on a direct sum of the
following lattices:
\begin{enumerate}
\item ordinary lines with eigenvalues $\chi$ of finite order
prime to $\ell$,
\item pairs of lines with inverse eigenvalues of infinite order,
\item unimodular quadratic summands $L_i$ of rank $m_i=2r_i+1$
with $1\le r_i\le\ell$. Each has a sign eigenvalue
$\delta_i=\det(g|_{L_i})$ and $r_i$ inverse pairs of infinite
order. Modulo $\ell$ it has a single Jordan block at $\delta_i$.
\end{enumerate}
Assume the $L_i$ and their operators are obtained by unramified
scalar extension from $\Z_\ell$, and assume multiplicative
independence modulo roots of unity of one member of every moving
pair across the entire list. Require at least one moving pair.
In applications one first takes an integral direct sum over
$\Z_\ell$ and then splits the ordinary and the separate moving
lines. The block bound is unchanged under this extension because
kernels, sums and images in each tensor degree commute with flat
base change and equality descends by faithful flatness.

Fix $h\ge1$. Give each ordinary line a letter of value $\chi^h$
and cost one, available with arbitrary multiplicity. Give each
$L_i$ a letter of value $\delta_i^h$ and cost $m_i$, available
at most once. Call a nonempty list minimal if its product is one
and no nonempty proper sublist has product one. The cost of a
list is the sum of its costs. If the values belong to a group
of order $d$, a minimal list has length at most $d$, by considering
partial products up to but excluding the last one.

\begin{theorem}[An exact weighted block bound]\label{thm:weighted21}
For the tensors fixed by $g^h$ the block bound equals the maximum
of two and the costs of all minimal lists just defined.
\end{theorem}

\begin{proof}
Decompose by the type assigned to each position. On a summand
$L_i$ let $D_a$ be the integral lattice on $a$ positions fixed
by $g^{2h}$. Every balanced word there has $g^h$-eigenvalue
$\delta_i^{ha}$. Independence forces separate balance in every
moving pair. Thus in each assignment the fixed lattice is either
zero or the product of the $D_a$, the balanced separate lines
and the ordinary lines. Indeed the assertion holds rationally,
and the tensor product of these saturated lattices is saturated,
as each is a module direct summand.

By \cite[Proposition 9.3]{orient} even $D_a$ are generated by
pairs. In odd degree each generator has pairs and a single odd
piece, either a singleton or a volume with operations on its
legs, possibly including internal contractions. This piece uses
at most $m_i$ positions. Separate moving lines balance in pairs.
The remaining ordinary slots and odd pieces form a list with
product one and at most one letter per $L_i$. Partition it into
minimal lists. Their costs bound the sizes of the corresponding
fixed blocks, proving the upper bound.

For sharpness work modulo $\ell$ over the algebraic closure of
the residue field. On $L_i$ abbreviate $m=m_i$,
$\delta=\delta_i$ and let $X$ denote the reduction of
$(g-\delta)(g+\delta)^{-1}$. It is skew-adjoint and nilpotent
with one Jordan block. Choose a cyclic vector $z$. In the basis
$X^jz$, $0\le j<m$, the Gram entry in positions $j,k$ equals
$(-1)^j(z,X^{j+k}z)$. Entries above degree $m-1$ vanish,
odd moments vanish, and the moment of degree $m-1$ is nonzero
by nondegeneracy. One can arrange that the lower moments all
vanish. In decreasing even degree $k=m-3,m-5,\dots,0$, replace
$z$ by $z+cX^{m-1-k}z$. This preserves the higher moments and
changes the moment of degree $k$ by twice $c$ times the top
moment. Here the odd characteristic is essential.

The diagonal action giving $X^j z$ weight $2j-(m-1)$ now
preserves the form and gives $X$ weight two under conjugation.
This is an auxiliary multiplicative group action on the
residue space. We need not assume it commutes with Frobenius.
The form tensor and the volume have weight zero. Each power
of $g$ is a polynomial in $X$ after reduction, so it has only
nonnegative weight components. The reduced primitive singleton
spans $\ker X$ of weight $m-1$. Thus every reduction from $D_a$
has only nonnegative weights. If $a$ is odd and $a<m$, all its
weights are strictly positive. Indeed an occurrence of a singleton
has positive weight, and a volume on fewer than $m$ free legs
requires a contraction. Its weight-zero term contracts two
alternating legs against a symmetric tensor and vanishes.
This also treats several contractions, by first performing one
of them. These statements apply to every invariant by the
generation result used in the preceding paragraph.

Choose a minimal list. Use a primitive vector for each ordinary
letter and the full volume for every $L_i$ in the list. Their
product is fixed and reduces to a nonzero tensor of weight zero
for every one of the auxiliary actions. Project any proposed
product onto the indicated assignment of slots. If a block uses
a positive odd number less than $m_i$ of the positions of some
$L_i$, the entire product has zero projection to simultaneous
weight zero. Otherwise, since $m_i$ is odd, all positions of
each such $L_i$ must belong to a single block. Every nonzero
block then corresponds to a sublist with product one. Minimality
forces all positions to occur together. This proves sharpness
for each list. Finally a moving pair gives a rational invariant
on two slots outside the span of products of singletons.
Clearing denominators proves the lower bound two.
\end{proof}

\begin{prop}[Exact sizes over the six ground fields]\label{prop:sizes21}
In the order of Theorem~\ref{sixsign}, the sharp block bounds
for integral Tate classes on the powers, in all codimensions, are
\[
\begin{array}{c|rrrrrr}
(p,\ell)&(29,17)&(31,17)&(41,7)&(43,7)&(67,7)&(67,11)\\ \hline
 h\text{ odd}&4&4&5&6&4&3\\
 h\text{ even}&3&3&3&5&3&3
\end{array}
\]
where the field has cardinality $p^h$.
\end{prop}
\begin{proof}
Use the decomposition of Theorem~\ref{sixsign}. The remaining
moving eigenvalues are distinct modulo $\ell$ and so give the
separate moving lines. The divisor complement has order dividing
$d$ and splits integrally after unramified extension. The two
outer degrees contribute trivial letters. For $d=4$ there are
ordinary letters of order four, from the factor $x^2+1$ in
\cite[Table 2]{orient}. The negative sign, whenever needed, is
available in the divisor complement by
Proposition~\ref{p:givenfield}. A positive volume letter occurs
alone. A negative one is completed either by a negative ordinary
letter or, when available, by two equal characters of order four.
These exhaust the minimal completions, since inverse ordinary
letters already multiply to one. The ordinary lists alone have
length at most four, attained when a character of order four
occurs. This gives the table. The lower bounds concern middle
slots and survive the addition of the two trivial outer degrees
by projection.
\end{proof}

For $(41,7)$ over the prime field the four-slot algebraicity
test of Proposition~\ref{p:givenfield} therefore coexists with
a sharp five-slot product bound. Correspondences and contractions
available in proving algebraicity can change the bound obtained
using only external products on disjoint sets.

\subsection{Sharp bounds when intersection contractions are allowed}
A contraction pairs two slots by their perfect symmetric form,
also when both slots lie in the same tensor. In addition to
disjoint products, permutations and sums, now allow arbitrary
finite compositions of these operations. Inputs are integral
invariants. The assertion below does not presuppose that all
inputs are algebraic.

\begin{prop}[Contraction bounds]\label{prop:contraction21}
In Theorem~\ref{thm:weighted21} suppose there is at least one
$L_i$, the summands of the three indicated types are mutually
orthogonal with perfect forms (pairing inverse lines), and
the ordinary part contains a line for every character of the
finite group generated by the values $\chi^h,\delta_i^h$.
Here a character means the value on the chosen generator.
The optimal bound with contractions is
\[
                \max_i\bigl(m_i+\mathbf 1_{\delta_i^h=-1}\bigr).
\]
For the six rows of Proposition~\ref{prop:sizes21}, in the same
order, these bounds are
\[
\begin{array}{c|rrrrrr}
h\text{ odd}&3&4&4&6&4&3\\
h\text{ even}&3&3&3&5&3&3 .
\end{array}
\]
\end{prop}
\begin{proof}
The proof of Theorem~\ref{thm:weighted21} first separates fixed
pairs and leaves ordinary lines and signed odd tensors of size
at most $m_i$. A positive tensor can be used directly.
For a negative tensor attach a negative ordinary leg to form an
invariant. Each such auxiliary leg can be paired with a dual
ordinary leg in another tensor with value one. This is possible
integrally, since eigenspaces for inverse ordinary characters
are in perfect duality, also for self-inverse characters.

It remains to join the dual legs and the prescribed ordinary
output letters, whose combined character is trivial. Any such
tensor of letters is obtained with at most three slots per
input. Indeed replace the first two by an auxiliary vector of
their product character and attach its dual to the two original
letters. Contract the auxiliary pair after treating the shorter
list by induction. Lengths at most three are immediate.
For a single auxiliary leg with nontrivial character the total
character condition would fail. This proves the upper bound
since $m_i\ge3$. Scalar extension and descent are legitimate:
the span of all diagrams is a sum of images of multilinear maps
and commutes with flat extension.

For the lower bound take the full volume of $L_i$ as target, with
one extra negative ordinary slot if required. Project each external
slot onto its prescribed summand. Reduce modulo
$\ell$ and use the auxiliary weights in the proof of
Theorem~\ref{thm:weighted21}, trivial off $L_i$. Decompose each
internal edge by orthogonal summands. A surviving term with
$m_i$ external $L_i$ slots has some vertex incident to an odd
number of $L_i$ slots, since each internal edge of this type
accounts for two. An odd vertex using fewer than $m_i$ such
slots has strictly positive weight. All other vertices have
nonnegative weight, and contraction preserves total weight.
This cannot yield the target of weight zero. In the negative
case a vertex using exactly $m_i$ slots all in $L_i$ has no
invariant there. Hence the additional slot is necessary.
This argument includes diagrams with closed components.

In the six rows the ordinary part supplies the required
characters. At $29$ it has the negative sign with multiplicity
$18-13-2=3$, since the removed sign is positive. At $41$ the
negative sign remains after removing one copy. Both have the
two primitive fourth roots. In the other rows a negative
ordinary sign is needed only when present among the character
values and then is available, by the same sign counts used in
Proposition~\ref{p:givenfield}. Positive ordinary letters are
always present. Taking powers preserves coverage of the
resulting character group. The outer cohomology slots are
trivial and do not affect the lower bound.
\end{proof}

\section{Six intersection tests and one horizontal input}
\label{sec:sixint21}
Work in a row of Theorem~\ref{sixsign} over $\F_{p^h}$.
Let $m=\rk L$, $r=(m-1)/2$, and $t=0$ for $\varepsilon^h=1$
or $t=1$ otherwise. Keep $U_h$, and $w$ when needed, from
Proposition~\ref{p:givenfield}. The following criterion tests
an arbitrary cycle by one degree of intersection, without
prescribing its cohomology class.

On $L$ put $A=(g-\varepsilon)(g+\varepsilon)^{-1}$ and denote
its pair tensor by $C_A$. Use the alternating sum over
permutations on the first $m$ slots, with no factorial in the
denominator, to define a cycle class
\[
 V_h=\Alt_m(v\otimes C_A^{\otimes r})\otimes w^{\otimes t},
\]
omitting the last factor when $t=0$. The class has an algebraic
representative over the given field. Indeed the projector to
$L$ and the pair tensor are algebraic over the compositum with
$\F_{p^d}$ by the construction in Theorem~\ref{sixsign} and
Cayley--Hamilton. There $v$ and $w$ are divisor classes. The
product is fixed by $g^h$ and descends by normalised transfer.
Use any such representative for intersections.

\begin{prop}[One degree modulo $\ell^2$]\label{prop:inter21}
Integral Tate surjectivity on all powers over $\F_{p^h}$ is
equivalent to the existence of a cycle $Y$ of codimension $m+t$
on $S_p^{m+t}$ over this field such that
\[
                 \deg(V_h\cdot Y)\not\equiv0\pmod{\ell^2}.
\]
Every such degree is divisible by $\ell$. The ideal of these
degrees equals either $\ell R$ or $\ell^2R$, the latter precisely
when integral surjectivity fails. In testing existence one may
restrict $Y$ to integral closed subvarieties.
\end{prop}

\begin{proof}
The alternating form $(x,Ay)$ has radical $Rv$ and induces a
perfect alternating form on $L/Rv$. Indeed its reduction has
rank $m-1$ by cyclicity and $v$ is primitive. Identify $L$ with
its dual by the perfect symmetric form. Evaluating the first
$m$ slots of $V_h$ on a basis beginning with $v$, only terms
with the singleton on the first vector survive. The value is
$\pm(v,v)2^r r!$ times the Pfaffian of the induced alternating
matrix in the quotient basis. This Pfaffian is a unit by the
determinant formula. Since $m<\ell$ and $v_\ell((v,v))=1$,
we get $V_h=u\ell U_h$ for a unit $u$.

The orthogonal projection onto $R U_h$ in the indicated
cohomology is algebraic over the given field. Use the middle
projectors, the projector to $L$ on the first $m$ slots, then
$\Alt_m/m!$ there and, when present, the orthogonal projector
to $Rw$ on the last slot. The projectors defined first over the
compositum descend by the same transfer, since they are fixed.
Moreover $(U_h,U_h)$ is a unit, being $m!$ times a Gram
determinant of $L$ times a unit. Thus the valuation of the
degree in the statement is one exactly when the projected
coefficient of $Y$ on $U_h$ is a unit. By
Proposition~\ref{p:givenfield} this gives the equivalence.
Taking $Y$ representing $V_h$ gives valuation two, proving the
dichotomy of ideals. Degrees are linear in cycles, so a witness
has an integral closed component that is already a witness.
\end{proof}

\begin{prop}[A common sufficient test]\label{prop:common21}
For each of the six pairs the horizontal ideal $\vI$ of
Section~\ref{horizontal}, extended to $\Z_\ell$, is contained
in the ideal of algebraic multiples of $U_h$ for every $h$.
In particular a single $Z\in\mathcal C$ satisfying
\[
 \gcd\bigl(\operatorname{num}(L_{61}(Z)),7\cdot11\cdot17\bigr)=1
\]
suffices for all six pairs over all finite extensions. Here
$\operatorname{num}$ denotes the numerator in lowest terms.
\end{prop}
\begin{proof}
In constructing $L$, first split off the entire contribution
from the positive eigenspace of the covering involution within
the residual sign block. This is unimodular by
Section~\ref{curves}. Complete the splitting of the unit
divisor part inside the negative eigenspace by
Lemma~\ref{unpin}. Thus $L\subset T_\ell$ and we may make this
choice in the preceding tests. The perpendicular of $L$ in
$T_\ell$ splits as a unimodular divisor lattice and a remaining
moving summand of rank two or zero. In fact the remaining
moving roots are separated from the divisors modulo $\ell$
by Theorem~\ref{sixsign}, and the Hensel projectors are algebraic.
Over $\F_{p^d}$ the divisor part has a basis of algebraic
classes with an algebraic dual basis. On the moving plane, if
present, $g-g^{-1}$ is invertible since the residual roots are
not signs. Its alternating pair tensor is a primitive volume
on that plane with algebraic dual, since two is a unit.

The orientation field $E$ is unramified at all six residue
characteristics, and its residue degrees divide $d$. Specialise
$Z$ as in Section~\ref{horizontal} and extend to $\F_{p^d}$.
Its class is $a(Z)$ times a primitive volume of $T_\ell$.
Project the first $m$ slots to $L$ and the remaining slots to
the indicated summands in fixed order. Contract the latter
against the ordered dual divisor basis and the dual pair tensor
when present. Expansion in a concatenated basis shows that this
recovers $a(Z)\Omega_L$ up to a unit, with no division by $7!$,
even at $\ell=7$. After adjoining $w$ if necessary, transfer
from the compositum to the given field. This proves the ideal
inclusion. Proposition~\ref{linear} identifies the valuations
of $a(Z)$ at the three coefficient primes with those of the
displayed intersection.
\end{proof}

The last implication is one-way. The six vertical tests allow
different witnesses. A common horizontal witness is a stronger
requirement, and this argument provides no such lift.

\section{The remaining sign collisions at three}\label{sec:three21}

For $p=17,23,53$ and $\ell=3$ there are two residual signs.
We give a bounded test that does not require deciding in advance
which integral lattices occur. Use $R=\Z_3$. The reductions of
$P$ are $(x-1)^2(x+1)^2$ in all three cases. In the notation
of Section~\ref{integral} the relevant integer values are
\[
\begin{array}{c|rr|rr|rr}
p&pP(1)&pP(-1)&e_+&e_-&s_+&s_-\\\hline
17&72&48&2&1&16&2\\
23&144&48&2&1&17&1\\
53&72&288&2&2&15&3
\end{array}
\]
Here $e_\varepsilon=v_3(P(\varepsilon))$ and $s_\varepsilon$
is the divisor multiplicity for that sign, from
\cite[Table 2]{orient}. There are no other divisor characters.
In each unimodular primary summand $H_0$ write $N$ for the
divisor lattice and $W=N^\perp$ for the moving plane.
Let $f$ be the corresponding quadratic factor of $P$, and put
$e=e_\varepsilon$. Write $a\le b$ for the two valuations of
the elementary divisors of the Gram form on $W$.

\begin{lemma}[Four local types]\label{lem:fourtypes21}
If $e=1$ then $(a,b)=(0,1)$. If $e=2$ then $(a,b)$ is one of
$(0,2),(0,0),(1,1)$. After splitting off a unimodular divisor
part the remaining lattice $L$ has the following descriptions.
\begin{enumerate}
\item For $(0,e)$ it is a cyclic residual block of rank three.
Its integral fixed tensors over even extensions are generated
by products of singletons, pairs and operations on one volume
in three slots as in Theorem~\ref{sixsign}.
\item For $(0,0)$ or $(1,1)$ it has rank two or four, respectively.
There exists a skew-adjoint integral operator $J$ on $L$,
commuting with $g$, whose square is a scalar unit and such that
$3J$ is algebraic over the prime field. The fixed lattices over
even extensions are generated by products of divisor singletons
and pairs from the identity and $J$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $A=(g-\varepsilon)(g+\varepsilon)^{-1}$ on $H_0$.
It annihilates $N$, and, as in Lemma~\ref{unpin}, projection
of $H_0$ onto the moving plane has image $W^\vee$. Hence
$AW^\vee\subseteq W$. The matrix of this map in dual bases
is alternating of size two. Its determinant has valuation
$e-a-b$, since $g+\varepsilon$ is invertible and
$v_3(f(\varepsilon))=e$. The valuation is nonnegative and even,
proving the list.

The isomorphic discriminant modules of $N$ and $W$ give the
indicated ranks after diagonalising $N$ and splitting off its
unimodular part. In type $(0,e)$ a primitive divisor $v$ remains
of norm of valuation $e$. On $L$ the formula
$f(g)x=f(\varepsilon)(x,v)v/(v,v)$ has unit scalar. As in
Lemma~\ref{unpin} this proves residual cyclicity and
\cite[Proposition 9.3]{orient} gives the assertion.

In type $(0,0)$ take $J=A/3$ on $L=W$. The alternating matrix
above has both elementary divisors of valuation one, so $J$
is integral and invertible. In type $(1,1)$ let $N'$ be the
remaining divisor plane. The two planes $W,N'$ have forms
equal to three times unimodular forms. Now $AW^\vee=W$ and
$W^\vee=3^{-1}W$, so $J_W=A/3$ is again an integral invertible
skew operator on $W$. In both cases the square of the plane
operator is a scalar unit by its zero trace.

In the latter case the lattice $L$ is obtained from
$W\oplus N'$ by adjoining the graph of an anti-isometry between
the discriminant modules. Indeed projection identifies the
quotient with each discriminant module, and pairings of lifts
are integral. Equivalently this is an anti-isometry between the
residual planes for the forms divided by three. Transport the
reduction of $J_W$ along this map to $N'/3N'$. Lift it to a
skew operator on $N'$ by lifting its alternating matrix for the
divided form. Its scalar square is congruent to $J_W^2$ modulo
three. Rescale it by the square root congruent to one of the
ratio of these squares, choosing the ratio to make them equal.
The resulting $J_N$ and $J_W$ give an operator $J$ preserving
the graph, hence preserving $L$. It commutes with $g$ since
the divisor action is scalar. Extend $J$ by zero on the
unimodular divisor complement. Then $3J$ is the sum of $A$
and, in type $(1,1)$, the operator $3J_N$ extended by zero
off $N'$. The latter is represented by products of divisors
since the inverse Gram matrix has denominators at most three.
These products are fixed and descend by transfer from the
quadratic field. The primary and unimodular divisor projectors
are algebraic by the same argument as in Theorem~\ref{sixsign}.

Split $J$ over an unramified extension of $R$. Its eigenvalues
are opposite units, distinct modulo three, and the projections
are linear combinations of $1,J$. The two eigenspaces are
isotropic and in perfect duality. In rank two these are the
two moving lines, so balanced tensors are generated by the
projected pair classes. In rank four the two spaces have rank
two each, with one divisor and one moving line rationally in
each. Apply Lemma~\ref{mix}, using the projected identity and
primitive divisor singletons. Faithful flatness descends both
generation statements.
\end{proof}

\begin{theorem}[Bounded tests at three]\label{thm:three21}
For $p=17,23,53$ every integral Tate lattice on every power
over $\F_{p^h}$ is generated by disjoint products of invariant
blocks of size at most four, or at most three when $h$ is even.
For $p=17$ these two bounds are sharp for odd and even $h$,
respectively.

Integral Tate surjectivity over the chosen field on every power
is equivalent to the following tests, one per sign except for
the omission below:
\begin{enumerate}
\item In type $(0,0)$ or $(1,1)$ require algebraicity of $J$
on the square.
\item In type $(0,e)$ require algebraicity of $\Omega_L$
if $\varepsilon^h=1$. If $\varepsilon^h=-1$, require
algebraicity of $\Omega_L\otimes w$ with $w$ a unit-norm
divisor of that sign in the unimodular complement. Omit this
test when there is no such divisor, namely for the negative
sign at $23$ with $h$ odd.
\end{enumerate}
\end{theorem}

\begin{proof}
Independence modulo torsion of the two moving pairs gives
separate balance as in Theorem~\ref{thm:weighted21}. On each
sign summand the balanced tensors in $j$ positions have
eigenvalue $\varepsilon^{hj}$ under $g^h$. Over even extensions
Lemma~\ref{lem:fourtypes21} thus suffices, and the listed
classes are fixed, proving necessity. Over odd extensions
the negative summand must occur evenly. In its rank-three
case, an even number of slots in $L$ uses pairs alone.
An odd number of slots in $L$ must be accompanied by at
least one negative divisor slot in the complement. This
gives the four-slot bound, since any other negative divisor
slots can be paired. When that complement is empty only even
degrees in $L$ occur. In the two other types the negative
singletons can likewise be paired. This proves the block
bounds. The negative block at $17$ has rank three and an
available negative divisor in the complement. Restrict to
these summands by projection and apply
Theorem~\ref{thm:weighted21} for the sharp lower bounds.

The invariant divisor pairs are algebraic by quadratic
transfer. In the four-slot case recover the volume over the
quadratic extension by contraction with $w/(w,w)$ and transfer
back the desired classes. When the negative test is omitted,
only even tensors there need be considered also after this
restriction of the original classes. All operations on volume
legs use algebraic correspondences. This proves sufficiency,
and all the required tests use fixed classes, proving necessity
over the chosen field.
\end{proof}

\begin{prop}[Geometric realisation of the extra pairs]\label{prop:square21}
For $p=17,53$ in types $(0,0)$ and $(1,1)$ the extra pair $J$
is algebraic over some finite extension.
\end{prop}
\begin{proof}
On the moving plane the scalar square of $A/3$ is
$-f(\varepsilon)/(9 f(-\varepsilon))$, by evaluating the
Cayley transform on the two reciprocal eigenvalues. The opposite
quadratic factor at $\varepsilon$ and $f(-\varepsilon)$ both
reduce to $4$ modulo three. In the rows with $p=17,53$ and
$e=2$, the displayed table gives $P(\varepsilon)/9\equiv1$
modulo three. Thus $J^2\equiv-1$ and $1-J$ is a unit on $L$.
Extend $J$ by zero on all other summands.

Here the coefficient $a$ of $pP$ in Section~\ref{integral} is $6$ at $17$ and $-54$ at $53$. In both cases $p\nmid a$, so the untwisted characteristic polynomial has a unit root. The slope criterion in Proposition~\ref{twogeom} gives ordinarity and hence a canonical lift. Although the primary decomposition
need not be rational over $\Q$, the extended $J$ belongs to
the $3$-adic span of rational skew Hodge operators on this lift.
Indeed $A$ on its primary summand, extended by zero, is a
polynomial in $g$ over $\Q_3$ by primary projection and
Cayley--Hamilton. The remaining part is a linear combination of divisor products over $\Q_3$: take dual bases on the rational divisor space and expand the divisor block in matrix units. This assertion requires no integral inverse of its Gram matrix. These statements use compatibility of
Frobenius and divisors on the lift as in
\cite[Theorem~3.1 and Proposition~3.5]{Tael}. Take skew parts by
subtracting adjoints and dividing by two. Approximate the
coefficients by rational numbers to obtain rational skew
Hodge operators $K$ arbitrarily close to $J$. Sufficiently
close ones preserve the local lattice and have $1-K$
invertible there. Their Cayley transforms are rational Hodge
isometries integral at three, hence algebraic by
Lemma~\ref{hunit}. After specialisation, the inverse Cayley
formula recovers each such $K$ over a finite extension:
the sum of the transform with the identity equals
$2(1-K)^{-1}$ and its inverse is an integral polynomial in it.

The union over finite fields of definition of the images of
cycles with $R$ coefficients on the square is a submodule
of a finite free $R$-module. It is closed in the $3$-adic
topology by elementary divisors. It therefore contains $J$,
and this membership uses a single finite extension.
For $p=23$ the positive sign has $P(1)/9\equiv-1$ instead,
so the same invertibility argument does not apply.
\end{proof}

These reductions do not determine the integral divisor
discriminants in the valuation-two rows, descend the extra
geometric pair in general, or settle the primitive volume
tests. The block bounds apply independently of these issues.

\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\scriptsize,inner sep=4pt,rounded corners=2pt,draw=citeblue!65,fill=citeblue!4},>=Stealth]
\node at (0.0,0) (a0) {Jacobian steps};
\node at (3.52,0) (a1) {Kummer cover};
\draw[->,draw=teal,thick] (a0) -- (a1);
\node at (7.04,0) (a2) {Volume at $\ell$};
\draw[->,draw=teal,thick] (a1) -- (a2);
\node at (10.56,0) (a3) {Specialization};
\draw[->,draw=teal,thick] (a2) -- (a3);
\end{tikzpicture}
\end{center}
\section{Rank eighteen and a primitive volume by elliptic fibrations}
\label{sec:jacobians22}

We work first in characteristic zero. All N\'eron--Severi groups
in this section are geometric. For a smooth projective surface
$X$ write $T(X)$ for the orthogonal complement of divisors in
integral Betti degree two. We use the intersection pairing and
write $U$ for the hyperbolic plane. A volume on a free module
is the alternating tensor of a basis, with no factorial
denominator. We write $R=\Z_\ell$ throughout. Algebraicity with
$R$ coefficients means membership in the image of the cycle
map tensored with $R$.

\begin{theorem}[A volume over the field of divisors]
\label{thm:rank18vol22}
Let $k$ be a field of characteristic zero with a chosen embedding
in $\C$, and $X/k$ a projective K3 surface. Assume that
$\rk\operatorname{NS}(X)=18$, that Galois fixes this lattice,
and that $T(X)_\Q$ is isotropic. Assume also that the determinant
of the action on $H^2_{\et}(X_{\bar k},\Q_\ell(1))$ is trivial
for a prime $\ell\ge7$ with
\[
                v_\ell(|\disc\operatorname{NS}(X)|)=1 .
\]
For every unimodular rank-seventeen summand $N$ of
$\operatorname{NS}(X)_R$, let $B=N^\perp$ in $H^2(X_\C,R)$.
Then a primitive volume of the rank-five lattice $B$ is
algebraic over $k$ on $X^5$. In particular a primitive volume
of $H^2(X_\C,R)$ is algebraic over $k$ on $X^{22}$.
\end{theorem}

The same construction works with $\ell$-adic comparison and
Tate twists on every middle position. For the assertion about
$H^2$ append the alternating tensor of a basis of $N$ and sum over the signed shuffles
of the two lists, preserving the order inside each list.
No division by $22!$ is involved. Divisor classes over the
field in this last step are justified below.

\subsection{Preparation over a field with pro-$\ell$ absolute Galois group}
Let $K$ be the fixed field in $\bar k$ of a pro-$\ell$ Sylow
subgroup of $\operatorname{Gal}(\bar k/k)$. Every finite
subextension of $K/k$ has degree prime to $\ell$, by passing
to the finite quotient defined by its normal closure. On a
K3 surface over $K$ each invariant geometric divisor class
is represented by a line bundle over $K$. Indeed
$\operatorname{Pic}^0=0$, and the Brauer obstruction vanishes
over every residue field of a closed point, by evaluation at
that point. It is thus killed by the degree of every zero-cycle,
in particular by $24$ using the second Chern class.
The Brauer group of $K$ is $\ell$-primary since all finite
extensions have $\ell$-power degree. The same argument over
$k$ gives divisor classes with $R$ coefficients by multiplying
by $24$. We use these observations also for K3 surfaces
constructed during the proof.

\begin{lemma}[Reducing the divisibility of an isotropic direction]
\label{lem:jacchain22}
Under the hypotheses of Theorem~\ref{thm:rank18vol22} there is a
sequence of dominant rational maps over $K$ starting at $X_K$
and ending at a K3 surface $Y$ with $U$ an orthogonal summand
of $T(Y)$. Every map has degree a square prime to $\ell$. At every
step the N\'eron--Severi group has rank eighteen and is fixed
by Galois.
\end{lemma}
\begin{proof}
We give the construction at a current surface $Z$. First
$M=\operatorname{NS}(Z)$ contains $U$ as an orthogonal summand.
Indeed the discriminant group of $M$ has length at most four
by the unimodular K3 lattice and its complementary lattice of
rank four \cite[Chapter~14, \S0]{Huy}. Here is a direct argument
for the splitting. Over $\Q$ the indefinite form of rank eighteen
is isotropic by Meyer's theorem. At every prime $q$ dividing
its discriminant the form modulo $q$ has rank at least fourteen.
For odd $q$ this gives a nonzero isotropic vector in a
nondegenerate subspace of dimension at least three. At two,
use the quadratic form $(x,x)/2$ on a nonsingular subspace for
its alternating polar form, of dimension at least four. It has
a nonzero zero by the finite-field quadratic form theorem.
These zeros are smooth, so lift to isotropic vectors of
divisibility one locally. By weak approximation on the projective
quadric, which follows by rational parametrisation from a rational
point, there is a rational isotropic line satisfying all these
open conditions. Take a primitive integral generator. At every
other prime it automatically has divisibility one. A vector
pairing to one with it can be made isotropic by subtracting
half its square times the generator. The resulting $U$ splits
by unimodularity.

Choose a primitive isotropic vector $u\in T(Z)$ and put
$d=\gcd\{(u,t):t\in T(Z)\}>0$. If $d=1$ we are done by the
same splitting. Otherwise $u/d$ gives an isotropic element
of exact order $d$ in the discriminant form of $T(Z)$.
Its perpendicular contains the cyclic subgroup it generates,
so $d^2$ divides $|\disc T(Z)|=|\disc M|$. In particular
$\ell\nmid d$. By the opposite discriminant forms of the
primitive complements transfer this element to the discriminant
group of $M=U\perp M_0$. Represent it by $a\in M_0^\vee$,
so $a^2/2$ is integral. For the standard basis $e,f$ of $U$
the vector
\[
              D=d\bigl(e+a-(a^2/2)f\bigr)
\]
is isotropic and integral, has divisibility $d$ by pairing
with $f$, and is primitive because the class of $a$ has order
$d$. Choose the sign and reflect in effective $(-2)$-classes
to make it nef. Indeed a negative intersection forces a
$(-2)$-component by effectiveness and reflection decreases the
positive intersection with a fixed ample class. The resulting
primitive nef class of square zero defines a genus-one pencil
\cite[Chapter~11, \S1]{Huy}. It is defined over $K$ by the
line bundle observation above. Its geometric index is $d$:
restriction of divisors to the generic fibre measures precisely
the pairing with the fibre class.

Form the relatively minimal Jacobian surface $J/K$. Over
$\C$ it is a K3 surface. Keum's index formula
\cite[Chapter~11, (4.4)--(4.5)]{Huy} gives
\[
 \rk\operatorname{NS}(J)=18,\qquad
 |\disc\operatorname{NS}(J)|=|\disc M|/d^2 .
\]
A line bundle of fibre degree $d$ exists over $K$, from a
divisor class pairing to $d$ with the fibre. On the generic
fibre send a point $x$ to the class of $dx$ minus this line
bundle. This gives a rational map $Z\dashrightarrow J$ over
$K$ of degree $d^2$, since geometrically it is a translate of
multiplication by $d$. Its pullback on transcendental lattices
is a similarity of factor $d^2$. To see this resolve the map
by blowups. The pullback of a transcendental class pairs to
zero with exceptional divisors by the projection formula,
so lies in the pullback from $Z$. Pushforward after pullback is
multiplication by the degree there. The ranks agree, so the
transcendental rational forms are isometric after dividing
pullback by $d$. In particular rational isotropy persists.

We check Galois invariance of $\operatorname{NS}(J)$ to allow
iteration. Over $\bar K$ the two fibrations have the same
geometric singular fibre types, since the genus-one pencil
is locally isomorphic to its Jacobian in the \'etale topology
\cite[Chapter~11, \S4]{Huy}. The bases of reducible fibres are
$K$-rational: their components on $Z$ are rigid irreducible
curves of square $-2$, uniquely determined by their fixed
classes. On $J$ the zero section marks the identity component.
The remaining component diagrams have automorphism groups
of order divisible only by two and three by the Kodaira list,
so the pro-$\ell$ action fixes them. The generic Mordell--Weil
group over $\bar K(t)$ is fixed as well. Each point is a degree-zero
line bundle on the original generic fibre, since
$\operatorname{Br}(\bar K(t))=0$ by Tsen's theorem. A divisor
representing it extends by closure on $Z_{\bar K}$, whose
Picard group is fixed. On $J$ restriction to the generic fibre
has vertical kernel, and the degree part splits by the section.
Hence the action on its N\'eron--Severi group is trivial on
both the vertical subspace and its quotient after tensoring
with $\Q$. It factors through a finite group and is thus
trivial. Integral triviality follows by torsion-freeness.
Iteration terminates by strict decrease of the absolute
discriminant.
\end{proof}

\subsection{Descent of the two double covers}
\begin{lemma}\label{lem:kummerdesc22}
With $Y$ as in Lemma~\ref{lem:jacchain22}, there are a
K3 surface $W$ and an abelian surface $A$ over $K$ with
dominant rational maps
\[
                         Y\longrightarrow W\longleftarrow A
\]
of degree two. The geometric Picard numbers of $W,A$ are
eighteen and two. All geometric divisor classes of $W$ are
fixed, and those of $A$ are represented with $R$ coefficients
over $K$.
\end{lemma}

\begin{proof}
By Morrison \cite[Theorem~6.3 and Corollary~6.4(ii)]{Morrison}, $Y_\C$ admits a
Shioda--Inose structure. Thus a symplectic involution has a
resolved quotient which is a Kummer surface. The involution
is defined over $\bar K$. Indeed the automorphism scheme is
locally of finite type and discrete by the vanishing of vector
fields on a complex K3 surface, so each such point descends to
the algebraically closed field. The involution acts identically
on $T(Y)$: the image of its difference from the identity on
that rational Hodge structure would consist of rational classes
of type $(1,1)$ orthogonal to divisors. On the divisor group it
commutes with Galois since this group is fixed. Passing to
\'etale cohomology, these two rational summands show that
every conjugate of the involution acts as the involution does.
By faithfulness on degree two \cite[Chapter~15]{Huy}, the
involution is defined over $K$. The minimal resolution $W$ of
its quotient is therefore defined over $K$. The pullback and
pushforward on transcendental cohomology give isomorphisms
over $\Q$, by the degree formula and the trivial action of
the involution there. In particular $W$ has Picard number
eighteen.

We check the field of definition of the eight exceptional curves,
including the case $\ell=7$. On $H^2_{\et}(Y_{\bar K},\Z_2(1))$
the action of $\operatorname{Gal}(\bar K/K)$ is trivial.
It suffices to check the rank-four transcendental lattice.
Reduction modulo two has pro-two kernel. The only possible
prime at least seven dividing $|\operatorname{GL}_4(\F_2)|$
is seven. An isometry of order seven over $\Q_2$ in dimension
four is impossible: a primitive seventh root and its inverse
have disjoint Galois orbits of size three, and the form
requires both. This proves the assertion.

The eight exceptional classes on $W$ are pairwise orthogonal
of square $-2$. Their primitive closure $P$ is obtained by
adjoining half their sum. The double cover gives this half
sum. A further even overlattice would require a half sum of
four distinct curves, by the discriminant form of the eight
orthogonal roots. Such a class has square $-2$ and positive
intersection with an ample divisor, so it is effective by
Riemann--Roch. Its negative intersection with each of the four
curves forces all four as components, contradicting the ample
degree. The discriminant group of $P$ is therefore the space of
even subsets of eight letters modulo the full set, over $\F_2$.
The permutation action on it is faithful, since a two-element
subset is distinguished from its complement by size.

The orthogonal complement of $P$ in $2$-adic degree two
injects rationally by pullback into the degree two of $Y$.
In fact pullback to the blowup resolving the quotient map
is orthogonal to the eight blowup classes by adjunction.
Thus the complement is fixed, and so is its discriminant
group. The gluing in unimodular cohomology identifies this
group equivariantly with that of $P$, since these are
primitive complements and the latter group is a two-group.
Consequently the permutation of the eight curves is trivial.
This proves triviality on all of $H^2_{\et}(W_{\bar K},\Q_2(1))$
and hence on the divisor group.

The sixteen disjoint exceptional curves of a complex Kummer
presentation now descend individually by rigidity. Their
sum has a unique half in the Picard group since there is no
torsion. The half is a line bundle over $K$ by the Brauer
argument above. The associated double cover branched over the
sixteen curves, followed by contraction of the sixteen
$(-1)$-curves above them, gives $A$ over $K$. Over $\C$ this
recovers the abelian surface of the presentation by uniqueness
of the branched cover. Each contracted curve gives a $K$-point.
Choosing one as origin gives an abelian surface over $K$,
by the uniqueness of the group law with this origin.
The Kummer quotient identifies $H^2(A,\Q)$ with the
perpendicular of the sixteen exceptional classes by pullback
and projection, since inversion is trivial on degree two.
Thus $\rk\operatorname{NS}(A)=2$. Pushforward of any geometric
divisor from $A$ to $W$ is a divisor class over $K$, and
pullback recovers twice the original class modulo numerical
equivalence by the quotient formula. This gives the asserted
representatives.
\end{proof}

\subsection{A pentagon of divisors}
\begin{lemma}\label{lem:pentagon22}
Suppose $A$ is an abelian surface in characteristic zero with
a divisor class $\theta$ over the ground field with $R$
coefficients and $\theta^2$ of unit degree, for $\ell\ge7$.
A primitive volume of $H^2(A,R)$ is algebraic over that field.
\end{lemma}
\begin{proof}
On $A\times A$ put
$P=m^*\theta-\operatorname{pr}_1^*\theta-
\operatorname{pr}_2^*\theta$, where $m$ is addition.
On $A^6$ take the unnormalised alternation on all six slots of
\[
                 P_{12}P_{23}P_{34}P_{45}P_{51}\theta_6 .
\]
Use an $R$-basis $e_0,e_1,e_2,e_3$ of degree one with
$\theta=e_0e_1+e_2e_3$, possible by the unit hypothesis and
the exterior algebra of the abelian surface. The mixed tensor
of $P$ has four entries $c_{01}=c_{23}=1$,
$c_{10}=c_{32}=-1$. Every slot of the displayed class has
degree two. In the lexicographic basis of degree two its
alternation equals $-120$ times the volume. Here is a finite
calculation of the constant. Choose $(a_i,b_i)$ among the
four entries on edge $i$ for $i=1,\dots,5$ with indices
taken cyclically. Grouping degree-one letters in slot order
leaves $(b_{i-1},a_i)$ at each slot and one overall sign
$-1$ from moving the last letter to the beginning. Discard
repeated letters in any slot, sort each pair, and multiply
$-\prod_i c_{a_i b_i}$ by the five sorting signs and the sign
sorting the five resulting basis indices. Discard repeated
indices. For reproducibility the following recursion gives
the signed sums in the fifth exterior power, where $E_{ab}$
is the degree-two basis vector $e_ae_b$, interpreted
antisymmetrically and zero for $a=b$:
\[
 F_0(u,v)=\mathbf1_{u=v},\quad
 F_{j+1}(u,v)=\sum_{a,b} c_{ab} E_{ua}\wedge F_j(b,v).
\]
In $-\sum_u F_5(u,u)$ the coefficients missing $E_{23}$
and $E_{01}$ in the ordered list are $-60$ and $60$
respectively. The other coefficients do not enter after
wedging with $\theta$. This enumerates $4^5$ terms, as
checked in \texttt{pentagon.py}. Appending $\theta$ gives
$-120$, a unit. The map from the top exterior power to the
tensor power used here sends a wedge to the signed sum of
permutations; it introduces no additional factorial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank18vol22}]
Compose pullbacks and pushforwards from the rational maps of
Lemmas~\ref{lem:jacchain22} and~\ref{lem:kummerdesc22}, using the
graphs, in the direction
$A\to W\to Y\to X_K$. Denote the map on middle cohomology by
$F$. Both $F$ and its adjoint carry transcendental lattices to
transcendental lattices. On these their composites in either
order are multiplication by a unit of $R$: for each step this
follows from the degree formula on the resolved map and
equality of transcendental ranks. Thus $F$ on transcendental
lattices is an isomorphism over $R$ and a similarity of unit
factor. In particular the discriminant of $T(A)$ has valuation
one. The divisor lattice of $A$ is primitive in unimodular
cohomology by the integral $(1,1)$ theorem. Its rank is two
and its discriminant has valuation one, so there exists a
divisor $\theta$ of unit square in this lattice over $R$.
By Lemma~\ref{lem:kummerdesc22} it is algebraic over $K$.

Contract one slot of the volume from
Lemma~\ref{lem:pentagon22} with $\theta$. This gives a
primitive volume of $B_A=\theta^\perp$ by a basis starting
with $\theta$. Let $F'$ be $F$ on $B_A$ followed by orthogonal
projection onto $B$. This projection on middle classes is
algebraic over $K$, by subtracting the projector given by
a divisor basis of $N$ and the inverse Gram matrix.
We claim $F':B_A\to B$ is invertible over $R$.
It is an isomorphism on the two transcendental lattices.
Modulo $\ell$ they remain subspaces of dimension four by
primitivity. Any vector in the reduced kernel is orthogonal
to the reduction of $T(A)$ by adjunction, since the adjoint
on the transcendental parts is an isomorphism as well.
In the nonsingular five-space $\bar B_A$ this orthogonal
complement has dimension one and is contained in the reduction
of $T(A)$: the latter has a one-dimensional radical since
its discriminant has valuation one. The kernel is therefore
zero, proving the claim. This step retains the gluing between
the divisor and transcendental classes at $\ell$.

Applying $F'$ on each of the five slots gives a primitive
volume of $B$ over $K$. Only a finite subextension of $K/k$
is needed for the finitely many cycles in the construction.
The determinant assumption and the fixed divisors make
the resulting class Galois invariant after the Tate twists.
Transfer to $k$ and division by the extension degree therefore
give the desired primitive volume.
\end{proof}

\subsection{Application to the residual signs}
\begin{theorem}[Five primitive residual volumes]
\label{thm:fivevol22}
For each pair
\[
                (31,17),\ (41,7),\ (43,7),\ (67,7),\ (67,11)
\]
the integral Tate cycle map is surjective on all powers in
all codimensions over every finite extension of $\F_p$.
In particular in Proposition~\ref{prop:inter21} the intersection
ideal is $\ell R$ for each of these pairs and every $h$.
\end{theorem}

\begin{proof}
The reductions are ordinary by the same slope criterion as in Proposition~\ref{twogeom}. The coefficient of the second term
in the untwisted moving quartic is the integer $a$ in the table
of Section~\ref{integral}, prime to $p$. Hence the polynomial
has a unit root, and the divisors contribute only slope one.
Over $\F_{p^d}$ with $d$ as in Theorem~\ref{sixsign} all divisors
are fixed, and the four remaining eigenvalues on twisted
cohomology occur in inverse pairs. The canonical lift over the
Witt vectors is projective with the geometric divisor lattice
unchanged \cite[Theorem~3.1 and Proposition~3.5]{Tael}. Thus the generic
fibre has Picard number eighteen, its divisors are fixed by
Galois, and the determinant on twisted degree two is trivial
by good reduction.

We verify rational isotropy of its transcendental form.
Let $P$ be the normalised moving polynomial in
Theorem~\ref{sixsign} and let $\alpha$ run over its roots.
By the Artin--Tate formula and the square order of the finite
Brauer group (as used in \cite{orient}), the absolute
discriminant of the geometric divisor lattice times a square
integer equals
\[
 A_d=p^d\prod_\alpha(1-\alpha^d).
\]
Here all divisors are defined over $\F_{p^d}$, the divisor
group is torsion free, and $\chi(\mathcal O)-1=1$.
Writing $pP=px^4+ax^3+bx^2+ax+p$ gives
\[
 A_2=(2p+b-2a)(2p+b+2a),\qquad A_4=A_2(b-2p)^2 .
\]
The second identity uses $\prod_\alpha(1+\alpha^2)=
P(\sqrt{-1})P(-\sqrt{-1})$. Explicitly,
\[
\begin{array}{c|c|r|r|l}
 p&d&a&b&A_d\\ \hline
 31&2&-60&90&2^9\cdot17\\
 41&4&-10&-46&2^{21}\cdot7\\
 43&2&4&34&2^{11}\cdot7\\
 67&2&60&98&2^9\cdot7\cdot11
\end{array}
\]
The transcendental lattice has signature $(2,2)$ and the same
absolute discriminant as the divisor lattice. In particular
the valuation is one at each indicated $\ell$. At every odd
prime the rank of its reduced form is at least three, so the
rational form is isotropic locally by the finite-field
quadratic form theorem and Hensel lifting. At two the
discriminant has odd valuation, hence is nonsquare. A
four-dimensional anisotropic form over a nonarchimedean
local field of characteristic zero has square determinant
by the local classification of quadratic forms: for nonsquare
determinant $D$ the forms $U\perp\langle a,-D/a\rangle$
realise both Hasse signs as $a$ varies, by nondegeneracy
of the Hilbert symbol. Thus the form is isotropic at two
as well. Rational isotropy follows by Hasse--Minkowski.

In middle cohomology take the decomposition used in
Theorem~\ref{sixsign}. Its divisor part away from $L$ is
unimodular of rank seventeen, since exactly one divisor
direction lies in $L$. Via the canonical lift use this part
for $N$. Then $B$ specialises to $L$ if $m=5$, and to the
orthogonal sum of $L$ and a unimodular moving plane if $m=3$.
Apply Theorem~\ref{thm:rank18vol22} on the generic fibre,
then specialise on the smooth proper model of $X^5$.
Specialisation of cycles and smooth proper base change
preserve the class \cite[\S20.3]{Ful}. The construction did
not require reduction of the auxiliary rational maps.

For $m=3$ the projector onto the moving plane is algebraic
over $\F_{p^d}$ by the Hensel separation in Theorem~\ref{sixsign}.
The skew operator $g-g^{-1}$ there is invertible, as neither
residual root is a sign. Its pair tensor gives a primitive
volume of the plane, of unit self-pairing since two is a unit.
Project two prescribed slots to that plane and contract against
its dual volume. In a basis adapted to the two summands this
gives a primitive volume of $L$ without an additional factor.
For $m=5$ we already have it. Thus $\Omega_L$ is algebraic
over $\F_{p^d}$ in all five cases. Adjoin $w$ when needed in
Proposition~\ref{p:givenfield} and transfer to $\F_p$,
dividing by the unit $d$. That proposition and
Proposition~\ref{prop:inter21} finish the proof of this theorem and Theorem~\ref{intro:five}.
\end{proof}

This argument uses different surfaces in characteristic zero,
the canonical lifts of the specified special fibres. Their
volumes do not supply a common horizontal cycle on the
original surface in Section~\ref{horizontal}.

\subsection{Why the canonical lift at 29 is different}
\label{sec:ob29}
\begin{prop}\label{prop:ob29}
For the canonical lift of $S_{29}$ the transcendental quadratic
space over $\Q_2$ is isometric to $\langle 2,2,2,2\rangle$.
Consequently this lift cannot be linked to a Kummer surface
by a chain of dominant rational maps of surfaces with equal
transcendental rank. The argument in
Theorem~\ref{thm:fivevol22} thus has a genuine restriction.
\end{prop}
\begin{proof}
The coefficient $64$ is prime to $29$, so this is again an
ordinary surface of geometric Picard number eighteen with the
same divisor lattice on its canonical lift. In
$\F_{29^2}=\F_{29}[z]$, $z^2=2$, put
\[
 \begin{split}
 A&=(x-2)(x-11-z)^2,\\
 B&=(12+6z)(x-3)(x-4-25z)^2,\\
 P&=3A-B,\qquad Q=A-B,\qquad c=27+6z .
 \end{split}
\]
Then $\gcd(P,Q)=1$ and the following is a polynomial identity:
\[
 x(x-3)(P-Q)(P-3Q)
    ((x^2-3)Q^2+P^2-xPQ)=cR(x)^2
\]
where
\[
\begin{split}
 R={}&x^8+(6+21z)x^7+(2+10z)x^6+(9+4z)x^5\\
     &+(21+13z)x^4+(27+24z)x^3+(8+2z)x^2+(3+11z)x.
\end{split}
\]
These statements follow by multiplication. The norm of $c$
is $19$, nonsquare modulo $29$. Exactly three nodes lie on
the graph $y=P/Q$, namely $(0,4z),(2,1),(3,3)$, by substitution
in the node list of Section~\ref{curves}. Both polynomials
have degree three, so the node at infinity does not occur.
On the blown-up base the strict graph has square $6-3=3$.
As in Lemma~\ref{gram} the difference $D$ of its two lifts
has square $-8-2\cdot3=-14$, is anti-invariant for the
covering involution, and satisfies $F^2D=-D$ for geometric
Frobenius $F$. Thus $(D,FD)=(FD,-D)=0$. These two classes
span the rational order-four part of the divisor group.

The covering-invariant space has form
$U(2)\perp\langle-2\rangle^{\oplus13}$ from the rulings and
the nodes. Three pairs of nodes are exchanged by $F$, since
among the four discriminants in Section~\ref{curves}
the entries $12,-15,-15$ are nonsquares modulo $29$.
Consequently its $F$-fixed part has rank twelve and determinant
$-2^{15}$, from $U(2)$, seven single roots and three sums
of pairs. The Artin--Tate formula over $\F_{29}$ gives
the determinant of the full rank-thirteen fixed divisor
space modulo rational squares as
\[
           29P_{29}^{\rm mov}(1)\cdot 2^3\cdot2
             =272\cdot16\equiv17
                 \pmod{\Q^{\times 2}},
\]
where $P_{29}^{\rm mov}$ is the monic moving quartic in
Proposition~\ref{p29}. The factors after that quartic account
for three negative signs and the order-four pair. The remaining
fixed divisor line in the covering-anti-invariant space
therefore has square class $-34$.

Over $\Q_2$ one has $17,-7\in\Q_2^{\times2}$. The resulting
divisor space has form
\[
 U\perp\langle-2\rangle^{\oplus14}
       \perp\langle2\rangle^{\oplus2}
       \ \simeq\ U^{\oplus7}\perp\langle-2\rangle^{\oplus4}.
\]
Indeed eight identical one-dimensional summands form a split
space by the local classification (the determinant and Hasse
invariant are both one, as for four hyperbolic planes).
The ambient K3 lattice is split over $\Q_2$: in the standard
description $U^{\oplus3}\perp E_8(-1)^{\oplus2}$ the two
copies of $E_8(-1)$ are rationally sixteen negative squares.
Witt cancellation now gives the stated transcendental form.
Four squares have anisotropic sum over $\Q_2$, since after
scaling a nonzero zero to be primitive integral its squares
cannot sum to zero modulo eight.

A dominant rational map as in the assertion induces a rational
similarity of transcendental forms by resolution of the graph
and the degree formula. A Kummer surface of transcendental
rank four has transcendental space similar to a four-subspace
of the split six-space $H^2(A,\Q)$ of an abelian surface.
That subspace meets any maximal totally isotropic three-space
nontrivially. This contradicts anisotropy at two.
\end{proof}

This excludes the indicated route to $(29,17)$. It gives no
obstruction to the existence of the three-position cycle in
Proposition~\ref{prop:inter21}.

\subsection{A version without a discriminant valuation restriction}
\label{sec:saturation22}
We record a second construction of the abelian volume which
uses the origin instead of a polarising class. It also gives
an extension to other Picard numbers.

\begin{lemma}\label{lem:triangle22}
For every abelian surface $A$ in characteristic zero the
volume of $H^2(A,R)$ is algebraic over its field of definition
for every prime $\ell\ge7$, without a hypothesis on divisors.
\end{lemma}
\begin{proof}
On three copies form the component of degrees $(2,1,1)$
of the pullback of $[0]$ by addition. This class $C$ is
algebraic with denominators dividing four: for
$(s,t)\in\{1,-1\}^2$ take the difference of the pullbacks
by $x+sy+tz$ and $sy+tz$ and sum with coefficients $st/4$.
This keeps odd degrees on $y,z$ and positive degree on $x$,
which forces exactly the desired distribution.

Take the unnormalised alternation on six slots of
\[
                C_{145}C_{246}C_{356}.
\]
Each slot has degree two. In a basis $e_0,\ldots,e_3$ with
$[0]=e_0e_1e_2e_3$ the answer in the lexicographic volume
basis of $\bigwedge^2 H^1(A,R)$ is $360$ times a generator.
We include the exact finite summation rule. Write
$\operatorname{sgn}(w)$ for the sorting sign of a list,
zero for a repetition. Put
$\mathcal P=\{(a,b,c,d)\in\mathfrak S_{\{0,1,2,3\}}:a<b\}$,
using a permutation as a list. For $u,v,w\in\mathcal P$
concatenate the three lists of letters with their slot labels
\[
\begin{array}{c|cccc}
     &0&1&2&3\\\hline
 u&(1,u_0)&(1,u_1)&(4,u_2)&(5,u_3)\\
 v&(2,v_0)&(2,v_1)&(4,v_2)&(6,v_3)\\
 w&(3,w_0)&(3,w_1)&(5,w_2)&(6,w_3).
\end{array}
\]
Call the concatenation $L$. Sort $L$ lexicographically
and let $M$ be the list of its six pairs of letter indices
inside the respective slots. Each term is
$\operatorname{sgn}(u)\operatorname{sgn}(v)\operatorname{sgn}(w)
\operatorname{sgn}(L)\operatorname{sgn}(M)$ by the exterior
algebra of $H^1$ and the final alternation. To make the
integer evaluation reproducible, the entire loop is
\begin{verbatim}
from itertools import permutations as perm, product
def s(t):
    return 0 if len(set(t))<len(t) else (-1)**sum(
        a>b for j,a in enumerate(t) for b in t[j+1:])
P = [u for u in perm(range(4)) if u[0]<u[1]]
n = 0
for u,v,w in product(P,repeat=3):
    L = list(zip((1,1,4,5,2,2,4,6,3,3,5,6),u+v+w))
    t = [i for j,i in sorted(L)]
    M = list(zip(t[::2],t[1::2]))
    n += s(u)*s(v)*s(w)*s(L)*s(M)
assert n == 360
\end{verbatim}
The multiplier is a unit at the indicated primes.
\end{proof}

\begin{prop}[Local hyperbolic planes suffice]\label{prop:broad22}
In the characteristic-zero setting of
Theorem~\ref{thm:rank18vol22}, keep the assumptions on the
field, trivial Galois action on divisors, determinant and
$\ell\ge7$. Replace the rank, isotropy and discriminant
conditions by the following. Write $r=\rk T(X)$,
$2\le r\le5$, $q=\max(0,r-3)$, and assume that $T(X)_\Q$
and $T(X)_R$ contain $q$ orthogonal hyperbolic planes over
their respective coefficient rings.
Let $\kappa$ be the dimension of the radical of $T(X)$
modulo $\ell$. For every unimodular divisor summand $N$
of rank $22-r-\kappa$ the primitive volume of $N^\perp$
is algebraic over $k$, and so is the full volume.
Such summands $N$ always exist. There is no further hypothesis
on the discriminant. For Picard numbers nineteen and twenty,
the hyperbolic-plane condition is empty.
\end{prop}

\begin{proof}
The proof of Lemma~\ref{lem:jacchain22} works as follows.
Divisor lattices have rank at least seventeen and discriminant
length at most five, so the proof of splitting off $U$ from
the divisor lattice applies with reduced rank at least twelve.
If $q>0$, choose a rational totally isotropic $q$-plane
whose primitive intersection $P$ with the transcendental
lattice $T$ has the property that $T\to P^\vee$ is surjective
over $R$. Such a local plane exists from the assumed $q$
hyperbolic planes. The surjectivity condition is open on local
planes, as seen in a Grassmannian chart by a unit minor for
a primitive basis. Rational planes are dense locally: by
Witt extension any prescribed plane is obtained from a
rational one by a local isometry, and by Cartan--Dieudonn\'e
the latter is a product of reflections whose nonisotropic
vectors can be approximated over $\Q$.

If $T\to P^\vee$ is onto over $\Z$, dual lifts split off
$U^{\oplus q}$ integrally. Indeed subtract combinations of
the isotropic basis to clear their mutual pairings, using
half the diagonal entries and the strict upper triangle of
their Gram matrix. Otherwise Smith reduction gives a primitive
$u\in P$ of divisibility $d>1$ in $T$, with $\ell\nmid d$.
The Jacobian step of Lemma~\ref{lem:jacchain22} decreases the
absolute discriminant by $d^2$. It preserves the rational
and local hypotheses since pullback divided by $d$ is a
rational isometry and an isomorphism over $R$ by the degree
formula. Rechoose the plane after each step. This terminates
with $U^{\oplus q}$ split off. For $q=0$ no step is needed.

Morrison's Theorem~6.3 and Corollary~6.4 now give a
Shioda--Inose structure in all four ranks. In the descent
proof the transcendental lattice has rank at most five.
There is still no nontrivial pro-$\ell$ action by $2$-adic
isometries: the possible primes at least seven for
$\operatorname{GL}_5(\F_2)$ are seven and thirty-one.
The primitive roots of the latter order have two disjoint
inverse orbits of length five over $\Q_2$, and the former
order was handled above. The remaining arguments of
Lemma~\ref{lem:kummerdesc22} apply unchanged, with
$\rk\operatorname{NS}(A)=6-r$.

Use $F$ as in Theorem~\ref{thm:rank18vol22}. In the ambient
unimodular lattices of $A$ and $X$, the primitive
transcendental lattice and the primitive divisor lattice have
the same radical dimension after reduction, since their
reductions are exact perpendiculars. This dimension is
$\kappa$ for both surfaces, by the integral similarity on
transcendental lattices. Diagonalisation yields unimodular
divisor summands of ranks $6-r-\kappa$ and $22-r-\kappa$.
Contract the volume of Lemma~\ref{lem:triangle22} against
a dual basis of the first summand in prescribed slots. This
gives a primitive volume of its perpendicular of rank
$r+\kappa$. On this perpendicular use $F$ followed by projection
to $N^\perp$. The reduced kernel is orthogonal to the reduced
transcendental subspace by adjunction. Its containing
orthogonal complement now has dimension $\kappa$, equal to
the radical dimension, so it is again contained in the
transcendental subspace. Injectivity there proves invertibility.
Transfer and the shuffle argument finish the proof.
\end{proof}

\section{The exact contraction bound with missing characters}
\label{sec:relations22}

We give a criterion which allows arbitrary multiplicative
relations among the split letters and keeps track of the
factorial attached to a closed volume. In this section use an
odd residue characteristic $\ell$ and the integers $R$ of
an unramified extension of $\Q_\ell$. Take a free quadratic
lattice over $R$ with perfect symmetric pairing and an isometry
$g$. For a fixed $h\ge1$ suppose we have an orthogonal direct
sum consisting of the following parts.
\begin{enumerate}
\item A split lattice for $g^h$, a direct sum of eigenlines over
$R$. Its distinct eigenvalues $\lambda$ are arbitrary units.
Opposite eigenspaces, meaning those for $\lambda,\lambda^{-1}$,
are in perfect duality.
\item Unimodular odd summands $L_i$ as in
Theorem~\ref{thm:weighted21}, of ranks $m_i=2r_i+1\ge3$.
We now allow $r_i>\ell$. The chosen moving eigenvalues of the
$L_i$ are multiplicatively independent modulo the group generated
by the split eigenvalues and roots of unity. Write
$\epsilon_i=\delta_i^h$.
\end{enumerate}
Either part may be empty. The split part can incorporate the
separate moving pairs of Theorem~\ref{thm:weighted21}. As before,
the bounds refer to products, permutations and arbitrary
contractions between two slots of this same space. Coefficient
extension to split eigenlines is harmless by faithful flatness.

Form an abelian group $F$ with one free generator per unordered
pair $\{\lambda,\lambda^{-1}\}$ with $\lambda\ne\lambda^{-1}$,
choosing an orientation in each pair. Add one generator of order
two for each self-inverse eigenvalue present in the split part.
Finally add one generator of order two for each $L_i$ with
$m_i<\ell$. Let
\[
       \psi:F\longrightarrow R^\times
\]
send these generators to the chosen eigenvalues and the signs
$\epsilon_i$, respectively. Give a split generator cost one
and the generator for $L_i$ cost $m_i$. For $x\in F$ let
$c(x)$ be the weighted sum of absolute values of the free
coordinates and the weighted sum of the order-two coordinates
in $\{0,1\}$, added together. Define
\[
 b_0=\min\{b\ge0:\ \ker\psi
            =\langle x\in\ker\psi : c(x)\le b\rangle\}.
\]
It is finite by finite generation. For $s\in\{1,-1\}$ put
$d(s)=\min_{\psi(x)=s}c(x)$, with the empty minimum infinite.
In particular $d(1)=0$. Let $I$ be the set of indices with
$m_i\ge\ell$.

\begin{theorem}[Relations and closed volume factors]
\label{thm:relations22}
If $g^h$ is the identity and the lattice is nonzero, the
optimal bound is one. Otherwise, for a nonzero lattice the
optimal bound with contractions is the maximum of the following
finite list, omitting the indicated empty cases:
\begin{enumerate}
\item $2$ and $b_0$,
\item $m_i+d(\epsilon_i)$ for $i\in I$ with
$d(\epsilon_i)<\infty$,
\item $m_i+m_j$ for distinct $i,j\in I$ with
$\epsilon_i=\epsilon_j=-1$, only if $d(-1)=\infty$.
\end{enumerate}
In particular for a split isometry different from the identity
the answer is exactly $\max(2,b_0)$.
\end{theorem}

\begin{proof}
We explain first the local consequences used for a single $L_i$.
Write $m=m_i$. For the lattice on $a$ slots fixed by $g^{2h}$
the even terms are products of invariant pairs. The odd terms
are products of pairs and one odd tensor on at most $m$ slots.
All reductions have nonnegative weights for the auxiliary
action in the proof of Theorem~\ref{thm:weighted21}. At weight
zero the even terms are products of form tensors. The odd
terms there use precisely one full volume and otherwise form
tensors. In particular if $a<m$ is odd there is no weight zero.

For $r_i\le\ell$ these facts follow directly from
\cite[Proposition~9.3]{orient} and the argument for
Theorem~\ref{thm:weighted21}. For clarity when $r_i>\ell$,
use \cite[Lemma~9.2, proof, and Remark~9.4]{orient}.
After removing pairings one may use the integral divided
Pfaffian covariants there. Their values lift integrally and
span after reduction, giving spanning by Nakayama's lemma.
The residual Cayley operator $X$ is of auxiliary weight two.
A homogeneous equivariant polynomial of degree $j$ evaluated
at $X$ has weight $2j$, including for the divided covariants
since their equivariance holds integrally before reduction.
In degree zero the pairings are the form. In the odd column
of height $m$ every path between two cells with no free
vector contributes a skew power of $X$ of positive degree,
or zero: an identity matrix in two alternating entries
vanishes by symmetry. This holds for repeated labels as well,
by checking the divided polynomial in characteristic zero
before reduction. Thus degree zero in this column requires
$m$ free vector entries and yields the full volume.
This proves the stated facts also in small residue
characteristic relative to the rank.

A specified distribution of slots among the $L_i$ and the split
eigenspaces is treated separately. The independence assumption
forces equal multiplicities in every moving inverse pair in
each $L_i$. As in Theorem~\ref{thm:weighted21}, the integral
lattice on these positions is the tensor product of the
separate balanced lattices, provided that the product of
characters from the split slots and signs from the odd counts
is one. Otherwise it is zero.

We first construct all required tensors. Remove the invariant
pairs in each $L_i$ and any cancelling split pairs. For split
slots with multiplicity use arbitrary basis vectors, with dual
vectors available for auxiliary contractions. The remaining
data consist of a signed list of split letters and at most one
odd tensor for each $i$. For the moment suppose there are no
indices from $I$ left. The data represent an element of
$\ker\psi$. Write it as a sum of relations of cost at most
$b_0$, allowing negatives by reversing the oriented letters.
Use one input tensor per relation, with full volumes at each
odd index. Match opposite occurrences of split letters across
the list by dual vectors with contraction one. Match repeated
occurrences of any one volume in pairs by completely contracting
the two copies. The contraction is $m_i!$ times a Gram
determinant, up to sign, hence is a unit for $m_i<\ell$.
In the unmatched occurrences choose the prescribed split
vectors and replace each unmatched volume by the desired odd
tensor on at most $m_i$ positions, which has the same character.
This produces the requested output up to a unit.

For a remaining index from $I$ whose sign is in $\psi(F)$
choose a list of cost $d(\epsilon_i)$ and image $\epsilon_i$.
Use one input consisting of the requested odd tensor together
with these additional split vectors and small volumes. The
initial data off $I$ minus the sum of all the chosen additional
lists now define a relation in $F$, once the negative signs
outside the image are dealt with. Express this relation in
short generators as above and cancel the auxiliary occurrences
in the entire expression, leaving the prescribed vectors and
odd tensors. If $-1$ is outside the image, the negative
indices in $I$ occur in even number. Group each two into
a single input. This proves the upper bound. The argument
allows finite sums because all operations are multilinear.

For the lower bound prescribe any relation in the group obtained
from $F$ by adjoining the missing order-two generators $i\in I$
with signs $\epsilon_i$. Use its minimal word, with full
volumes for the odd indices and primitive basis vectors at
the split letters. Its reduction is nonzero of simultaneous
weight zero. If it is given by diagrams with at most $b$
positions per input, some term contributes nontrivially to
the prescribed distribution of output slots and weight zero.
Decompose all internal slots by orthogonal parts and all
split slots by characters. Each vertex has only nonnegative
weights, and contraction preserves total weight, so each
vertex can be replaced by a single term in its weight-zero
expansion. Each such vertex determines a relation of cost at
most its number of slots by taking the split labels and
counting the volume occurrences. Their sum in the enlarged
group is the prescribed relation, since internal contractions
cancel inverse split letters and remove an even number of slots
of each orthogonal type.

We need one more constraint on the contributing term. For
$i\in I$ absent from the outputs it cannot use a volume of
that type anywhere. Otherwise the closed contraction in this
summand contains a positive even number of volumes and
ordinary form tensors. Replace pairs of volumes until only
two remain, by the identity expressing a product of two
alternating tensors as a signed sum of complete matchings
between them, times a Gram determinant unit. This identity
is the expansion of the determinant in a basis and needs no
factorial denominators. Form tensors now join strands or give
closed scalar loops. A contraction joining two legs of a
single remaining volume is zero by symmetry. In every other
case the two volumes pair completely and give a multiple of
$m_i!$, zero in the residue field. This contradicts the
choice of the term.

Apply this constraint first to relations in $F$ itself.
No vertex uses a volume from $I$, so these relations must
be generated by elements of cost at most $b$ in $\ker\psi$.
This forces $b\ge b_0$. Next, if $d(\epsilon_i)$ is finite,
prescribe the volume of $i$ with a shortest completion in
$F$. Some vertex must use that volume, since the external
number of slots of type $i$ is odd. With no other volume
from $I$ available this costs at least $m_i+d(\epsilon_i)$.
Lastly, if $-1$ is absent from $\psi(F)$, prescribe the two
negative volumes of $i$ and $j$. The same parity argument
requires a vertex containing both, costing $m_i+m_j$.
A nontrivial action always needs two slots at least, since
the inverse form cannot be a sum of products of fixed vectors
when their span is proper. The trivial action is immediate.
\end{proof}

\begin{prop}[Finite computation and field extensions]
\label{prop:finitekernel22}
Given the multiplicative relations on a split alphabet and
the odd summands, the formula in
Theorem~\ref{thm:relations22} is a finite integer calculation.
For all positive $h$ simultaneously there are only finitely
many calculations, assuming the split decomposition is already
given for $g$. For a fixed split alphabet of algebraic numbers
the split answer applies at all but finitely many odd coefficient
primes to a semisimple integral isometry with that spectrum,
allowing an unramified splitting extension.
\end{prop}
\begin{proof}
Present the character group by free generators for the
torsion-free part and one cyclic torsion coordinate. Compute
the kernel by integral elementary divisors, introducing
multiples of the torsion order in the last coordinate and
then projecting to $F$. Testing cost bounds by enumeration
up to the largest cost in a computed generating set and
comparing the generated subgroups by integer operations finds
$b_0$. The same method tests whether $-1$ is in the image
and, if so, supplies a first preimage bounding the search for
$d(-1)$. If $d$ is the exponent of the torsion group generated
by all the original letters and $-1$, the kernel of raising
to $h$ is determined by $\gcd(h,d)$. This determines the
coincidences of split characters, inverse pairs, self-inverse
characters, and all relations after raising to $h$. It also
determines the signs and whether a product after powering is
$-1$, since the latter has order two. Thus the same calculation
works for each fixed value of the greatest common divisor.

For the last assertion exclude primes of ramification of a
splitting field and primes under zeros or poles of the nonzero
eigenvalues or of any nonzero differences of distinct eigenvalues.
Then the spectral projectors for $g$ have unit denominators by
Lagrange interpolation. The projections split the given
lattice after unramified extension. For powers of $g$ one
can group these same summands, even when some powered eigenvalues
coincide modulo the coefficient prime. Thus the excluded set
is independent of $h$.
\end{proof}

\paragraph{Additional checks.}
The programs \texttt{pentagon.py} and \texttt{graphs.py}
verify the alternating coefficient and the polynomial identities
used in Proposition~\ref{prop:ob29}. The search code \texttt{maps.cu}
is not an input to the proof. It sieves graphs by evaluating
the branch equation in the quadratic field. The two surviving
cubic graphs were checked by exact polynomial arithmetic.

\section{Integral determinant tensors on powers of abelian varieties}
\label{sec:abelian22}
Let $A/k$ be an abelian variety of dimension $g>0$. Use geometric
\'etale cohomology with $R=\mathbb Z_\ell$ for a prime $\ell$
invertible in $k$, or integral Betti cohomology for a subfield
of $\mathbb C$ with $R=\mathbb Z$. Put $n=2g$ and $E=H^1(A,R)$.
We use the integral exterior algebra description
$H^a(A,R)=\bigwedge^a E$ and suppress the Tate twists.
In total degree $nd$ the twist for cycles is $gd$.
All cycle classes constructed below are over $k$.

For an ordered list $a_1,\ldots,a_s$ in $[0,n]$ with sum $nd$
let $I(a_1,\ldots,a_s)$ be the integral lattice of tensors
in $\bigotimes_j\bigwedge^{a_j} E$ fixed rationally by
$\operatorname{SL}(E)$. A cycle representing such a tensor is
required to have exactly the specified class on $A^s$, with
all its other multidegrees zero. These tensors transform by
$\det^d$ for the natural action of $\operatorname{GL}(E)$.

\begin{prop}[An origin construction and its dual]
\label{prop:abelianvolume22}
Both $\prod_j a_j!$ and $\prod_j(n-a_j)!$ carry
$I(a_1,\ldots,a_s)$ into the image of the cycle class map.
For $0\le i\le n$ and $m=\binom ni$, let $\Omega_i$ be the
alternating tensor of a basis of $H^i(A,R)$ on $A^m$, with
ordinary tensor signs before K\"unneth identification.
Then
\[
              \bigl(\min(i,n-i)!\bigr)^m\,\Omega_i
\]
is algebraic. In particular the primitive volume is algebraic
with $\mathbb Z_\ell$ coefficients for $\ell>\min(i,n-i)$.
This gives every odd prime for degree two in every dimension.
\end{prop}

\begin{proof}
First take $n$ slots in degree one. For each subset
$J\subseteq\{1,\ldots,n\}$ let $s_J:A^n\to A$ be the sum of
the indicated coordinates. Then
\[
        \sum_J(-1)^{n-|J|}s_J^*[0]
\]
has class a primitive alternating tensor $\omega$ of $E$.
Indeed addition pulls each letter of degree one back to a sum.
Inclusion and exclusion keep only terms hitting every slot in
the expansion of a top wedge of a basis, normalised by the
class of the origin. The K\"unneth signs give the alternating
signs with coefficient one.

Use the characteristic-free first fundamental theorem of
De Concini and Procesi \cite[Theorem~3.3, pp.~340--341]{DCP}, in its pure
covector case. Tensors in $E^{\otimes nd}$ are multilinear
polynomials in $nd$ covectors. Rational invariance implies
formal invariance over $R$, since the coaction has torsion-free
target. The theorem and the component of degree one in
each covector therefore give integral generation by products
of $d$ determinants on disjoint slots. Equivalently, these
are permutations of $\omega^{\otimes d}$. Geometric
permutations differ from ordinary tensor permutations by known
signs and hence give the same span. Alternatively, use the
combinatorial basis proof of Proposition~\ref{prop:shuffle22}
with all $a_j=1$. Each column then contributes one determinant,
and the basis argument does not use algebraic projectors.

Embed each exterior power in the corresponding tensor power
by signed sums over permutations of the letters of a wedge.
This embedding is integral and equivariant. The preceding
construction supplies algebraic classes for the embedded
invariants. Pullback by the diagonals grouping the slots
performs cup product, giving the first multiplier.

For the other multiplier use homology, identified with
complementary cohomology by Poincar\'e duality.
The homology algebra for addition is the exterior algebra on
$H_1(A,R)=E^\vee$: this follows integrally by dualising the
coproduct on the exterior algebra, whose degree-one generators
are primitive. A primitive determinant on $n$ homology slots
of degree one is obtained by applying
$\prod_{j=1}^n(1-(z_j)_*)$ to the small diagonal pushforward
of the fundamental class of $A$, where $z_j$ resets coordinate
$j$ to the origin. Indeed only the part of positive homological
degree in every slot survives. Pairing that part with $n$
cohomological letters of degree one evaluates their top cup
product and gives the determinant. Now use the same invariant
theorem for $E^\vee$ and replace diagonal pullbacks by
pushforwards under addition in each group of slots.
This gives the second multiplier, since duality identifies
$\bigwedge^{a_j}E$ with $\bigwedge^{n-a_j}E^\vee$ up to the
top determinant, trivial on $\operatorname{SL}(E)$.
All maps used are algebraic.

Finally $\det(\bigwedge^i E)=(\det E)^{\binom{n-1}{i-1}}$
for $i>0$, by diagonal matrices and density. Thus $\Omega_i$
belongs to the indicated invariant lattice and has total
degree $im=n\binom{n-1}{i-1}$. Degree zero is immediate.
\end{proof}

\begin{prop}[A factorial-free integral basis]
\label{prop:shuffle22}
Suppose the degree projectors for $H^b(A,R)$, for
$0\le b\le\max_j a_j$, are induced by algebraic correspondences
over $k$ with $R$ coefficients. Then the entire lattice
$I(a_1,\ldots,a_s)$ is algebraic, with no factorial multiplier.
The same holds if the projectors are available for
$n-\max_j(n-a_j)\le b\le n$.
\end{prop}

\begin{proof}
We give the integral spanning argument to separate it from
the geometric assumption. Draw a rectangle of $n$ rows and
$d$ columns. Use all fillings with label $j$ occurring $a_j$
times, rows strictly increasing and columns weakly increasing.
The number of fillings equals the rational dimension of $I$.
Indeed Pieri's rule for the exterior powers adds a vertical
strip of size $a_j$ at stage $j$. A chain ending at the
rectangle records precisely such a filling, and the rectangle
represents $\det^d$. Equivalently, the needed Pieri rule follows
by multiplying the alternating numerator of the Weyl character
formula by the elementary symmetric function of degree $a_j$.
This adds one to $a_j$ distinct exponents. Coincident exponents
give zero and the others give exactly the vertical strips.

In each column $c$ let $b_{cj}$ be the multiplicity of label
$j$. Split a top wedge into the exterior powers of degrees
$b_{cj}$ by the exterior coproduct, then wedge the pieces with
a common label in column order. This defines an invariant
tensor per filling. The exterior coproduct uses signed shuffles,
one term for each ordered partition of the basis indices into
subsets of the indicated sizes. No repetitions within a subset
are counted.

Fix a basis numbered $1,\ldots,n$. Index coordinates in the
output tensor by their ordered lists of subsets of basis
indices, each written in increasing order. The lexicographically
least nonzero coordinate of this tensor consists of the row
numbers occupied by each label, taken in label order. Its
coefficient is a unit. Indeed each column assigns the smallest
remaining indices to the next label. At each stage these
choices have no repetition across columns, since the rows
are strict. Any other choice at the first differing step
increases at least one index without decreasing any of the
sorted indices. Thus the minimal term occurs exactly once.
These least coordinates recover the fillings by sorting the
labels of each row. The resulting triangular unit minor
proves saturation, so rational dimension already proves that
the displayed tensors are an integral basis.

For realisation, take for each column the class of the
pullback of $[0]$ by addition on $A^s$. Select its multidegree
$(b_{c1},\ldots,b_{cs})$ by the assumed projectors.
The coproduct calculation gives precisely the required split
wedge. Multiply the column classes, correcting for the fixed
sign from regrouping the slots. The dual argument by homology
gives the other range of projectors. Project the small diagonal
in homological degrees $b_{cj}$ with cohomological projectors
in degrees $n-b_{cj}$, then combine the columns by addition.
\end{proof}

In particular the conclusion holds at every prime $\ell$ invertible in $k$ for which the abelian variety admits
an isogeny over $k$ of degree prime to $\ell$ from a product
of elliptic curves, with $R=\mathbb Z_\ell$. Indeed the
pointed elliptic curves have integral projectors from the origin
and the diagonal. Products give all degree projectors upstairs.
Pushforward and pullback along the isogeny, divided by its
degree, give them downstairs.

\begin{prop}[A limitation at two for abelian surfaces]
\label{prop:matrixob22}
Let $A$ be an abelian surface and take integral Betti
coefficients or $2$-adic coefficients in characteristic different
from two. On $A^6$ the primitive volume $\Omega_2$ is outside the
span of the classes $f^*[0_{A^3}]$, for all maps
$f:A^6\to A^3$ given by integer matrices. This includes products
of three pullbacks of the point class by arbitrary integral
linear combinations of the inputs.
\end{prop}

\begin{proof}
Reduce modulo two and choose four letters of degree one.
For a $3$-by-$6$ coefficient matrix denote its minor on a
three-subset $I$ by $[I]$. The coefficient in $f^*[0_{A^3}]$
where the four letters occur respectively on the three-subsets
$I,J,K,L$ is $[I][J][K][L]$, by expanding the top wedges
separately in the four letters. At the same coordinate
$\Omega_2$ has coefficient one precisely when the six slots
carry the six distinct unordered pairs of letters, and zero
otherwise.

The following list of sixteen coordinates gives a linear
functional by summing the indicated coefficients:
\begin{verbatim}
123 123 356 456       123 124 356 456
123 125 136 456       123 125 146 356
123 125 236 456       123 125 346 356
123 125 346 456       123 135 146 256
123 135 236 456       123 135 246 256
123 135 256 456       123 136 256 456
123 145 246 356       124 134 256 356
125 135 246 356       126 136 245 356
\end{verbatim}
Only $(123,145,246,356)$ contributes on the volume. The sum
of the sixteen products of minors is the zero function on
binary matrices. Here is a full finite check by expansion
in squarefree monomials, using $x^2=x$ for binary entries.
Let \texttt{words} be the above list as one whitespace-separated
string, read across rows. Each symmetric difference below adds
one monomial modulo two.
\begin{verbatim}
from itertools import permutations, product
W = words.split()
assert len(W) == 64
S = set()
for i in range(0,64,4):
    for p in product(*(permutations(w) for w in W[i:i+4])):
        term = frozenset((j,t) for w in p for j,t in enumerate(w))
        S.symmetric_difference_update([term])
assert not S
\end{verbatim}
The functional proves the claim. It only obstructs generation
by this specified class of maps. In particular it does not
obstruct algebraic cycles in general or the projector
construction of Proposition~\ref{prop:shuffle22}.
\end{proof}

\section{A sevenfold trace and the geometric test at 29}
\label{sec:trace23}

The argument in this section is independent of Theorems~\ref{ta}--\ref{intro:long}. Its geometric step is the prime-local realization of two tensors in Proposition~\ref{prop:cliff23}. We spell out how the proposed realization uses the deformation on an ambient square, since a rational Hodge theorem alone would not imply the local integral assertion. Even if one takes only the two tensors as input, the trace, transfer and orbit arguments specify the geometric and arithmetic requirements separately.

The obstruction in Proposition~\ref{prop:ob29} concerns a
Kummer \emph{surface}. The second lattice of a generalized
Kummer fourfold has one more direction. We give a construction
using that direction. All algebraicity assertions in the complex
argument refer to the image of the cycle class map with coefficients
in $D=\Z_{(\ell)}$, $\ell\ge5$. We work in rational cohomology
with its indicated lattices modulo torsion. We write $U$ for a
hyperbolic plane and $C(a)$ for a lattice $C$ with pairing
multiplied by $a$. Put
\[
               \Lambda=U^{\oplus3}\perp\langle-6\rangle .
\]
For a free lattice $P$ of rank $n$, its volume means a generator
of the alternating line in $P^{\otimes n}$ obtained by the
signed sum on a basis, without dividing by $n!$.
The relevant antecedent over $\Q$ is Floccari's construction
of associated K3 surfaces and his rational Hodge theorem
\cite{Floc23}. The additional issue here is primitivity at
$\ell$, including when the transcendental form degenerates
modulo $\ell$.

\paragraph{Transport hypothesis (T).}
For each marked generalized Kummer fourfold used in the argument below, assume that the normalized classes in degrees four and six from the summation-zero model transport to the restrictions from the ambient square in the indicated component, compatibly with the marking and with the involution used to select the summand. The restrictions must be realized over $D$, rather than only over $\Q$. The deformation and restriction argument below explains the proposed verification of (T). We retain (T) as an explicit hypothesis for the geometric step pending an independent check of the compatibility along the path. The trace identity itself is a lattice calculation. None of the preceding five genus-one constructions uses (T).

\begin{prop}[A volume on a generalized Kummer fourfold]
\label{prop:cliff23}
Assume the transport hypothesis \textup{(T)} of Section~\ref{sec:trace23} for the fourfolds used in this construction. 
Let $Y$ be a projective complex manifold of generalized Kummer
fourfold type. The volume of $H^2(Y,D)$ is algebraic on $Y^7$.
\end{prop}

\begin{proof}
We explain first the two algebraic tensors used in the proof.
At the model $Y_0=K_2(A)$, the summation-zero fibre in the
Hilbert scheme of three points on an abelian surface $A$, put
$M=H^3(A,D)$ and identify $H^1(A,D)$ with $M^*$ by integration.
In the notation of \cite[(2.2.2)--(2.2.4), Theorem~2.7]{OGr23},
the second and third cohomology lattices are respectively
\[
 V=H^2(A,D)\perp D\xi,\qquad
 W=M\oplus M^*,\qquad
 (a,b)\longmapsto\mu_3(a)+\nu_3(b)/2.
\]
Here $H^2(A,D)$ maps by $\mu_2$ and $2\xi$ is the class of the
nonreduced divisor. The Beauville form $q$ on $V$ has
$q(\xi,\xi)=-6$. On $W$ let $B$ be the symmetric evaluation form,
$B((a,b),(a',b'))=b'(a)+b(a')$. Transport these data to $Y$
along the deformation below. We claim that the inverse tensors
\[
                    q^{-1}\in V^{\otimes2},\qquad
                    B^{-1}\in W^{\otimes2}
\]
are algebraic on $Y^2$. For the rational deformation statement compare also
the Markman--Foster result in Floccari and Fu \cite[Theorem~4.12]{FF}. We give the denominator calculation since
rational algebraicity alone would be insufficient.

We distinguish two moduli spaces in Markman's argument.
On either square use the relative $\operatorname{Ext}^1$
of the universal sheaves. Off the diagonal it is a possibly
twisted bundle $E$ of rank six by \cite[Theorem~11.1]{Mark23}.
For the deformation theorem one starts with the
\emph{maximally twisted} model of \cite[\S13, Lemma~13.2]{Mark23}:
take a Picard-rank-one abelian surface with primitive ample
class $h$ of square $78$ and Mukai vector $(6,h,6)$.
By \cite[Theorems~1.9 and~13.3, \S12.5]{Mark23}, $E$ deforms,
allowing twists, on the square of the family of ambient
spaces. Its torus cover has a factor equal to the given
marked generalized Kummer manifold. Restrict along the square
of the fibre obtained at zero on the torus factor, giving a
twisted bundle off the diagonal on $Y^2$. One works along the twistor paths of the theorem, with the marking chosen in the component of the starting fibre. In this application the ambient moduli space has dimension $6+2=8$, its Albanese base has dimension four, and $\int_A h^2=2\cdot6^2+6=78$, the numerical condition of \cite[Lemma~13.2]{Mark23}. The ambient sheaf theorem applies to the square of the eightfold. We use the fourfold only by restriction.
The two normalized classes
\[
             \kappa_i(E)=
  [\operatorname{ch}(E)\exp(-c_1(E)/6)]_{2i},\qquad i=2,3,
\]
are understood via the ordinary bundle
$E^{\otimes6}\otimes(\det E)^{-1}$, whose character is the
sixth power of the normalized character. Since the normalized
degree-two term vanishes, in degrees four and six one simply
divides the ordinary character by $6\cdot6^5$.
In particular, these are classes over $D$.
Take the sixth tensor power of the ambient twisted reflexive sheaf and tensor with the inverse of its determinant (the reflexive hull of its top exterior power). The twists cancel because both have weight six. Pullback as a coherent sheaf to the projective square supplies a coherent extension of the ordinary tensor bundle off the diagonal. GAGA algebraizes the extension and its Chern character gives an algebraic class. The only factorials in the two relevant character components divide six. The diagonal has complex codimension
four in $Y^2$, so the restrictions in degrees four and six
are isomorphisms by purity. This also proves compatibility
with parallel transport, independently of the extension.

To compute these classes one can pass to the second model,
with Mukai vector $(1,0,-3)$, whose Albanese fibre is $Y_0$.
This comparison does not require stability of the modular
bundle of the second model along twistor paths. Indeed,
both vectors have conventional Mukai square six, so
\cite[Remark~9.2 and Theorem~9.3]{Mark23} connects the two by
deformations of moduli spaces and stability-preserving
Fourier--Mukai isomorphisms. Along the former the normalized
classes are parallel by the relative construction. Along the
latter the relative derived Hom is preserved off the diagonal
by equivalence, up to the line twists from choosing universal
families locally, which normalization removes. Equivalently,
contract the two universal classes by the Mukai pairing as
in the proof of \cite[Theorem~11.1]{Mark23}. These comparisons
restrict to Albanese fibres: an isomorphism identifies the
Albanese maps up to the induced affine isomorphism, and in
a family one follows a continuous path of base points in the
relative Albanese. Thus the calculation below gives the
transported classes.

Here is the calculation on $Y_0$. Write $I$ for the universal
ideal on $A\times Y_0$, $Z$ for its zero scheme, $p$ for
integration along $A$, and $I_i$ for the two pullbacks. Away
from the diagonal the derived Hom has just its degree-one
cohomology by stability and Serre duality. Riemann--Roch gives
\[
           \operatorname{ch}(E)
            =-p_*\big(\operatorname{ch}(I_1)^\vee
                                    \operatorname{ch}(I_2)\big)
\]
in the indicated degrees. The dual sign is $(-1)^i$ on
$\operatorname{ch}_i$ and $\operatorname{td}(A)=1$.
We have $\operatorname{ch}_1(I)=0$ and
$\operatorname{ch}_2(I)=-[Z]$. The correspondence $[Z]$
acts by $\mu_j$ on $H^j(A)$: after labelling the three
points it is the sum of the three graphs, counted with
multiplicity. More precisely, take a smooth resolution of
a component of the ordered Hilbert--Chow base change
dominating $Y_0$. The pulled back universal family is finite
flat, so its top cycle is the sum of those graphs by agreement
at the generic point. Pullback to this resolution is injective
over $\Q$ by the degree formula.

The correspondence $\operatorname{ch}_3(I)$ sends $1$ to
$\xi$ and $b\in H^1(A)$ to $\nu_3(b)/2$. To see this, remove
the locus of punctual triples from $Y_0$. Its support point
is three-torsion and each punctual Hilbert scheme has dimension
two (curvilinear triples depend on a direction and a quadratic
coefficient, and the remaining ideal is the square of the
maximal ideal). Restriction is injective in degrees two and
three by cohomology with supports. On this open set the
universal family is smooth and finite with simple ramification
on the sheet marking the double point. Indeed, locally at a
double point one may choose coordinates in which the length-two
algebra has basis $1,x$, with $x^2=ux+v$, $y=sx+t$.
The third point is determined by summation. The ramification
equation is $2x=u$ and maps isomorphically to the discriminant
$u^2+4v=0$. For the regular embedding $i:Z\hookrightarrow
A\times Y_0$ on this open, Riemann--Roch gives
$\operatorname{ch}_3(I)=i_*c_1(\det N_i)/2$. By adjunction
$\det N_i=\omega_Z$, whose divisor is this ramification
divisor. The two assertions follow from the definition of
$\nu_3$ by incidence with a marked nonreduced double point
\cite[(2.1.4)--(2.2.2)]{OGr23}.

Thus $c_1(E)=\xi_1-\xi_2$ up to overall sign.
The bidegree $(2,2)$ of $\operatorname{ch}_2(E)$ is the
negative inverse intersection tensor of $H^2(A)$, coming
from the two incidence classes. Subtraction of $c_1(E)^2/12$
adds $\xi\otimes\xi/6$. This is precisely $-q^{-1}$. The
outer components are removed by subtracting the pullbacks
of the restrictions to a point on the opposite factor.
There are no degree-one classes on $Y_0$.

For bidegree $(3,3)$ the only contributing terms are
$\operatorname{ch}_2(I_1)\operatorname{ch}_3(I_2)$ and
$\operatorname{ch}_3(I_1)\operatorname{ch}_2(I_2)$, with
opposite dual signs. Each gives, up to sign, one canonical
evaluation tensor between $M$ and $M^*$ by the two incidence
computations. The signs in ordinary tensor coordinates agree:
interchanging the two copies changes the sign of the third
character and graded transposition on bidegree $(3,3)$ also
contributes a minus sign. Normalization does not alter this
component because $H^1(Y_0)=0$. It is therefore $\pm B^{-1}$.
To select it algebraically after deformation, use the involution
induced at the model by inversion of $A$. It deforms along
the path, after marking the finite group of automorphisms
trivial on $H^2$, by \cite[proof of Proposition~4.6]{Floc23}.
It acts by $-1$ on $W$ and by $1$ in degrees zero and two.
Apply half the identity minus half the involution on each
leg. All other bidegrees of total degree six are killed.
This proves both claims.

For $y\in V$ let $C_y$ have matrix
$(\int_Y y\,w_iw_j)_{ij}$ in a basis of $W$, and put
$J_y=B^{-1}C_y$. We record the numerical input to the
trace. For $y=x+t\xi$ write $X$ for the skew matrix of
the form $x\in\bigwedge^2 M^*$ and $X^\#$ for the complementary
skew matrix obtained by dualizing against the orientation.
Then $XX^\#=X^\#X=-\operatorname{Pf}(X)I_4$ and
$2\operatorname{Pf}(X)=\int_A x^2$. In dual bases,
\cite[Proposition~2.11 and Corollary~3.7]{OGr23} at $n=2$
give
\[
 C_y=\begin{pmatrix}-X&ctI_4\\-ctI_4&-3X^\#\end{pmatrix},
 \quad c=\pm3,\qquad
 J_y^2=\left(9t^2-3\operatorname{Pf}(X)\right)I_8
                   =-\tfrac32 q(y,y)I_8 .
\]
The calculation is unchanged by transport. Indeed the ordinary tensor bundle defining $\kappa_i$ on the complement of the relative diagonal has a topological Chern character along each deformation path. The two factors lie over the same parameter. Pullback by the square of the inclusion of the Albanese fibre respects this character, and the complement determines degrees four and six uniquely. On the torus cover, a nonidentity deck translation changes the torus coordinate, so the slice at zero embeds, and the diagonal pulls back set-theoretically to the slice diagonal. Thus the comparison only requires the indicated off-diagonal deformation and purity in these two degrees. In particular
orthogonal vectors give anticommuting matrices.

The trace $\Tr(J_{y_1}\cdots J_{y_7})$ is a primitive
alternating form. Indeed, choose a $q$-orthogonal basis over
$D$ of unit norms by successive splitting. In a word with a
repetition, anticommute and cancel equal letters. The odd
word left has length at most five, so conjugation by an
unused generator negates it. For a word using all seven,
permutations give exactly their signs. The product commutes
with every generator and is scalar. To see this directly,
the 64 ordered subset products of the first six generators
are linearly independent over $\Q$ by trace orthogonality.
Every nonempty such product has trace zero, by conjugation
with a member for even length and a nonmember for odd length,
and its square is a nonzero scalar. They thus span all
$8$ by $8$ matrices. The square of the sevenfold product
is a unit scalar, so its trace is eight times a unit of $D$.
In fact, squaring on an orthogonal basis and changing basis by
the determinant gives, for arbitrary vectors,
\[
 \Tr(J_{y_1}\cdots J_{y_7})^2
         = 8^2(3/2)^7\det\big(q(y_i,y_j)\big).
\]
On the usual six exterior basis vectors followed by $\xi$
the determinant is six and the absolute trace is $81$.

On $Y^7$ multiply the seven pullbacks of $B^{-1}$ on
successive pairs, cyclically including the last and first.
Each factor of the product variety receives degree six.
Evaluation against $y_1\otimes\cdots\otimes y_7$ gives the
above trace up to a fixed sign from commuting odd classes:
each vertex contributes $C_{y_i}$ and each edge $B^{-1}$.
Apply the correspondence $q^{-1}$ on each slot, using
Poincar\'e duality between degrees six and two. As $q$ is
unimodular over $D$, the result is a primitive volume.
There is no division by $7!$.
\end{proof}

\begin{prop}[Prime-local transfer to a K3 surface]
\label{prop:transfer23}
Assume the transport hypothesis \textup{(T)} of Section~\ref{sec:trace23} for the fourfolds used in this construction. 
Let $X$ be a complex projective K3 surface, $T$ its
transcendental lattice, $r=\rk T$, and $a$ the dimension
of the radical of $T/\ell T$. Suppose
\begin{enumerate}
\item $T_{\Q}$ embeds isometrically into $\Lambda(2)_{\Q}$,
\item $T_{\Z_\ell}$ embeds primitively and isometrically into
$\Lambda(2)_{\Z_\ell}$.
\end{enumerate}
The volume of $H^2(X,D)$ is algebraic. The first condition
is automatic for $r\le4$, and the second for $r+a\le6$.
\end{prop}
\begin{proof}
For the first assertion about the hypotheses, the form
$\Lambda(2)_{\Q}\perp(-T_{\Q})$ has signature $(r+1,6)$.
For $r\le4$ one can remove $r$ hyperbolic planes by Meyer's
theorem: before the last removal the dimension is $9-r\ge5$
and the form is still indefinite. Witt cancellation gives
the required embedding. Locally split $T$ into a unimodular
part of rank $r-a$ and a part with Gram matrix $G$ divisible
by $\ell$. Embed the unimodular part by diagonalization:
a unimodular lattice of rank at least two represents every
unit by the finite-field classification and Hensel lifting.
The remaining ambient rank is $7-r+a\ge2a+1$. Consequently
it splits off $a$ hyperbolic planes by successive lifting of
nonzero isotropic vectors and completion to hyperbolic pairs.
In these planes the independent vectors
$e_i+\sum_j G_{ij} f_j/2$ realize $G$ primitively.

Combine the two embeddings into a rational embedding
primitive at $\ell$. Indeed, by Witt extension the local
embedding differs from the rational one by a local isometry.
Approximate a reflection decomposition of that isometry by
rational reflections. Integrality and the existence of a unit
maximal minor are open conditions. Take the saturated integral
lattice of the rational image in $\Lambda$, with the period
transported from $X$. By period surjectivity as in the proof
of \cite[Lemma~5.4]{Floc23}, choose a projective fourfold
$Y$ of generalized Kummer type with this transcendental
lattice. Its associated fixed K3 surface $j:S\hookrightarrow Y$
has a primitive Hodge embedding
\[
               j^*:H^2(Y,\Z)(2)\hookrightarrow H^2(S,\Z),
               \qquad T(Y)(2)\simeq T(S)
\]
by \cite[Lemma~5.5]{Floc23}. The image is unimodular at
$\ell$. Its orthogonal complement has type $(1,1)$ and
is generated over $D$ by divisor classes by the Lefschetz
theorem. Pull back the volume of Proposition~\ref{prop:cliff23}
and take its signed shuffles with the volume of these fifteen
divisor directions. In an adapted basis each permutation
occurs once. This gives the full primitive volume of $S$.

It remains to check that the rational isometry
$T(S)_{\Q}\to T(X)_{\Q}$, integral and invertible at $\ell$,
extends to an isometry of the full rational second cohomologies
integral and invertible there. Fix integral markings by the K3
lattice. A rational extension exists by Witt's theorem. For
a local extension first extend the given map modulo $\ell$
by Witt's theorem on subspaces of a nonsingular space,
including degenerate subspaces. Primitivity ensures that
the reductions are embedded subspaces. Lift this ambient
isometry to $\Z_\ell$ by lifting a reflection decomposition.
Suppose it agrees on $T(S)$ modulo $\ell^n$, $n\ge1$.
On its reduced image the target minus the current image
divided by $\ell^n$ defines a map $H$ to the ambient reduced
space. Pairing with a second vector of the image gives an
alternating form there, since both embeddings are isometries.
Extend the prescribed rows $(Hu,v)$ for $u$ in that
subspace and $v$ arbitrary to an alternating form on the
whole space by completing a basis. Lift the independent entries of this alternating matrix and use
the unimodular pairing to obtain a skew-adjoint operator $J$.
Composing on the left by
$(1+\ell^n J/2)(1-\ell^n J/2)^{-1}$ corrects the error
modulo $\ell^{n+1}$. The limit gives the local extension.
The two extensions differ by an isometry of the local
orthogonal complement of the target transcendental space.
Approximate it again by rational reflections in that
complement. The resulting rational extension is integral
at $\ell$ and is Hodge since the complements have type
$(1,1)$. Thus Lemma~\ref{hunit} applies to $S$ and $X$. Apply the
resulting correspondence in every slot.
\end{proof}

\begin{prop}[Geometric generation and an exact descent threshold]
\label{prop:29geo23}
Assume the transport hypothesis \textup{(T)} of Section~\ref{sec:trace23} for the fourfolds used in this construction. 
For $(p,\ell)=(29,17)$ the primitive volume $\Omega_L$
on the cube is algebraic with $\Z_{17}$ coefficients over
some finite extension. There is an integer $e\ge0$ such
that over $\F_{29^h}$ integral Tate surjectivity on all
powers in all codimensions holds if and only if $17^e\mid h$.
In particular, all geometric Tate classes on all powers are
algebraic over a common finite extension.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:ob29} the reduction is ordinary and has geometric Picard rank eighteen. Take its canonical lift over the Witt ring of $\F_{29^4}$, extending the residue field first to define the geometric divisor classes. Taelman's comparison \cite[Theorem~3.1 and Proposition~3.5]{Tael} identifies the geometric Picard groups, preserves ampleness and identifies normalized Frobenius with a rational Hodge operator. In particular the lift is projective and its transcendental rank is four. For projectivity one lifts a positive power of an ample class, defined over the base after descent, and algebraizes the polarized formal lift. This comparison concerns the canonical lift of this reduction and imposes no lifting assertion on the original characteristic-zero surface. Its geometric divisor lattice
contains a unimodular summand of rank seventeen over $\Z_{17}$
by the splitting of Theorem~\ref{sixsign} and preservation of
divisors on the lift. The reductions of the primitive divisor
and transcendental lattices are exact perpendiculars inside
the nonsingular K3 lattice, so both radicals have dimension
at most one. Proposition~\ref{prop:transfer23} applies after
passage to $\C$.

The algebraicity of the full volume passes to the geometric
generic fibre. Indeed a cycle over $\C$ spreads over an
integral variety of finite type over the algebraic closure
of the fraction field of the Witt ring. After shrinking to
a smooth connected base, its class in the constant smooth
proper family is constant in $17$-adic cohomology, so one
may specialize to a closed point. The cycle now uses only a
finite extension of the fraction field. Specialize on the
proper smooth model after this extension, using
\cite[\S20.3]{Ful} and smooth proper base change. The full
volume stays primitive. Enlarge the finite residue field to
contain $\F_{29^4}$. Contract the prescribed first seventeen
slots with a dual basis of the unimodular divisor summand
outside $L$ in Theorem~\ref{sixsign}. The complementary
five-space is the orthogonal sum of $L$ and a unimodular
moving plane. As in the proof of Theorem~\ref{thm:fivevol22},
the Hensel projector and $g-g^{-1}$ give the dual volume of
the plane. Contracting two prescribed slots leaves a primitive
$\Omega_L$, without a combinatorial factor.

Here $\varepsilon=1$, so $\Omega_L$ is fixed over $\F_{29}$.
Let $e$ be the minimum of $v_{17}(m)$ over the nonempty set
of extension degrees $m$ on which it is algebraic. For a
minimizing $m$, transfer to the subfield of degree $17^e$
and divide by the unit $m/17^e$. Base change gives every
multiple of $17^e$, and minimality excludes all other degrees.
Proposition~\ref{p:givenfield} gives the assertion on cycle
maps. For the last assertion take the compositum with the
degree-four field. All divisor eigenvalues then equal one,
and the moving inverse pairs have no additional multiplicative
relations modulo roots of unity, as in
Theorem~\ref{sixsign}. Thus the geometric Tate spaces are
already fixed over this field.
\end{proof}

The proof leaves $e=0$ as a question. An unspecified finite
field of definition for the geometric cycle cannot be replaced
by a prime-to-$17$ extension merely because its class is fixed.
The construction also does not give the horizontal volume
of Section~\ref{horizontal}: a transcendental form of signature
$(2,5)$ cannot embed in a real space of signature $(3,4)$.

\begin{prop}[Frobenius orbits detecting the descent exponent]
\label{prop:orbit23}
Assume the transport hypothesis \textup{(T)} of Section~\ref{sec:trace23} for the fourfolds used in this construction. 
Write $Z=S_{29}^3$, fix a projective embedding and choose
$V=V_1$ from Proposition~\ref{prop:inter21} over $\F_{29}$.
For each degree-three Hilbert polynomial take the reduced
geometric Hilbert scheme of subschemes of $Z$ with that
polynomial. Partition it into disjoint geometrically irreducible
locally closed strata as follows. From each irreducible
component remove its intersections with the others, then
repeat on the reduced closed remainder. Keep a stratum $C$
if, for the fundamental three-cycle $[D]$ of one fibre of
the universal family on it,
\[
                       \deg(V\cdot [D])\notin17^2\Z_{17}.
\]
This is independent of the fibre. If $m(C)$ is the orbit
length of $C$ under Frobenius, then
\[
                     e=\min_{C\ \mathrm{kept}} v_{17}(m(C)).
\]
In particular, a single geometrically irreducible family over
a prime-to-$17$ extension, containing one geometric witness,
suffices for descent to the prime field.
\end{prop}
\begin{proof}
The stratification terminates for each polynomial by strict
dimension drop and commutes with Frobenius. The intersection
number is constant on each stratum by algebraic equivalence in
a flat family over a connected base (or by pullback to curves
and specialization). As $V$ is defined over the prime field,
the retained strata form whole orbits. Every witness over
$\F_{29^h}$ can be chosen to be an integral subvariety by
Proposition~\ref{prop:inter21}. It defines a point of exactly
one of these strata after scalar extension, hence $m(C)$ divides
$h$. In particular the minimum is attained on a nonempty
set by Proposition~\ref{prop:29geo23}.

Conversely, $C$ descends to a geometrically irreducible
locally closed variety over $\F_{29^{m(C)}}$ by Galois descent.
By the Lang--Weil estimates \cite{LW23} it has a point over
every sufficiently large extension of that field. Choose the
relative degree prime to $17$. The point gives a witness
over that extension by the universal family. By
Propositions~\ref{prop:inter21} and~\ref{prop:29geo23} this
implies $e\le v_{17}(m(C))$, proving the formula. The last
assertion follows by the same argument for a geometrically
irreducible base with a flat family of three-dimensional
subschemes. The criterion has no asserted bound on the
Hilbert polynomials one must examine.
\end{proof}

\subsection{Odd rank and the cost of a trace}
The trace argument has an abstract form. We state precisely
what it would take to use it in place of a horizontal volume.

\begin{prop}\label{prop:spin23}
Let $R_0$ be a discrete valuation ring of characteristic zero
with two invertible, $V$ a free module of rank $2s+1$ with
unimodular symmetric pairing $q$, and $W$ free of positive rank.
Let $J:V\to\End(W)$ be linear, with
$J_x^2=cq(x,x)\id_W$ for $c\in R_0^\times$.
The multilinear form
\[
           (x_1,\ldots,x_{2s+1})\longmapsto
                  \Tr(J_{x_1}\cdots J_{x_{2s+1}})
\]
is alternating. Over a splitting field the product on an
orthogonal unit basis has two possible eigenvalues $\pm a$
with $a$ a unit. If the multiplicities are $b_+,b_-$, the
coefficient of the form in a dual volume basis has valuation
$v(b_+-b_-)$, with the value $+\infty$ for zero. When
$\rk W=2^s$ the coefficient is always a unit.
\end{prop}
\begin{proof}
An orthogonal unit basis exists by reduction and splitting:
if all norms were zero modulo the maximal ideal then polarization
would force the reduced form to vanish. Orthogonal letters
anticommute. Repeated basis letters reduce to a shorter odd
word whose trace vanishes by conjugating by a missing letter.
For the full word permutations act by sign. Its square equals
$(-1)^s c^{2s+1}\det(q)$ in this basis, a unit. The two roots
of this scalar are distinct, giving the trace formula.
For rank $2^s$, the $2^{2s}$ subset words from the first $2s$
letters are orthogonal under the trace pairing, with nonzero
self-pairing. Indeed a nonempty reduced word is negated by
conjugation by a member for even length and by an unused letter
for odd length. These words span all endomorphisms over the
fraction field. The full word commutes with them and hence is
scalar, proving the unit assertion.
\end{proof}

For an application suppose $V$ is a direct summand of twisted
cohomology cut out by an algebraic projector. Assume that raising
its indices by $q^{-1}$ and making the cyclic contraction of the
$J$ tensors on $W$ are realized by algebraic correspondences
over the chosen field with the indicated coefficients. This
holds, for example, if $J$ itself is given by such a tensor
in $V^\vee\otimes W^\vee\otimes W$ with algebraic evaluation.
The proposition supplies a primitive volume whenever the
multiplicity difference is a unit. An equally weighted sum of
the two signs gives zero, even though all quadratic relations
survive. Thus a quadratic relation alone does not imply a
volume certificate.

In rank seven it suffices to supply such data with $\rk W=8$.
For the horizontal question one would need these cycles over
the orientation field (or a suitable transfer) and control of
their denominators. We have not constructed them there.
Neither a rational splitting of the relevant algebra nor the
existence of a cohomological spin representation asserts their
algebraicity.

\section{Integral tests for mixed products over towers}\label{sec:towers}
After the study of residual collisions we return to the opposite situation. Assume integral spectral splitting on each labelled summand as in Theorem~\ref{th:fields}. No separation across different surfaces is needed. We retain $k_h$, $K_e$ and $I_e$ from its statement.
\begin{center}
\begin{tikzpicture}[every node/.style={draw=citeblue,rounded corners=2pt,fill=citeblue!4,align=center,font=\small,inner sep=4pt},>=Stealth]
\node (a) at (0,0) {Two positions\\matrix units};
\node (b) at (3.85,0) {Unit test\\whole modules};
\node (c) at (7.65,0) {Contractions\\all words};
\node (d) at (11.5,0) {Transfer\\all fields};
\foreach \i/\j in {a/b,b/c,c/d} \draw[->,thick,draw=urlgreen] (\i)--(\j);
\end{tikzpicture}
\end{center}
\begin{proof}[Proof of Theorem~\ref{th:fields}]
For a projector $P$ with coefficients in $R$, the notation $PA$ means composition with the cycle after extending coefficients. Intersections of the resulting classes are calculated by linearity over $R$. If a pair of extended classes has unit pairing, at least one pairing of actual integral cycles used in their expansions must be a unit, because otherwise the entire sum belongs to the maximal ideal.

Work first over $k_e$. Flatness commutes with kernels of
$F^e-1$ and with the cycle image. Integral K\"unneth and the
splitting hypothesis express the invariants over $R$ as the
direct sum of fixed words. No separation modulo $\ell$ of the
eigenvalues of $F^e$ or of words is needed. A nonzero scalar
acts injectively on a free $R$-module. Pairings of opposite
words are perfect, proving necessity by projecting classes
and using bilinearity.

For sufficiency let $U$ be any eigenmodule, and $U'$ its
inverse. The whole tensor $U'\otimes U$ is invariant under $F$.
By the pair test it is algebraic over $k_e$. Via the perfect
pairing it supplies every matrix unit on $U$. The algebraic
submodule of a fixed word is therefore stable under each
factor endomorphism, hence under the full matrix algebra of
the word. This uses cup products and pushforwards on the
shared surface. In a local ring a unit ideal of intersection
values contains a unit among the generating values. Both
projected vectors giving that value have a unit coordinate.
Matrix units give all of both words regardless of multiplicity.

In any fixed word cancel opposite pairs. Count self-dual
occurrences positively. The remaining signed count lies in
$K_e$. Express it as an integral combination of the generators,
using inverse words for negative coefficients. Concatenation
gives their whole tensor product. Whenever two opposite legs
are to be removed, use a pair of vectors with pairing one.
This contraction maps onto the whole remaining tensor module
and preserves algebraicity. For self-dual letters the two
vectors need not coincide, even at two. Cancel all excess
pairs, permute and restore the originally removed pairs using
the two-position test. Faithful flatness over $\Z_\ell$
completes the fixed-field proof.

For arbitrary $h$ take $e$ in the displayed list with
$v_\ell(e)=\min(v_\ell(h),v_\ell(u))$. Then $\gcd(h,u)\mid e$
and $\ell\nmid e/\gcd(e,h)$. Indeed $e$ contains the entire prime-to-$\ell$ part of $u$, so the divisibility of the gcd holds prime by prime. Its $\ell$-part divides $h$, giving the asserted unit index. Every word fixed by $F^h$ is fixed by $F^e$ since its eigenvalue has order dividing
$\gcd(h,u)$. Realize the class over $k_e$, extend to the
compositum and push down to $k_h$. The image is the original
class multiplied by $e/\gcd(e,h)$, a unit.
\end{proof}

\begin{corollary}[Uniformity away from finitely many primes]\label{th:uniform}
Assume rational Tate on all single and double products over
$k_u$ at one prime. There suppose also that the projected
pairings of opposite basis words for $K_u$ are nonzero on
cycles after splitting coefficients. Use the eigenmodules
of each whole surface here, without any optional refinement.
Then integral Tate holds on all products over all finite
extensions simultaneously outside a finite set of primes.
In particular rational Tate on all products over $k_u$ at
one prime suffices.
\end{corollary}
\begin{proof}
Interpolate in $F$ over $L$ in characteristic zero. On each
single or double product choose integral cycles spanning a
rational basis of the fixed space in each degree and complementary
cycles with nonsingular intersection matrix. These exist by
rational Tate and perfect duality on invariant spaces by
semisimplicity. Dimensions are independent of the prime by
counting eigenwords. Where these finitely many determinants
are units, the cycles span integrally by pairing and solving
for coordinates. For each basis word fix two integral cycles
with nonzero projected intersection. This value lies in $L$,
since the projectors are polynomials in algebraic correspondences
and intersections are integers before taking linear combinations.
Exclude primes supporting the norms of these values and their
denominators, the failure primes of interpolation, and divisors
of $qu$. Theorem~\ref{th:fields} now needs only $k_u$.
\end{proof}

\section{Five K3 surfaces in characteristic three}\label{sec:long22}

\subsection{Arithmetic block lengths}
For the rest of this section $T$ denotes Long's fifth surface and $D$ his fourth. Write $\mathcal B$ for the excluded primes of the introduction. We apply the distinction between products and contractions to
Long \cite[\S\S7--8]{Long}.
For one K3 over a finite field the use of integral generators of
the geometric relation lattice for contractions, and of Graver
generators for products, is due to
Li \cite{Li}.
For the opposite-pairing method on mixed products see
Pineda Montoya \cite[\S3]{SP}. We retain the torsion part of the
characters over the specified field and keep integral coefficients
at the primes indicated below.

Use all five surfaces $X_2,X_3,X_5,D,T$ of Long, with each
position labelled by a surface. Arbitrary repetitions and
omissions are allowed. Write $F$ for geometric Frobenius over
$\mathbb F_3$, on each middle cohomology twisted by one. We take
invariants of $F^h$ and allow auxiliary positions labelled only
by these same surfaces. Contractions join two positions of the
same surface by intersection. A bound concerns generation of
the lattices of invariants. It imposes no algebraicity hypothesis.

Here are the spectral inputs, from Long's Tables (11), (13), and
Theorem~10. On each surface the section and fibre span a
unimodular plane fixed by $F$. Each $X_i$ has ten moving inverse
pairs and so does $D$. The surface $T$ has six moving inverse
pairs and an additional finite part with polynomial
$(x^2-1)^2(x^4+1)$. The latter consists of divisor classes over
a finite extension. Choose the orientations of Long's Theorem~10.
Record a signed multiplicity for each moving inverse pair by
counting the chosen root minus its inverse. For a word to have
finite-order eigenvalue, the signed multiplicities must be
constant on the ten pairs of each $X_i$ and of $D$, and on
each of the two oriented triples in $T$. Denote the six constants
by $n_2,n_3,n_5,n_D,n_+,n_-$. The remaining condition is
$n_2+n_3+n_5=0$. Conversely these conditions suffice.
The moving letters together contribute the eigenvalue
$\xi^{n_D}$, where $\xi$ has exact order six. All this concerns
the original Frobenius before extension of the ground field.

Recall the excluded set $\mathcal B$ of the introduction. This set is a sufficient exclusion for the local calculations.
For reproducibility, let $s_{ij}$ be entry $j$ of column $i$ in
Long's Table~(11), with $s_{X_2,4}=-171$. Put $c_{i0}=1$ and
$c_{ik}=-\sum_{j=1}^k c_{i,k-j}s_{ij}/k$ for $1\le k\le10$.
Form the reciprocal polynomial of degree twenty with first
eleven coefficients $3^{1-k}c_{ik}$ in descending order. For
$T$ divide out $(x^2-1)^2(x^4+1)$. Write $f_i$ for the five
resulting polynomials. The prime supports of their discriminants,
in the order $X_2,X_3,X_5,D,T$, are
\[
\begin{gathered}
 \{3,11,391579346881\},\quad\{2,3,11,67,1693,275531\},\\
 \{2,3,5,11,269,1643819\},\quad\{2,3,17,34902440303\},
 \qquad\{3,13,103,313\}.
\end{gathered}
\]
The resultant of $f_T$ with $(x^2-1)(x^4+1)$ has prime
support $\{3,5,103\}$. These computations use ordinary
polynomial resultants. Keeping the unimodular planes separate
avoids extra resultants with the eigenvalue one.

\begin{prop}[Exact arithmetic lengths for the five surfaces]\label{prop:long22}
Let $h\ge1$. Work over $\mathbb Q_\ell$ for $\ell\ne3$,
or over $\mathbb Z_\ell$ for $\ell\notin\mathcal B$. On all mixed
products over $\mathbb F_{3^h}$ the optimal bound for disjoint
products and the optimal bound allowing contractions are,
respectively,
\[
\begin{array}{c|rr}
 \gcd(h,6)&\text{products}&\text{with contractions}\\\hline
 1&60&31\\
 2&30&30\\
 3&20&20\\
 6&20&20 .
\end{array}
\]
These bounds use only the stated spectral inputs.
\end{prop}
\begin{proof}
After a finite coefficient extension the separate eigenlines
of $F$ split integrally in the indicated good cases. Indeed the
moving polynomials are separable modulo $\ell$, and on the extra
divisor space of $T$ the order divides eight. Orthogonality
and perfection of the form give perfect pairings of inverse
spaces. For self-inverse characters a vector of unit norm exists
by diagonalization at odd primes. Use dual bases in paired
spaces. Equality of spans can be checked after faithfully flat
extension, including spans allowing contractions, since every
fixed diagram is multilinear in its inputs. We split $F$ itself,
so collisions after taking the $h$th power cause no problem.
The two outer degrees are fixed lines after twisting and cannot
improve any lower bound by projection to the middle slots.

In each word first remove the opposite moving pairs. Each
positive $X_i$ row may be matched one copy at a time to a
negative $X_j$ row, costing twenty slots. Each oriented triple
of $T$ or its inverse costs three. The remaining letters are
ordinary characters of order dividing eight and copies of
a ten-letter $D$ row of the same orientation. Set
$r=6/\gcd(h,6)$, the order of $\xi^h$. Separate groups of
$r$ rows. If $h$ is even, $r$ is odd and there is no
nontrivial common character between the ordinary part and
the $D$ rows. For odd $h$, any remaining nonempty list
of rows consists of exactly $r/2$ rows, with product $-1$.
A minimal sublist of ordinary letters with product $-1$
has size at most eight, by distinctness of its partial products.
Ordinary product-one lists split into lists of length at most
eight by the same argument. As $5r+8\le\max(20,10r)$ for
$r=2,6$, this proves the disjoint upper bound.

For odd $h$, a negative ordinary line is present on $T$.
Attach one negative letter to each group of $r/2$ rows.
Two such groups give $r$ rows by contracting the added legs
with unit pairing. If a group was completed instead by ordinary
letters of product $-1$, use their minimal sublist with another
negative leg and contract. This costs at most nine slots for
the ordinary input. Thus for odd $h$ the bound with contractions
is at most $\max(20,5r+1)$.

For both lower bounds, a relation with nonzero $X_i$ count
uses at least twenty slots. There exist such relations, and
the signed counts add under disjoint multiplication and under
nonzero contractions because every internal pairing removes
inverse letters. Thus an input of at least twenty slots is
necessary. For products apply the same reasoning to the word
on $D$ alone consisting of $r$ full rows. No nonempty proper
subword is fixed, giving the additional lower bound $10r$.
With contractions any nonzero output count on $D$ needs a
vertex with nonzero such count. For even $h$ this costs at
least $10r$ slots. For odd $h$ the vertex must either use at
least $r$ rows in absolute signed count or use at least $r/2$
and one ordinary letter. The latter lower bound is $5r+1$.
These arguments hold for linear combinations by expanding
every input and projecting onto the chosen output word.
\end{proof}

\subsection{Five scalar tests over a single extension}
Write $k=\mathbb F_{3^{24}}$. On each moving eigenline use the
projector given by interpolation in $F$ after removing the section
and fibre plane. On $T$ include the extra finite eigenvalues in
the interpolation. These projectors are integral after adjoining
the roots to $\mathbb Z_\ell$ for $\ell\notin\mathcal B$. They are
algebraic correspondences with the extended coefficients.
Indeed the two outer projectors come from a rational point, the
plane projector uses the inverse unimodular Gram matrix of
section and fibre, and $F$ on the twisted middle part is induced
by a Frobenius graph or its transpose with the normalization
$1/3$. The finite eigenvalues in the additional part on $T$
are distinct as character values after taking their distinct
representatives, and $F$ acts semisimply there.

For each $X_i$ write $W_i$ for the word using its ten chosen
roots in any fixed order. Define $W_D$ in the same way, and
write $U_1,U_2$ for the triples of $T$. A bar on a word inverts
each letter. For each of the following five words $w$ let $P_w$
be the product of its individual projectors, and let $Y_w$
be the product of surfaces with the prescribed labels:
\[
 W_2\overline{W_3},\qquad W_3\overline{W_5},\qquad
 W_D,\qquad U_1,\qquad U_2 .
\]
For $w$ of length $m$, take cycles $A,C$ of codimension $m$ on
$Y_w$ over $k$. The test is that the ideal generated in the
splitting valuation ring by
\[
                 \deg\big((P_w A)\cdot (P_{\bar w} C)\big)
\]
be the unit ideal. The two cycles may vary separately for every
test. One pair of integral cycles with unit value suffices, by
bilinearity and locality.

\begin{prop}[Uniform integral detection]\label{prop:longunit22}
For $\ell\notin\mathcal B$, integral Tate surjectivity in every
codimension on all mixed products of the five surfaces over
every finite extension of $\mathbb F_3$ is equivalent to the
five tests. Moreover, suppose that at a single prime different
from three the rational cycle maps span the indicated opposite
lines after projection for each of the five tests over $k$.
Then integral Tate surjectivity holds simultaneously on these
products over all finite extensions for all but finitely many
coefficient primes.
\end{prop}
\begin{proof}
Each tested word and its inverse are fixed by $F^{24}$ and lie
in perfectly paired rank-one summands. Thus necessity follows by
projecting cycle classes. For sufficiency a unit degree realizes
both whole lines by algebraic classes over the splitting ring.
The ordinary divisor part is also algebraic integrally over $k$.
Indeed the geometric divisor lattice is saturated in integral
middle cohomology by the Kummer sequence. Its rational span is
exactly the finite-order part by the spectral inputs. Frobenius
to the power $24$ fixes the divisor classes, which descend
because a K3 surface has trivial Picard variety and the Brauer
group of a finite field vanishes. The outer degrees are algebraic
by the rational point. An opposite moving pair is obtained from
the diagonal by the individual projectors.

Contracting $W_2\overline{W_3}$ with $W_3\overline{W_5}$ along
the ten matching positions gives $W_2\overline{W_5}$ up to a
unit, by the perfect inverse-line pairings. This also gives its
inverse from the two inverse words. Hence all products over $k$
are covered by the row decomposition in the previous proof.
Each contraction of cycle classes is algebraic by intersection
and proper pushforward. Faithful flatness gives the result over
$\mathbb Z_\ell$. No new invariant words occur over extensions
of $k$, since every root of unity arising as the eigenvalue
of a whole word has order dividing $24$. For any $h$ use the
compositum of $k$ and $\mathbb F_{3^h}$ and transfer back. The
index divides $24$, a unit at the primes under consideration.

Finally all projectors used for the tests can be written as
correspondences over one number field of coefficients. Fix an
embedding of this number field into an algebraic closure of
the rational testing local field. Rational spanning then gives
for each test two actual integral cycles with nonzero degree
after projection. These five degrees are nonzero algebraic
numbers, since they are linear combinations of ordinary
intersection numbers with algebraic coefficients. Outside $\mathcal B$
and the primes supporting their norms or denominators all five
degrees are units at every place. The first assertion applies.
\end{proof}

The rational hypothesis in Proposition~\ref{prop:longunit22}
follows, in particular, from the mixed rational Tate conclusion
of Long's Theorem~3 with its stated higher abelian Tate input.
That deduction retains this external dependence. The set $\mathcal B$
controls the splitting argument only. The additional primes
from the five nonzero degrees have not been determined.

\subsection{Four cycles and a quadratic norm}
\begin{prop}\label{norm13}
For $\ell\notin\mathcal B$ the five tests are equivalent to the
existence of four integral cycles over $k=\F_{3^{24}}$ with
the following properties.
\begin{enumerate}
\item For each of the first three words $w$ one cycle $A_w$
on $Y_w$ has unit value
$\deg((P_w A_w)\cdot(P_{\bar w} A_w))$ in the chosen
splitting ring.
\item One alternating cycle $Z$ in codimension three on $T^3$
has
\[
 N_{\Q(\sqrt{13})/\Q}
 \left(\deg((P_{U_1} Z)\cdot(P_{\bar U_1} Z))\right)
                  \in\Z_\ell^\times .
\]
Either of the two triples may be called $U_1$.
For $(13/\ell)=-1$ it suffices to test a unit on just one
triple at one place.
\end{enumerate}
The same four tests with nonvanishing in place of units
suffice for the conclusion away from a finite set of primes.
\end{prop}
\begin{proof}
Put $t=x+x^{-1}$. The polynomial from the trace table satisfies
\[
 \begin{split}
 x^{-6} f_T(x)&=3t^6+6t^5-10t^4-21t^3+5t^2+13t+1\\
              &=3h_+(t)h_-(t),\\
 h_\pm(t)&=t^3+t^2+\frac{-13\pm\sqrt{13}}6t
                         +\frac{-4\pm\sqrt{13}}3 .
 \end{split}
\]
If $a,b,c$ are the roots of either cubic, then
$a^2+b^2+c^2-abc=4$ by its coefficients. Take $a=u+u^{-1}$,
$b=v+v^{-1}$. The last identity is quadratic in $c$ with
roots $uv+(uv)^{-1}$ and $u/v+v/u$. Thus one can orient
these three pairs with product one. The relation description
above shows that the two supports must be precisely the
supports of $U_1,U_2$, with only simultaneous inversion and
permutation allowed on a given support.

For an alternating integral $Z$ the displayed projected
degree is in $\Q(\sqrt{13})$. Indeed its coefficients before
intersection are algebraic, and an automorphism fixing this
field preserves the chosen cubic and therefore only permutes
the slots or simultaneously inverts the orientation. The two
alternating signs cancel, and inversion interchanges the two
factors in the pairing. The other cubic gives the conjugate
value. Both values are integral at the chosen place, so their
product is a unit exactly when both are units. At an inert
prime they have the same valuation.

To see why one cycle suffices, reduce the two projections
for each word modulo the maximal ideal of the splitting ring.
A unit test means that both maps on integral cycles have
nonzero image, since the two target lines are perfectly
paired. Each kernel on cycles modulo $\ell$ is a proper
$\F_\ell$-subspace even if the residue field is larger.
For the triples first alternate over the three positions
without dividing by six. After scalar extension the span of
cycle classes contains every vector supported just on the
chosen word, by the corresponding algebraic projector. Its
alternation still projects to that vector because the letters
are distinct. Thus all four maps remain nonzero after
alternation, including after reduction. Restrict to the finite
span of witnesses, one for each map. The union of at most
four proper subspaces has size at most $4/\ell$ times the
size of the span, less than the whole since $\ell\ge7$.
Lift a vector outside the union to an integral combination,
alternating in the triple case. This proves necessity. The
reverse direction follows immediately from the unit tests.
Over characteristic zero use the same argument over an infinite
field. Nonzero degrees are units outside finitely many primes
as in Proposition~\ref{prop:longunit22}.
\end{proof}

\section{General coefficients and the two quadratic loci}\label{sec:quadratic}
The first extension concerns parity in the tensor test. We next separate the rational quadratic-space calculation from the geometric hypotheses needed for an application to mixed cycles.

\begin{prop}[Testing endomorphisms instead of mixed pairs]\label{endomorphism-test}
The criterion of Theorem~\ref{th:fields} holds for a fixed
finite list of smooth projective geometrically connected
varieties with torsion-free $\Z_\ell$ cohomology, semisimple
Frobenius in every degree and integral spectral splitting, with
the following changes.
\begin{enumerate}
\item Use all degrees. A letter is a triple $(X,i,\alpha)$
with untwisted eigenvalue $\alpha$ and dual
$(X,2d-i,q^d/\alpha)$, where $d=\dim X$. Split using untwisted
Frobenius on total cohomology. Assume distinct values on each
variety have unit pairwise differences in the splitting ring.
\item Use $\lambda_j=\alpha_j/q^{i_j/2}$ with one choice of
$\sqrt q$, and impose the extra condition
$\sum i_ja_j\equiv0\bmod 2$ in $K_e$, independently of $e$.
Take $u$ for the normalized eigenvalue group. Use complementary
codimensions $c$ and $\dim Y_w-c$ for words of total degree $2c$.
\item In place of the first test it suffices to realize every
block $U^\vee\otimes U$ on $X^2$ in codimension $d$, where
$U^\vee$ denotes the complementary module with the duality
twist understood. No separate mixed-pair test is necessary.
\end{enumerate}
\end{prop}
\begin{proof}
Purity separates different degrees before normalization.
Integral K\"unneth holds by freeness and the projectors are
polynomials in the Frobenius correspondence. The simultaneous
conditions on a signed word express precisely even degree
and Frobenius invariance after the corresponding twist.
Negative counts have the same parity as the corresponding
positive ones, and an inverse pair has even total degree.
Dual letters pair perfectly. All cancellations in the proof
of Theorem~\ref{th:fields} remove one such pair and use only
the indicated blocks on squares. Restoring a pair also uses
one of these blocks. The graded permutation signs are units
and complementary codimensions give ordinary intersection
numbers. The same matrix-unit and field arguments apply.
\end{proof}

Here and below we use the chain of fields and parity mechanism
of Ercan \cite[Theorem C, Lemma 5.1 and Corollary 7.1]{Er}.
The refinement concerns the number and kind of intersections
once the endomorphism blocks are available. In particular we
do not need all minimal zero-sum sequences to test cycles.

\subsection{An exact quadratic criterion}
Write $U$ for the rational hyperbolic plane. For a projective
complex K3 surface $S$ write $T=T(S)$ for the orthogonal
complement of divisor classes in rational middle cohomology,
with cup product. If $r=\dim T$, its signature is $(2,r-2)$.
Consider two sufficient criteria for an algebraic
Kuga--Satake embedding into the second cohomology of an
abelian variety. We use the following rational target spaces:
\[
 V_m=U^{\oplus3}\perp\langle-m\rangle\quad(m\in\Z_{>0}),
 \qquad V_*=U^{\oplus2}\perp\langle-1\rangle^{\oplus4}.
\]
The first input is Floccari \cite[Theorem 5.11]{Floc23}; the
second is the quadratic-locus theorem of \cite{KS}. We use
the latter separately as a preprint input. No argument uses
the withdrawn general K3 product claim of October 2026.

\begin{theorem}[Combining the two targets]\label{witt}
Every such space of rank at most five embeds isometrically
in some $V_m$. In rank six the following are equivalent:
\begin{enumerate}
\item $T$ embeds in some $V_m$ or in $V_*$.
\item The Witt index of $T\otimes\Q_v$ is at least two at
every odd finite prime $v$.
\end{enumerate}
In rank six the first family alone works exactly for rational
Witt index two. The union is strictly larger, even for
transcendental spaces of complex projective K3 surfaces.
\end{theorem}
\begin{proof}
Recall first the argument for the first family, cf.\ \cite{LR}.
A space of dimension at most four and signature $(2,r-2)$
embeds in $V_1$. Represent the entries of an orthogonal
basis successively. Before each step the residual space has
dimension at least four and a direction of the required sign.
If it is isotropic it represents every scalar. Otherwise adjoin
the negative of the required entry. Meyer's theorem gives a
zero of this indefinite form of dimension at least five,
and the last coordinate cannot vanish. Scaling gives the
required representation. For rank five split off $U$ by
Meyer. Split a negative line off the remaining ternary form
and scale its generator to have value $-m$ integral. Any
binary form embeds in two hyperbolic planes by putting each
diagonal entry in one plane. For rank six a subspace of
dimension six in $V_m$ intersects a fixed totally isotropic
three-space in dimension at least two. Conversely after
splitting two planes the remaining negative binary form
embeds in $U\perp\langle-m\rangle$ by the same construction.

At every odd finite prime $V_*$ is split. Its last four
coordinates are unimodular, isotropic by reduction and
lifting, and have square determinant, so they split twice.
A six-dimensional subspace intersects a maximal isotropic
four-space in dimension at least two. This proves necessity.

Suppose the odd conditions hold. If the dyadic index is at
least two, Hasse--Minkowski twice gives rational index two,
since the real index is two. Otherwise the dyadic index
is one, by the local dimension bound on anisotropic forms.
Over $\Q_2$ write $T=U\perp B$ with $B$ anisotropic of
dimension four. The local classification gives
$B\simeq\langle-1\rangle^{\oplus4}$: an anisotropic quaternary
form has square determinant, and at that determinant there
is only one nonsplit class. The sum of four squares is
anisotropic at two by reduction of a primitive vector modulo
eight. Hence $T$ embeds in $V_*$ at two. At every odd prime
a decomposition into two planes and a binary form embeds in
the split eight-space. The real signatures permit an embedding.
Apply Hasse--Minkowski successively to $V_*\perp(-T)$, which
has local Witt index at least six everywhere. Splitting six
rational planes and using Witt cancellation gives the desired
rational embedding.

For strictness take
\[
                  T=U\perp\langle14,-2,-2,-2\rangle .
\]
At two, $-7$ is a square and the last four entries give a
scaled anisotropic four-square form. At every odd prime the
three copies of $-2$ alone give an isotropic ternary space.
For realization in the integral K3 lattice use the first
hyperbolic plane, vectors $e+7f$ and $e-f$ in the second
and third planes respectively, and a root in each negative
$E_8$. Here $e,f$ denote the standard basis of the respective
plane. The inclusion is primitive by the direct sum and
primitivity of each vector. Take a general period in this
sublattice, avoiding the countably many extra rational
orthogonality conditions. Period surjectivity and the positive
class in its orthogonal complement give a projective K3 with
precisely this transcendental lattice \cite[Chs.~6--7]{Huy}.
\end{proof}

\subsection{Applications to mixed products}
We state the dependencies explicitly. Assume the rational Hodge conjecture for abelian varieties of complex multiplication (CM) type as in \cite{CM,VS}, and its finite-field abelian Tate
consequence via Milne, as explained in \cite[Corollary 7.2]{Er}.
Use \cite{KS} only for a factor requiring the second target.
We invoke the uniform estimates of \cite[Theorem~C and Corollary~7.2]{Er} in the following precise form as an input: on powers of one fixed smooth projective variety, rational Hodge surjectivity on all powers gives one exponential multiplier for integral Hodge. In the finite-field application we require the corresponding Tate estimate uniform in all coefficient primes away from the characteristic and all residue extensions for the abelian retractions below. We include these estimates among the inputs of the next statement, with no separate priority claim for them.

Call a projective complex K3 admissible here if its
transcendental space embeds in either target.

\begin{theorem}[Mixed products from K3 lifts]\label{mixednew}
Under these inputs the following hold.
\begin{enumerate}
\item For any finite list of admissible CM K3 surfaces and
CM abelian varieties over $\C$, integral Hodge on every
length-$n$ mixed product has cokernel killed by $D^n$ for
one positive integer $D$ depending only on the list.
\item Over a finite field allow abelian varieties, smooth
projective geometrically connected curves, K3 surfaces of
geometric Picard number at least eighteen, and finite-height
K3 surfaces of geometric Picard number sixteen whose
transcendental space on a Picard-rank-preserving CM lift has
Witt index at least two at all odd finite primes. For any
fixed finite list there is one positive integer $D$ such
that $D^n$ kills the integral Tate cokernel on every mixed
product of length $n$, over every finite extension, for
every $\ell$ different from the characteristic. Thus rational
Tate holds throughout and integral Tate holds simultaneously
outside the prime divisors of $D$ and the characteristic.
\end{enumerate}
More generally in the second assertion any finite-height K3
with an admissible CM lift can be used.
\end{theorem}

\begin{proof}
Here is the retraction argument, to clarify what the inputs
supply. On a CM K3 surface the Kuga--Satake abelian variety
has CM: the Hodge cocharacter lifts into the inverse image
of the Hodge torus under the spin similitude group. The
connected inverse image is a torus, since the kernel is the
central scalar torus (equivalently take a maximal torus
containing the given one). The weight-one realization is thus
of CM type. By the stated embedding theorems we have an
algebraic injection on $T$ into $H^2(B,\Q)$ for an abelian
variety $B$ of CM type, allowing a product. Multiply the
transpose correspondence by an ample class to the power
$\dim B-2$ on the abelian side, and project back onto $T$
using the diagonal, points and the inverse divisor Gram
matrix. The composite on $T$ is invertible: the image is
primitive for the ample class since the pairing with its
powers gives a Hodge map from $T$ to a Tate line, necessarily
zero. The Hodge--Riemann relations give nondegeneracy on the
image. A polynomial in the composite therefore corrects it
to the identity by Cayley--Hamilton. This gives a retraction
by rational cycles. All other parts are Tate. In particular
one only needs an algebraic injection here, with no assertion
of integral perfection.

We recall why a suitable CM lift exists in the indicated
finite-height cases. After a finite extension apply
Ito--Ito--Koshikawa \cite[Theorem 9.7 and proof of Corollary
9.10]{IIK}. For this same lift a sufficiently divisible power
of geometric Frobenius acts on the twisted primitive space
through a rational point of the lifting torus, hence as a
Hodge isometry. Extend by the identity on the polarization.
Take the power large enough to fix the special geometric
divisor classes. All generic divisors specialize to such
classes. The transcendental rational Hodge structure is
simple: a Hodge substructure missing the holomorphic line
is of type $(1,1)$ and vanishes, and otherwise its orthogonal
complement vanishes by the same argument. The kernel of the
isometry minus identity on this transcendental space is thus
zero or the entire space. The latter is impossible since a K3
of finite height $h$ has slopes $1\pm 1/h$ in untwisted middle
cohomology, so some eigenvalues after twisting are not roots
of unity. Comparison away from the characteristic now shows
that no additional special divisors are possible. Thus the
lift has the same geometric Picard rank and, rationally, the
same divisor form. At rank at least eighteen this suffices by
Theorem~\ref{witt}. For supersingular surfaces use the full
divisor lattice of rank twenty-two directly.

For completeness, transport the above retraction to the special
fibre. The CM abelian variety has a model over a number field.
Use an algebraic closure of the lifting local field inside
$\C$. The cycles defining the retraction over $\C$ may be
replaced over this algebraic closure by choosing points on
the same irreducible Hilbert components on the fixed products.
Cohomology classes are constant in connected flat families.
Thus a finite extension defines all the data. A CM abelian
variety has potentially good reduction: after defining all its
endomorphisms the commutative semisimple CM algebra of degree
twice the dimension acts with rank one in first cohomology,
so the Galois operators lie in a torus. After finite extension
inertia is unipotent by semistable reduction, hence trivial,
and the good reduction criterion applies. Specialize the cycles
over a common good reduction ring. Proper smooth base change
and compatibility of specialization with cycle classes carry
the retraction identity to the special fibre. This argument
does not identify all mixed Tate classes with Hodge classes
of the lifts. In particular it allows new Tate classes on
reduction. Compare Li \cite[Sections 4--5]{Li16}.

For the rational Tate assertion, take the tensor product of the retractions factor by factor over the common extension. A fixed vector over any prescribed field remains fixed after extending to the compositum. Its image under the section is algebraic there by the assumed abelian Tate theorem, since summands of Tate type require only the corresponding Tate twists. Applying the retraction and dividing the transfer by the finite extension degree gives the original vector over the prescribed field with rational coefficients. This last division need not be integral. The analogous argument for rational Hodge uses the CM input and involves no field extension.

We now have the rational inputs for the uniform estimate of Ercan
\cite[Corollary 7.2]{Er}. In the complex case all sources
are CM. In the finite-field case the retractions exist over
a common extension, curves use their Jacobians, and all
sources are abelian up to Tate summands. Apply that corollary
to the product of the fixed list. Each word of length $n$
is a retract on cohomology of its $n$th power by projecting
to the selected factors and inserting zero-cycles of degree
one on the others. These operations are integral and over
the base field. This proves both uniform assertions.
\end{proof}

\paragraph{An effective lattice test and its scope.}
In the finite-height case the rational form on the lift can
be recovered from the geometric divisor Gram matrix $N$
of the special surface. In the Witt group it is
$[U^{\oplus3}\perp E_8(-1)^{\oplus2}]-[N]$, with dimension
$22-\rk N$. This determines it up to isometry. For rank six
one need only check odd primes dividing $\det N$: elsewhere
the complementary lattice is unimodular, and reduction and
lifting split two planes. This includes the residue prime
if it divides the determinant, using the rational form on
the lift. In particular a determinant supported at two suffices.
If one also takes the conditional order-six construction
of \cite[Theorem B and Corollary C]{LR3}, one may instead
allow a rank-six factor whose sole obstruction is at three.
The alternative is per factor. It does not cover a single
space obstructed at both two and three. The Witt-index analysis
and the distinction of the two primes are already present in
\cite{LR,LR3}; Theorem~\ref{witt} records the argument for
use with special divisor lattices.

The nonneat Picard-sixteen case of Li \cite[Theorem 1.2,
Lemma 5.2]{Li16} has a rank-preserving CM lift with a
plane over an imaginary quadratic field giving two rational
hyperbolic planes. It therefore also fits the mixed result.
Li already gives the rational self-power assertion for all
Picard-sixteen surfaces, including neat ones. The additional
scope here is a common bound for mixed products with the
indicated factors. No specified small prime is settled just
by knowing that bound exists.

\section{An auxiliary Kummer surface and smaller cycle tests}
\label{sec:long23}
Throughout this section take the spectral assertions in
Section~\ref{sec:long22} as input. For the comparison with abelian
varieties we also use the supersingular pencils of
Long \cite[Lemma~4, Proposition~5, Theorem~6 and \S7]{Long}.
We distinguish three questions. The first is generation of the
invariant modules by diagrams. The second is where to look for
primitive cycles. The third is a bound on denominators once some
nonzero cycles are given. None of the reductions below assumes that a
nonzero intersection is a unit.

\subsection{A single auxiliary surface}
Write $\beta=(-5+\sqrt{-11})/6$ for the product of the ten roots
in any $W_i$, as in Long, equation~(14), and let
\[
 E:\ y^2=x^3+x^2+2,\qquad Y=\operatorname{Km}(E\times E)
 \quad\text{over }\F_3 .
\]
The affine cubic has no root over $\F_3$ and the curve has three
rational points including the point at infinity. Its Frobenius
roots are $\pi=(1+\sqrt{-11})/2$ and $\bar\pi$, with
$\pi^2/3=\beta$. Denote by $b$ the $\beta$-letter on $Y$.

\begin{prop}\label{prop:kum23}
For the list $X_2,X_3,X_5,D,T,Y$, with the coefficient conventions
of Proposition~\ref{prop:long22}, the two optimal lengths are
\[
\begin{array}{c|rr}
\gcd(h,6)&\text{products}&\text{with contractions}\\\hline
1&60&12\\
2&30&11\\
3&20&11\\
6&20&11 .
\end{array}
\]
For $\ell\notin\mathcal B$, integral Tate on all mixed products of this
enlarged list over all extensions is equivalent to the unit tests
of Proposition~\ref{prop:longunit22} over $k=\F_{3^{24}}$ with
the two mixed words replaced by the three words $W_i\bar b$.
In particular these three tests imply both original mixed tests.
\end{prop}
\begin{proof}
Blow up $E^2$ in its sixteen geometric two-torsion points. The
map from the blow-up to $Y$ is the quotient by inversion.
Pull-push and push-pull are respectively twice the identity
on the quotient and the sum of the two group elements on the
cover. Indeed the two graphs are the top-dimensional components
of the fibre square, with multiplicity one generically.
Inversion acts trivially in degree two on the cover, including
the exceptional classes. Thus away from two we can use the whole
degree-two module of the blow-up, with pairing scaled by a unit.
The exceptional classes are permuted with order three and include
a three-cycle, since Frobenius permutes the nonzero points of
$E[2]$ cyclically. Their characters include both primitive cube
roots. The two moving lines of $H^2(E^2)(1)$ are the equal-root
tensors of $H^1(E)$, of characters $\beta^{\pm1}$. The remaining
four lines are divisorial. Besides the two factor classes, take
the two opposite-root components of the diagonal by interpolation
on $H^1(E)$. Its outer projectors use the origin, and
$\pi-\bar\pi$ is a unit for $\ell\notin\mathcal B$. This gives integral
algebraic projectors with splitting coefficients and perfect
pairings of inverse lines. The permutation part splits by averaging
with denominator three. All these arguments work rationally as well.

In a moving word with signed $b$-count $j$, replace each $b$ by
$W_2$ and each inverse by the inverse row. The spectral criterion
then requires unchanged constancy along each row of the original
word and
\[
                         n_2+n_3+n_5+j=0 .
\]
Its remaining moving character is $\xi^{n_D}$. After cancellation,
match positive to negative units in this equation. Each match
uses at most twenty letters. With contractions one can match
any two different $X$ rows via $b$ at cost eleven. The triples
on $T$ are unchanged.

For disjoint products, take $r=6/\gcd(h,6)$ and separate groups
of $r$ equal $D$ rows. Of the ordinary letters split off
product-one sublists within the order-eight and order-three
groups after taking $h$th powers. Such sublists may be taken of
length at most eight and three respectively by the partial product
argument. At most seven and two letters remain. The final block
has length at most $10(r-1)+9$. The lower bounds for disjoint
products persist by using products omitting $Y$.

For contractions attach to each $D$ row the inverse of its
character after taking $h$th powers. Use at most one letter
from the sign on $T$ and one from the cubic characters on $Y$,
since $\xi$ is a product of a sign and a cube root. A letter
whose character becomes trivial is omitted. Put the dual letters
in the residual ordinary word, which now has product one and
splits separately in the two groups of coprime order. Contract
the added pairs with pairing one. This proves the upper bounds.
For necessity the signed count of an $X_i$ row is preserved
additively by all contractions. A generator with nonzero count
must contain at least ten $X_i$ letters and at least one other
letter. The word $W_i\bar b$ forces such a generator. When
$\gcd(h,6)=1$, use instead the $D$ row completed by a sign
and a cubic character. A generator with nonzero $D$ count
of length at most eleven would have exactly one net row and
would require an ordinary letter of order six, which is absent.
The argument applies to linear combinations by projecting
to words before making contractions.

Over $k$ all ordinary letters are algebraic with the indicated
coefficients. The opposite moving pairs come from diagonals.
The preceding matching argument and transfer of index dividing
$24$ now prove sufficiency exactly as in
Proposition~\ref{prop:longunit22}. Necessity follows from the
perfect pairings. This argument does not infer the three new
tests from the two old ones.
\end{proof}

\subsection{A twist giving length eleven over every extension}

The exceptional curves carry useful characters even though
they do not enter the moving lattice. The next refinement
changes only the descent of the auxiliary surface.

\begin{prop}\label{prop:twist23}
There is a form $Y^\dagger$ of $Y$ over $\F_3$ split by
$\F_{3^6}$ such that, on replacing $Y$ by $Y^\dagger$ in
Proposition~\ref{prop:kum23}, the disjoint product bounds
are unchanged and the optimal contraction bound is eleven
for every $h$. The cycle tests over $k$ are unchanged.
\end{prop}
\begin{proof}
Let $\sigma$ be arithmetic Frobenius, take a nonzero point
$P\in E[2]$ and put
\[
 A=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
                   Q=(P,\sigma^2 P)\in E[2]^2 .
\]
Equip $E^2$ with the descent operator $z\mapsto A\sigma(z)+Q$.
On the two-torsion group the linear operator $L=A\sigma$
has order three and fixes $Q$. Indeed the sum of the three
nonzero points in $E[2]$ is zero and they form a single orbit.
Moreover $L$ moves $(P,0)$. Since $A^3=1$, the sixth power
of the descent operator on $E^2$ is $\sigma^6$, using
$LQ=Q$ and $2Q=0$. The affine automorphism commutes with
inversion and preserves the blow-up centre. This defines an
effective cyclic descent datum on the projective Kummer surface
over $\F_{3^6}$, giving $Y^\dagger$. The action on its exceptional
curves has a six-cycle. In fact the cube is translation by
$Q$ on the centre, and the square acts there as $L^2$,
which moves $(P,0)$. Passing from arithmetic to geometric
Frobenius does not change the orbit lengths.

Translation on an abelian variety acts trivially on cohomology.
On the two-dimensional summand of $H^1(E^2)$ for either
original Frobenius root, the matrix acts with determinant one.
The top exterior powers therefore still give $\beta^{\pm1}$
on the twisted middle cohomology. The mixed summand has
finite characters of order dividing three after twisting.
The exceptional permutation module now supplies all characters
of order dividing six. These splittings are integral at the
indicated primes. Indeed the original equal-root and mixed
summands are stable under the new action, and we can average
the finite actions with denominators dividing six.
Over $k$ the original identification recovers exactly the
algebraic projectors and hence the same cycle tests.

Complete each $D$ row by a single inverse letter from the
six-cycle whenever necessary. The ordinary word left after
adding duals is a product-one word in characters of orders
dividing eight or six. It splits into product-one pieces of
length at most eight. To see this, take a minimal such piece.
If both groups occur, their respective products must be the
common nontrivial sign. The sublist from the order-eight
group is then minimal product-one modulo the sign. Indeed a
proper nonempty sublist trivial modulo sign would be trivial
itself or leave a trivial complement within that group.
The same argument applies to the order-six group. The lengths
are therefore at most four and three. A piece within one
group has length at most eight. This proves the contraction
upper bound, and the lower bound from $W_i\bar b$ persists.

For disjoint products take off groups of $r$ rows and ordinary
product-one pieces as before. In any residual word, the
order-eight sublist has total character in the group of order
six, hence at most a sign. It is empty or has length at most
four by the same argument. The order-six sublist has length
at most five. Thus the residual length is at most $10(r-1)+9$.
The old disjoint lower bounds are still attained without the
auxiliary surface.
\end{proof}

\subsection{An obstruction valid for arbitrary auxiliary K3 surfaces}

The bound eleven has a stronger optimality property. One might
try to lower it by adjoining a large list of K3 surfaces, even
ones defined only after extending the ground field. The following
argument controls all such lists at once.

\begin{lemma}\label{lem:orbit23}
Let $q$ be a power of three, $8\le d\le10$ and $L/\Q$ a finite
Galois splitting field for the twisted middle Frobenius roots
of a finite list of K3 surfaces over $\F_q$. Suppose its group
$G$ has a quotient $S_d\times\{\pm1\}$, acting on
\[
 H=\{(x_1,\ldots,x_d)\in\Q^d:\ \sum x_i=0\},\qquad
 p_j=e_j-d^{-1}\sum_i e_i
\]
by permutations and simultaneous sign. Fix a place above three.
Suppose the decomposition group acts with positive sign and
has a proper orbit on the $d$ indices of size different from
$d/2$. Let $\varphi$ be any $G$-equivariant homomorphism from
the multiplicative group generated by the Frobenius roots
to the additive group $H$.

For each root $\eta$ either $\varphi(\eta)=0$ or
$\varphi(\eta)=t p_j$ with $t\in\Q^\times$ and $j$ unique.
Assign the number $a(\eta)=0$ or $a(\eta)=t$ respectively.
If a word of length at most $d$ has product a root of unity,
then the sum of its assigned numbers is zero.
\end{lemma}
\begin{proof}
A root has at most $22$ conjugates. A nonconstant coordinate
vector under $S_d$ has at least $\binom d2>22$ distinct
permutations unless all but one coordinates agree. Indeed among
partitions of $d$ with all parts at most $d-2$ the product of
the factorials is largest for $(d-2,2)$, by moving units to
the largest available part. This proves the claimed form of
a nonzero image. Its full orbit has size $2d$, so the orbit
of the root itself has size a multiple of $2d$ at most $22$,
hence exactly $2d$. The two stabilizers coincide. In particular
all conjugates are indexed without ambiguity by a sign and
one of the $d$ positions. The negative conjugates are the
inverses of the positive ones, by complex conjugation and
the Weil bounds, or simply by equivariance and inversion.

The only linear relation among the $p_j$ up to scaling is
$\sum p_j=0$. Thus a word as in the statement with nonzero
total assignment must have exactly $d$ letters, one $\eta_j$
at each position and the same nonzero coefficient $t$.
For each $j$ define $\eta_{j,l}$ by applying any lift of a
positive permutation taking $j$ to $l$ to $\eta_j$.
The stabilizer calculation makes this well-defined.
Set $f_j(l)=v_q(\eta_{j,l})$, where $v_q(q)=1$ at the
chosen place.

We use the slope and local irreducibility assertions of
Ito--Ito--Koshikawa \cite[Proposition~2.4(2)--(4)]{IIK2}.
A root with nonzero image is nontorsion, hence belongs to
the transcendental part of a finite-height K3. Its orbit
already has size $2d$, so the multiplicity in that proposition
is one. The negative-slope roots form a single local Galois
orbit, as do their inverses. Since the decomposition group
preserves sign, exactly one of these two orbits is in the
chosen half of the conjugates. Consequently, for some orbit
$O_j$ of the decomposition group on the $d$ indices,
\[
           f_j=\epsilon_j\, |O_j|^{-1}\mathbf 1_{O_j},
                    \qquad \epsilon_j\in\{1,-1\}.
\]
Every such orbit is proper by hypothesis.

The product of the roots is torsion, so for every $\tau\in S_d$
one has $\sum_j f_j(\tau(j))=0$. Comparing two permutations
that interchange just the images of $i$ and $j$ shows that
$f_i-f_j$ is constant on all indices. If $\epsilon_i$ and
$\epsilon_j$ differ, this forces two proper orbits to cover
all positions, disjointly and with equal sizes. That contradicts
the orbit hypothesis. All signs must therefore be equal.
Averaging the permutation identity now gives
$0=d^{-1}\sum_j\epsilon_j$, a contradiction.
\end{proof}

\begin{prop}\label{prop:optimal23}
For every $h\ge1$, even if arbitrary auxiliary K3 surfaces
over $\F_{3^h}$ may be used as labels, generating the invariants
of the original five surfaces by products, permutations and
contractions requires input length at least eleven. Hence
eleven is the optimal bound with freely chosen auxiliary K3
surfaces over $\Q_\ell$ for $\ell\ne3$ and over $\Z_\ell$
for $\ell\notin\mathcal B$.
\end{prop}
\begin{proof}
It suffices to obstruct the word $W_2\overline{W_3}$ rationally.
Any expression for it uses finitely many additional labels.
Take the compositum of their splitting fields and those of
the original surfaces, including the original roots over
$\F_3$. Long's Section~7.3 gives the $S_{10}\times\{\pm1\}$
quotient from $X_2$ with simultaneous inversion on the ten
oriented roots $\lambda_j$. The sign field $\Q(\sqrt{-11})$
splits at three. The height of $X_2$ is two, and the local
irreducibility used above gives a two-element orbit in the
ten positions, using the original Frobenius. Passing to a
larger Galois splitting field does not change the image of
the decomposition group in this quotient.

On the group generated by the roots of $X_2$ and $X_3$ over
$\F_{3^h}$ send $\lambda_j^h$ to $p_j$ and all roots of $X_3$
to zero. This is well-defined by the row relations, since the
signed counts on $X_2$ of any torsion product are constant.
It is equivariant by the specified Galois action. Extend it
equivariantly to all the roots under consideration by tensoring
the multiplicative groups with $\Q$, choosing a vector space
extension and averaging over $G$. The assignment of
Lemma~\ref{lem:orbit23} has total ten on the target word.

After extending coefficients every invariant is a sum of
eigenwords. A contraction pairs only inverse eigenvalues over
$\F_{3^h}$, whose assignments sum to zero, also for self-inverse
eigenvalues. Product adds assignments and permutation preserves
them. Outer slots carry zero. Thus no diagram on invariant
inputs of length at most ten can have a component in the target
word. This is a rational obstruction and so also an integral one.
Proposition~\ref{prop:twist23} supplies the upper bound.
\end{proof}

Together with Propositions~\ref{prop:long22} and~\ref{prop:twist23}, this proves Theorem~\ref{intro:long}.

\subsection{Controlling the denominators of the pencil comparison}

For $X$ among the original five surfaces let $M_X$ be the
moving direct summand in $H^2(X)(1)$ over $\Z_\ell$. Use
$\ell\notin\mathcal B$, and in this subsection exclude also $\ell=7$
when $X=D$. The projector onto $M_X$ is defined by algebraic
correspondences over $\Z_{(\ell)}$ by the resultant calculation
in Section~\ref{sec:long22}. Set
\[
 E_0:\ v^2=u^3-u,\qquad U=H^1(E_0,\Z_\ell).
\]
All cohomology here is geometric. The Frobenius of $E_0$ over
$\F_3$ has trace zero, so over $k$ it is scalar. We use the
usual facts on Jacobians, supersingular isogenies and the
Tate module as in \cite[Lemma~4]{Long} and
Milne \cite[\S\S12, 15 and 19]{MilneAV}.
In particular a geometrically supersingular abelian variety of
dimension $s$ is geometrically isogenous to $E_0^s$, and
$\End(E_{0,\bar k})$ has rank four.

\begin{lemma}\label{lem:split23}
In Long's second pencil for $X$, the full generic Jacobian for
$X_i,T$, or the minus factor for $D$, is isogenous to a power of
$E_0$ by an isogeny of degree prime to $\ell$ after an extension
of the pencil function field $k(\lambda)$ of degree prime to
$\ell$. The generic curve may also be given a degree-one
zero-cycle over $\Z_{(\ell)}$ there.
\end{lemma}
\begin{proof}
In the notation of Long, equation~(9), the generic curve $W$
has an Artin--Schreier equation
\[
                   w^3-w=(\lambda P-Q/\lambda)/2.
\]
For $X_i,T$ the base is $\mathbb P^1_t$ and there is one
reduced pole of order at most five. The genus is at most four.
For $D$ the base is $s^2=t^3-t$ and we take the minus part
for $s\mapsto-s$. Downstairs there are $r$ reduced simple
poles among $0,1,-1,\infty$, with $1\le r\le4$. Each is
ramified in the quadratic cover, so upstairs there are $r$
poles of order two. The two genera upstairs and downstairs
are $1+3r$ and $2r-2$. Indeed each reduced pole of order $d$
in the cubic cover contributes $2(d+1)$ to the different.
The minus factor has dimension $r+3\le7$. Purely inseparable
extensions used to reduce principal parts cost only powers
of three. Pullback of a rational point of the base of the
cubic map gives a divisor of degree three. Averaging over the
involution if necessary and dividing by three suffices.

Write $P_0$ for the chosen factor, which is geometrically
supersingular by Long's Proposition~5 and Theorem~6. Take the
image of $1-\iota$ for the minus factor, where $\iota$ is
the involution. Its realization is the minus summand away from
two by the projector $(1-\iota)/2$. Let $G$ denote the finite
Galois image on $\operatorname{Hom}(E_0,P_0)$ over the geometric
generic point, finite since a finite set of generators is
defined over a finite extension. For every auxiliary prime
$a\ne3$, the action on $H^1(P_0,\Q_a)$ twisted by the inverse
of the scalar character on $H^1(E_0,\Q_a)$ has the same
kernel. Indeed geometric homomorphisms span the full space of
linear maps on rational Tate modules, by the isogeny to a
power and the four-dimensional endomorphism algebra of $E_0$.
Here we use the injectivity of the Tate realization on the
completed homomorphism group. It also follows directly by
saturation, since a homomorphism killing the entire
$\ell'$-torsion for a prime $\ell'\ne3$ factors through
multiplication by $\ell'$ on the source, and the geometric
homomorphism group is free of finite rank. The scalar character
is available over the pencil field because $k$ contains $\F_9$.

Choose $a$ congruent to one modulo three and primitive modulo
$\ell$, by the Chinese remainder theorem and Dirichlet's theorem.
The twisted representation commutes with translation $w\mapsto
w+1$, whose three characters split over $\Q_a$. The trivial
character on the selected cohomology has dimension zero for
$X_i,T$ and two for $D$, by taking the quotient of the curve
by translations and in the latter case using elliptic inversion.
The other two dimensions are equal by duality, at most four
for $X_i,T$ and $r+2\le6$ for $D$. An element of order $\ell$
in $G$ must act nontrivially in one of these spaces. Every
nontrivial $\ell$th root has degree $\ell-1$ over $\Q_a$.
The dimension bounds rule this out at the indicated primes.
Cauchy's theorem gives $\ell\nmid |G|$.

Over the fixed field of the kernel, allowing a further finite
purely inseparable extension to define all the morphisms, the
geometric homomorphisms are available. Their $\Z_\ell$-span
is the full integral space of maps of Tate modules, by the same
saturation argument and equality of ranks. Choose
$\dim P_0$ actual maps from $E_0$ whose columns together induce
an isomorphism modulo $\ell$. The resulting map from the power
is an isogeny of degree prime to $\ell$, since it has full
Tate rank and its kernel has no nonzero geometric $\ell$-torsion.
\end{proof}

\begin{prop}\label{prop:comp23}
Over some finite extension $k'/k$ of degree prime to $\ell$
there are an abelian variety $J_X$ of dimension $\rk M_X$
and inverse maps
\[
               M_X\otimes U \ \simeq\ H^1(J_X,\Z_\ell)
\]
induced by algebraic correspondences with $\Z_{(\ell)}$
coefficients, with the indicated twists. The extension may
be taken common to the eligible surfaces.
\end{prop}
\begin{proof}
We track the integral operations in \cite[Lemma~4]{Long}.
Recall the geometric input of \cite[Theorem~6]{Long}: one works on the cover carrying the auxiliary pencil. Its generic fibre over the parameter $\lambda$ is an Artin--Schreier curve, possibly with an involution; in the latter case the comparison uses the minus part. The surface carrying the pencil dominates $X$ with degree
a power of two, since adjoining $s$ where required and then
$w$ uses at most two quadratic extensions by the formulas of
Long's Theorem~6. Normalize the pencil line in the field
of Lemma~\ref{lem:split23}, with smooth projective base curve
$C$ over its field of constants. The latter has degree prime
to $\ell$ over $k$. The generic curve is geometrically
integral, so base change multiplies the degree over $X$ by
the field degree before separating the constants. Over the
new constants the resulting degree is still prime to $\ell$.
Resolving the model and the graph gives a smooth projective
surface $S$ with maps to $C$ and to $X$, the latter denoted $f$.

On the generic curve, split off degrees zero and two by the
degree-one cycle. The degree-one part of the diagonal, with
the minus projector in the case of $D$, is a sum of composites
through $E_0$ with coefficients in $\Z_{(\ell)}$. In fact
divisors on a product of pointed curves modulo the two factor
pullbacks identify with homomorphisms of their Jacobians, by
the universal property and the Poincar\'e bundle. Normalizing
on both factors by the degree-one cycles realizes the inverse
identification. This construction is linear in the base cycles
and works with localized coefficients. One may also point the
curves after an extension of degree at most three using a closed
point above the chosen base point, and average the resulting
base cycle over the involution. Lemma~\ref{lem:split23} supplies
the factorization, since the inverse isogeny needs only its
degree as denominator.

Take closures of these correspondences on the fibre products
with $C\times E_0$. The equality of their relative composites
with the selected generic projector holds after shrinking $C$,
by spreading the rational equivalences. Pushing from the
relative square to $S\times S$ gives the same composites of
absolute correspondences there. Indeed the two base equalities
in the triple product are transverse on the smooth open family.
By localization the discrepancy is supported above omitted
fibres on at least one side. Such terms vanish between $M_X$
on applying $f^*$ and $f_*$. For support on the source the
map factors through restriction to curves, whose twisted
degree two has finite Frobenius. Target support follows by
transpose and duality. This can be checked rationally since
the final modules are torsion free. The two outer generic
projectors factor through the base and its twist and disappear
for the same reason. In the minus case the involution induces
elliptic inversion on $X$. Its quotient is rational, so the
invariant part has only divisor classes in degree two. This
last assertion follows by resolving the quotient correspondence
and using trace, with any exceptional curves again contributing
only divisors. Thus the minus projector acts as the identity
on the pulled-back moving part up to the same support errors.

Since $f_* f^*=\deg f$, division by this degree yields a
retraction of $M_X$ through a finite direct sum of
$H^1(C)\otimes U(1)$. The other two K\"unneth summands of
twisted degree two on $C\times E_0$ are fixed. The projection
to the middle tensor uses degree-one zero-cycles over finite
fields. Tensor now with $U$. The module $U\otimes U(1)$
is a sum of four trivial lines with algebraic bases and dual
bases over $\Z_{(\ell)}$ at the level of correspondences.
Indeed all endomorphisms of $E_0$ are defined over $k$ by the
scalar Frobenius action and faithfulness on Tate modules, and
the saturation argument in Lemma~\ref{lem:split23} gives the
full matrix algebra integrally after completion. A basis
modulo $\ell$ and its inverse intersection matrix thus suffice.
Using the Jacobian of $C$ we have obtained a retraction through
$H^1(A)$ for a product $A$ of Jacobians. Here pullback by the
Abel map and the normalized Poincar\'e divisor give inverse
maps in degree one.

The resulting idempotent on $H^1(A)$ is induced by an element
of $\End(A)\otimes\Z_{(\ell)}$. Indeed a degree-preserving
algebraic correspondence acts on the Picard variety by pullback,
intersection and pushforward, compatibly with the Kummer
description of its Tate module, and one then dualizes. Its
idempotence follows by faithfulness. Clear a denominator $m$
prime to $\ell$ and let $J_X$ be the image of the resulting
endomorphism of $A$. On $J_X$ it is multiplication by $m$.
The inclusion and the map onto the image, divided on one side
by $m$, identify the direct summand with $H^1(J_X)$.
Taking ranks gives the dimension. Composita of the finite
constant extensions used here still have degree prime to $\ell$.
\end{proof}

\subsection{Exterior extraction without a factorial}
Fix an integral symplectic basis of $U$ with first vector $u_0$,
using the twisted trace pairing. For every moving letter
$\lambda$ on $X$ choose a generator $v_\lambda$ of its line
over $R$. Via Proposition~\ref{prop:comp23} use
$v_\lambda\otimes u_0$ and its counterpart with the second basis
vector as part of the basis of $H^1(J_X,R)$. In the exterior
algebra take the monomial of the given letters, using $u_0$
at each occurrence. A single extra $E_0$ slot uses $u_0$ as
well. In the $Y$ case, $\bar b$ is represented by the tensor
of two $\bar\pi$ generators on $E\times E$ and $b$ by two
$\pi$ generators. Fix the indicated factor orders. All tests
below mean that the coefficient of the specified basis monomial
in the indicated K\"unneth degree, after the codimension twist,
is a unit. This property is independent of a choice of generator
of the twist. For the inverse monomial invert the moving letters
and keep the same $u_0$.

\begin{prop}\label{prop:exterior23}
For $\ell\notin\mathcal B\cup\{7\}$, integral Tate for all mixed products
of the original list over all extensions is equivalent to the
existence over $k'$ of one integral cycle per row of this table
passing all indicated coefficient tests, including their inverses.
Write $J_i=J_{X_i}$.
\[
\begin{array}{c|r|c|l}
\text{variety}&\text{codimension}&\text{degrees}&
       \text{letters}\\\hline
J_2\times J_3&10&(10,10)& W_2\overline{W_3}\\
J_3\times J_5&10&(10,10)& W_3\overline{W_5}\\
J_D&5&10&W_D\\
J_T\times E_0&2&(3,1)&U_1,\ U_2
\end{array}
\]
For the enlarged list replace the first two rows by three rows
on $J_i\times E\times E$ in codimension six and degrees
$(10,1,1)$ for $W_i\bar b$ and its inverse. At $\ell=7$
both statements hold with the $J_D$ row replaced by the
original codimension-ten test on $D^{10}$.
\end{prop}
\begin{proof}
We use the integral exterior algebra description of abelian
cohomology, see
Milne \cite[Theorem~15.1]{MilneAV}. Suppose the original
word lines are algebraic over $R$ and extend to $k'$. Supply
one $u_0$ for each moving letter of the five original surfaces,
with an extra $u_0$ for an odd number of letters. Supply them
in pairs, since every element of $U\otimes U(1)$ is algebraic
over the coefficient ring as shown above. Apply the forward
comparisons, then restrict to the diagonal in each collection
of equal abelian factors to form the cup product. Distinct
letters on any one surface have distinct basis vectors.
Consequently the cup product is the desired exterior monomial
up to sign. A $Y$ slot is treated by the blow-up and quotient,
without any extra $u_0$. This construction shows that each
desired coefficient separately can be made a unit. Passing
from $R$-linear combinations to one actual integral cycle for
all tests in a row costs nothing. Modulo the maximal ideal,
each coefficient is an $\F_\ell$-linear map on the space spanned
by finitely many witness cycles modulo $\ell$. Its kernel is
proper. At most four proper subspaces cannot cover this vector
space since $4<\ell$, by counting. Lift a vector outside their
union to an integral combination of the witnesses.

Conversely pull back a cycle along addition from ten, or three,
copies of each repeated abelian factor. On degree one addition
pulls a class back to the sum of its copies. Thus a monomial
of degree $m$ contributes in degrees $(1,\dots,1)$ the signed
sum of the ordered assignments of its $m$ distinct basis
vectors. Each particular assignment occurs exactly once.
Apply the return comparison on each position, select the
specified ordered $v_\lambda$ lines and take the coordinate
of $u_0$ in each $U$ slot. The coordinate maps on $U$ are
implemented in pairs by algebraic dual tensors on $E_0^2$,
including the extra slot when present. Opposite-root
interpolation on $E$ and the Kummer maps handle a $Y$ letter.
Hence over $R$ the result is exactly the selected coefficient
times the original word vector up to a unit. There is no
division by $m!$. To justify selection of degrees, the return
comparison has target projected onto $M_X\otimes U$,
concentrated in degree three, and is homogeneous of shift two.
It therefore kills every input degree other than one.
The elliptic factors have integral degree projectors.
In particular one needs no integral polynomial projector onto
$H^{10}$ of an abelian variety. The resulting word vector is
fixed over $k$, so transfer from $k'$ costs only a unit.
Use Proposition~\ref{prop:longunit22} or
Proposition~\ref{prop:kum23} to finish. At seven the original
test for $D$ is unchanged by the same transfer.
\end{proof}

This reduction does not supply the four cycles. In particular
an argument giving rational algebraicity of all the monomials
does not by itself determine the integral coefficient ideals.
The auxiliary reduction replaces the mixed tests by three
lower-codimension tests on different varieties. Its converse
concerns the enlarged list only.

\subsection{A multiplier from four nonzero witnesses}
Here we return to the original five surfaces and allow every
$\ell\ne3$. This calculation does not use the pencils.
Assume that over $k$ we have fixed cycles $C_g$ for
\[
             g= W_2\overline{W_3},\
             W_3\overline{W_5},\ W_D,\ U_1,\ U_2
\]
such that the algebraic numbers
$\theta_g=\deg((P_g C_g)\cdot(P_{\bar g} C_g))$ are nonzero.
The same cycle may be used for both triples as in
Proposition~\ref{norm13}. Nonvanishing alone is sufficient.
In particular if only separate rational witnesses for opposite
lines are available, an integral linear combination avoids
finitely many proper kernels over a characteristic-zero field.
This also works for two triples on the same product.

Choose a place of the splitting field above $\ell$ and write
$v(\ell)=1$ for the normalized valuation. Write $p_X$ for the
monic moving polynomial $f_X/3$, and set $q_T=(x^2-1)(x^4+1)$.
For $X\ne T$ put $p_X^*=p_X$, and put $p_T^*=p_Tq_T$.
Use the following nonnegative local costs:
\[
 a_\lambda=v((p_X^*)'(\lambda)),\qquad
 a_0=v(\operatorname{Res}(p_T,q_T)),\qquad
 A(w)=\sum_{\lambda\in w} a_\lambda .
\]
Here $\lambda$ ranges only over moving roots on their own
labelled surfaces. Write $A_i=A(W_i)$ and put
\[
 w_g=A(g)+v(\theta_g),\qquad
 w_{23}=w_{W_2\overline{W_3}},\quad
 w_{35}=w_{W_3\overline{W_5}},\quad w_{25}=w_{23}+w_{35}.
\]
If a third direct witness is available one may replace
$w_{25}$ by the smaller of its cost and the displayed sum,
and use shortest paths throughout. Define $c_\ell$ as the
maximum of the following list:
\[
 a_0,\quad \max_\lambda a_\lambda,\quad
 \max_{i<j}\frac{A_i+A_j+w_{ij}}{20},\quad
 \frac{A(W_D)+w_{W_D}}{10},\quad
 \max_{\nu=1,2}\frac{A(U_\nu)+w_{U_\nu}}{3}.
\]
The indices $i,j$ range over $2,3,5$.

\begin{prop}\label{prop:bound23}
The weights $w_g$ are nonnegative. The number $c_\ell$ is
zero outside a finite set. On mixed products with $n\ge1$
surface factors over any finite extension the cokernel of the
integral cycle map at $\ell\ne3$ is killed by
\[
                     24\,\ell^{\lceil n c_\ell\rceil}.
\]
In particular a simultaneous multiplier per position is
$\mathcal D=24\prod_{\ell\ne3}\ell^{\lceil c_\ell\rceil}$,
in the sense that $\mathcal D^n$ suffices. The formula depends
on the witnesses. No computation of their nonzero degrees
from the Frobenius polynomials is assumed.
\end{prop}
\begin{proof}
Work over $R$ and put $\Lambda_X$ equal to the integral
orthogonal complement of the unimodular plane in the twisted
middle module. It is self-dual. The moving spectral projector
$P_\lambda$ is algebraic with denominator of valuation at most
$a_\lambda$ by the interpolation formula
\[
   P_\lambda=\frac{(p_X^*(x)/(x-\lambda))|_{x=F}}
                         {(p_X^*)'(\lambda)} .
\]
All roots are units at $\ell\ne3$, and inversion permutes them,
so $a_{\lambda^{-1}}=a_\lambda$. The single projector to the
finite part of $\Lambda_T$ costs at most $a_0$ by the
resultant B\'ezout identity. There is no need to separate
its different characters. Its saturated lattice is algebraic
over $k$ by the divisor argument of
Proposition~\ref{prop:longunit22}, also at the bad primes.

For each moving root choose a primitive generator $e_\lambda$
of the intersection of its rational line with $\Lambda_X$,
and write $\kappa_\lambda=\langle e_\lambda,e_{\lambda^{-1}}
\rangle$. By primitivity and self-duality,
\[
 P_\lambda\Lambda_X=\kappa_\lambda^{-1}R e_\lambda,\qquad
                0\le v(\kappa_\lambda)\le a_\lambda .
\]
Indeed the numerator of the coordinate of a projected vector
is its pairing with $e_{\lambda^{-1}}$, taking all values in
$R$. For a word $g$ write $P_g C_g=z_g e_g$ with $e_g$ the
tensor of the primitive vectors. The adjoint projector is
$P_{\bar g}$. Consequently
\[
 \theta_g=z_g\langle e_g,C_g\rangle,\qquad
            -A(g)\le v(z_g)\le v(\theta_g).
\]
The same upper bound holds for the opposite orientation.
This proves $w_g\ge0$.

We detail the denominators for contractions, since paying twice
for the projectors on an internal pair would give a weaker
bound. Assign one copy of $C_g$ to each vertex of a diagram,
using the orientation chosen there. An external leg is projected
once. On each contracted pair put a projector on just one leg.
Its adjoint on the opposite leg enforces the inverse projection
without another denominator. Thus the cost of making the
correspondence integral is at most the sum of $a_\lambda$
once per external leg and once per contracted pair. The result
before clearing is the product of the $z_g$ times one
$\kappa_\lambda$ per contracted pair, times the external
primitive tensor. Relative to the output lattices
$P_\lambda\Lambda_X$ the external tensor supplies one more
$\kappa_\lambda$ per external leg. After clearing, its
coefficient therefore has valuation at most
\[
           \sum_{\text{external legs}} a_\lambda+
                        \sum_{\text{vertices }g} w_g.
\]
Indeed the sum of the $A(g)$ counts each internal pair twice.
This proves that scaling the output lattice by any scalar of
at least this valuation suffices. An isolated opposite pair
from the diagonal costs at most $2a_\lambda$ by the same
calculation, since a single projected diagonal has tensor
$\kappa_\lambda^{-1}e_\lambda\otimes e_{\lambda^{-1}}$.

An integral invariant over $k$ decomposes rationally by the
individual projectors. Every projected component belongs to
the tensor product of the projected slot lattices, even when
the projectors themselves are nonintegral. The nonzero
components have trivial product character over $k$. Remove
opposite pairs and match the remaining $X$ rows by the paths
used above. Supply $D$ rows and triples separately. The
displayed bound costs at most $c_\ell$ per output position
on average for each block. A projected finite slot costs
at most $a_0$, since the resultant sends its entire projected
lattice into the saturated divisor lattice. Outer and plane
slots cost nothing. This proves the assertion over $k$ with
$\ell^{\lceil n c_\ell\rceil}$, by summing and descending by
faithful flatness. Every class over another extension is
fixed over $k$ on geometric cohomology. Transfer through the
compositum costs a divisor of $24$ just once. Finally all
valuations in the formula vanish outside the support of the
discriminants, the indicated resultant and the principal
fractional ideals of the finitely many nonzero $\theta_g$.
\end{proof}

\section{Limitations and open problems}
The result at $61$ excludes $2$ and the residue characteristic. The exact powers of two in Theorem~\ref{tb} quantify two explicit constructions only. For the horizontal ideal in Section~\ref{horizontal} one needs a common class before specialization. For $(29,17)$ one must check \textup{(T)} independently. Even granting it, the field of definition of a primitive witness remains to be determined. The criterion of Proposition~\ref{prop:orbit23} gives no degree cutoff. For $(53,5)$ and $(67,3)$ the alternatives of Proposition~\ref{twogeom} also depend on integral lattice and descent data. On the five surfaces over $\F_3$ the cycle tests remain open. Finally the exponential bound in Theorem~\ref{mixednew} uses the indicated rational inputs and does not imply that the multiplier is one.

\section{Code and reproducibility}
\subsection*{The double cover and the sevenfold trace}
The file \texttt{voltrace23.py} checks the $49$ Clifford relations,
the shorter odd traces on distinct letters and all $5040$ signed
evaluations of the sevenfold trace. The reference value is $81$.
These tests do not check deformation or descent.

The script \texttt{sign\_blocks.py} checks the six weighted
bounds by enumeration of minimal character lists and the two
sign evaluations in each of the three rows at three. The
printed values compare with \texttt{sign\_blocks.txt}. The
script does not find cycles or determine the gluing types.

The file \texttt{signs.py} checks the six evaluations,
residual factorizations, multiplicities and coprimality
conditions of Theorem~\ref{sixsign} using SymPy.

The accompanying \texttt{verify.py} checks the graph identities,
node incidences, all five signed intersections, Gram determinant,
Newton identities, discriminants, residue factorisations and
the numerical constants of the two cycle formulas. For the
irreducibility check in degree $n$ over $\F_q$ it verifies
$X^{q^n}=X$ modulo the polynomial and coprimality with
$X^{q^{n/d}}-X$ for each prime divisor $d$ of $n$.
It also checks the matching counts in small degrees.
The complete argument for arbitrary tensor degree is
Proposition~\ref{clusters}.

The file \texttt{counts.txt} gives $p,j,p^j$, the polynomial
modulus code and the affine character sum before subtracting two.
The C++17 program \texttt{volume\_count.cpp} from the earlier
specialisation computations was rerun on the CPU for all six rows.
It builds the field by enumerating monic irreducibles in base-$p$
coefficient order, tabulates squares, groups the $x$-sum by
Frobenius orbits and uses $z=2y-x$ with
$4(x^2+y^2-xy-3)=z^2+3(x^2-4)$. The short polynomial and
intersection certificates are independent of that enumeration.
Run \texttt{python3 verify.py --recount} to repeat the enumeration.
The verifier also checks the two residual quadratics, divided
discriminants and Cayley denominators of Proposition~\ref{twogeom}.

The additional scripts \texttt{binary.py}, \texttt{contraction\_bounds.py}, \texttt{graphs.py}, \texttt{pentagon.py} and \texttt{triangle.py} evaluate the finite tensor and curve calculations. These use Python~3 and, for \texttt{graphs.py}, \texttt{python-flint}. Run the scripts in their own directories with assertions enabled. The check of the spectral rows in Proposition~\ref{other} starts with published counts.

\subsection*{Mixed products in characteristic three}
The program \texttt{check\_long23.py} checks the small orbits,
periods and denominator counts for the additional constructions.
It does not certify the geometry or produce the required cycles.

Run \texttt{python long22.py} with SymPy and assertions enabled.
This reconstructs the discriminants and resultant from the
published traces and checks the small finite character calculation.
Run \texttt{python norm13.py} to verify the two conjugate cubics and the trace identity. The input traces and multiplicative relations are taken from
Long, not independently recounted. The proof of optimality
does not rely on a search cutoff.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908671}{10.5281/zenodo.25908671}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The numerical checks cover finite identities and point counts. The geometric arguments require separate mathematical verification. The arguments are presented for independent review. No formal verification is claimed.

\end{document}